\documentclass[10pt,a4paper,english,reqno]{amsart}
\IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{\usepackage[OT1]{fontenc}}
\usepackage{amsmath,amsthm,amssymb,amscd,mathtools}
\usepackage{booktabs,array,longtable,enumitem}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{12,60,123}
\usepackage[colorlinks=true,allcolors=linkblue,hypertexnames=false]{hyperref}
\usepackage{microtype}
\allowdisplaybreaks[2]
\usepackage{needspace,calc}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newtheorem*{maintheorem}{Theorem A}

\newtheorem*{diffthm}{Theorem B}
\newtheorem*{orbitcriterion}{Criterion}

\numberwithin{equation}{section}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Val}{Val}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Span}{span}

\DeclareMathOperator{\Id}{Id}
\newcommand{\slm}{\mathfrak{sl}}

\newcommand{\UT}{\operatorname{UT}}

\title[Multilinear values in degrees four to seven]{The L'vov--Kaplansky conjecture in degrees four to seven}
\author{Shengyong Pan}
\address{School of Mathematics and Statistics, Beijing Jiaotong University, Beijing, China}
\email{shypan@bjtu.edu.cn}
\date{}
\hypersetup{pdftitle={The L'vov-Kaplansky conjecture for multilinear polynomials of degrees four to seven},pdfauthor={Shengyong Pan}}
\begin{document}
\begin{abstract}
Let $K$ be an algebraically closed field of characteristic zero.
We prove the L'vov--Kaplansky conjecture for multilinear polynomials
of degrees four to seven. For $n\ge3$, the image on $M_n(K)$ is
$\{0\}$, $\mathfrak{sl}_n(K)$ or $M_n(K)$. In the second case we
construct a point at which the value has rank one and square zero
and the differential has rank $n^2-1$. For $n\ge4$, the same
conclusion holds in arbitrary degree for traceless multilinear
polynomials outside the fourth power of the commutator ideal.
\end{abstract}
\maketitle
\setlength{\abovedisplayskip}{4pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{4pt plus 2pt minus 1pt}
\setlength{\abovedisplayshortskip}{2pt plus 2pt}
\setlength{\belowdisplayshortskip}{3pt plus 2pt minus 1pt}

\Needspace{14\baselineskip}
\tableofcontents

\section*{Introduction}
Throughout, $K$ is an algebraically closed field of characteristic zero.
Let $P_d$ denote the space of multilinear polynomials in the
noncommuting variables $x_1,\ldots,x_d$. For $f\in P_d$, put
\[
 \Val_n(f)=\{f(A_1,\ldots,A_d)\mid A_1,\ldots,A_d\in M_n(K)\}.
\]
The L'vov--Kaplansky conjecture asks whether $\Val_n(f)$ is a
$K$-subspace of $M_n(K)$ \cite[Problem~1.98]{Dniester1993}.
For a survey we refer to \cite{Survey2020}.
We prove the conjecture in degree seven. A substitution then
gives the result in degrees four, five and six.

Kanel-Belov, Malev and Rowen proved the conjecture for $n=2$
\cite[Theorem~2]{KMR}. For $n=3$, see \cite{KMRThree}.
Vitas settled the case $d=3$ \cite{Vitas2026}, and Tang settled
the cases $4\le d\le6$ \cite{Tang2026,TangFiveSix}.
For earlier results in degree four and the subsequent correction,
see \cite{BuzinskiWinstanley2013,FagundesCorrection2022}.
Tang also considered small degrees over arbitrary fields
\cite{TangArbitrary}.

In degree seven, Miah studied standard polynomials and certain
unit substitutions \cite{MiahStandard,MiahUnit} and obtained the
traceless image on a nonempty open subset of a space of proper
polynomials \cite{MiahSeptics}. Our result holds for every choice
of coefficients. We also describe the identities of degree seven
on $M_3(K)$.

For fixed $d$ and sufficiently large $n$, the conjecture follows
from the work of Tang \cite{TangLarge} and, over $\mathbb C$,
of Vitas \cite{VitasAsymptotic}. We use the block construction
of \cite[Proposition~2.1]{VitasAsymptotic} to pass from finitely
many matrix sizes to all larger sizes.

Let $\pi:P_d\to C_d$ send a word to its cyclic class, so its
coordinates are cyclic coefficient sums. Write $s_d$ for the
standard alternating polynomial and $\Id(M_n)$ for the polynomial
identities of $M_n(K)$.
\begin{maintheorem}\label{thm:main-intro}\label{thm:main}
Let $4\le d\le7$ and $f\in P_d$. For $n=1,2$ the image is a
linear subspace of $M_n(K)$. For $n\ge3$ we have
\[
 \Val_n(f)=\begin{cases}
  \{0\},& f\in\Id(M_n(K)),\\
  \slm_n(K),& f\notin\Id(M_n(K))\text{ and }\tr f\equiv0,\\
  M_n(K),& \tr f\not\equiv0.
 \end{cases}
\]
For $n\ge3$ the identities and trace conditions are as follows.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item If $4\le d\le6$, then $\tr f\equiv0$ if and only if
$\pi f=0$. The identity space is zero except for $(d,n)=(6,3)$,
when it is $Ks_6$.
\item If $d=7$ and $n\ge4$, the identity space is zero and
$\tr f\equiv0$ if and only if $\pi f=0$.
For $d=7$ and $n=3$, we have $\tr f\equiv0$ if and only if
$\pi f\in K\pi s_7$. The identity space has dimension $48$.
Section~\ref{sec:kernel} gives a basis adapted to unit substitutions.
\end{enumerate}

\end{maintheorem}

Let $J$ be the ideal generated by commutators in the free algebra.
\begin{diffthm}
Let $f\in P_d$ be traceless on $M_n(K)$ over an algebraically
closed field of characteristic zero. Suppose that
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $n\ge4$ and $f\notin J^4$, with $d$ arbitrary, or
\item $n=3$, $d\le7$ and $f$ is not an identity on $M_3$.
\end{enumerate}
Then there exists a tuple $\mathbf A$ such that
\[
  \rank f(\mathbf A)=1,\qquad f(\mathbf A)^2=0,\qquad
  \rank (df)_{\mathbf A}=n^2-1.
\]
Consequently $\Val_n(f)=\slm_n(K)$.
\end{diffthm}

For $d<7$, put
\[
f^\sharp(x_1,\ldots,x_7)=f(x_1\cdots x_{8-d},x_{9-d},\ldots,x_7).
\]
The substitution $\Phi$ defining $f^\sharp$ has a section obtained
by inserting identities. Hence
\[
 \Val_n(f^\sharp)=\Val_n(f),\qquad
 \im(df^\sharp)_{\mathbf A}\subseteq\im(df)_{\Phi(\mathbf A)}.
\]
Thus the degree-seven case suffices for Theorem A and Theorem B(ii).

In Section~\ref{sec:preliminaries} we express evaluations as sums
over paths and give a local criterion for the image.
In Section~\ref{sec:mainproof} we prove Theorem A, subject to the
results of Sections~\ref{app:two-input}--\ref{app:unit}.
Section~\ref{app:two-input} deals with $f\notin J^3$.

Suppose $f\in J^3\cap P_7$. On $M_3$ every path of length three
repeats a vertex. In Sections~\ref{app:three-proofs}--\ref{sec:joint}
we distinguish two cases according as some path contributes an
off-diagonal entry or all the restrictions are diagonal-valued.
In the latter case we identify variables and use Young symmetrizers
to compare the resulting slot differences. In the former case,
when three letters are exceptional, the equations for a fixed row
either give five independent directions modulo conjugation or
reduce the calculation to one trilinear form. We then use its
contractions and orders of vanishing along the diagonals.

Sections~\ref{app:higher-proofs} and~\ref{app:unit} treat $n\ge4$
and the recovery of the trace direction. In Section~\ref{app:rankone-diff}
we prove Theorem B and compute the local dimension of a fiber over
$E_{12}$ for every nonidentity septic on $M_3$
(Corollary~\ref{cor:rank-one-fiber-scope}).

\section{Paths, traces and local images}\label{sec:preliminaries}
Write $M_n=M_n(K)$,
$\mathcal H_n=\{A:A_{ii}=0\ \forall i\}\subseteq\slm_n$,
$[A,B]=AB-BA$ and $\ad_A(B)=[A,B]$.
All open sets are taken in the Zariski topology.
We call $f$ \emph{traceless} on $M_n$ if $\tr f\equiv0$ and
\emph{traceful} otherwise. Let $\Gamma_d$ be the space of
\emph{proper} polynomials in $P_d$, that is, those for which
$f|_{x_i=1}=0$ in the free algebra for every $i$. By multilinearity,
\[
 f\in\Gamma_d\quad\Longrightarrow\quad
 f(A_1+\lambda_1 I,\ldots,A_d+\lambda_d I)=f(A_1,\ldots,A_d).
\]
We call an input position a \emph{slot}. Fixing all other inputs
gives a linear map $M_n\to M_n$.

To bound the number of active inputs, we use
the multilinear case of the triangular identity theorem
\cite[Theorem~2.1]{UT}:
\[
             P_d\cap\Id(\UT_r)=P_d\cap J^r.
\]
Here is a direct proof. Every commutator in $\UT_r$ is strictly
upper triangular, so $J^r$ vanishes there. For the converse,
order the words lexicographically by $x_1<\cdots<x_d$.
A descent is an adjacent pair $x_jx_i$ with $j>i$.
If a word has $r$ disjoint descents, replacing each of these pairs
by $[x_j,x_i]$ gives an element of $J^r$ whose largest word is
the original word, with coefficient one. Reducing in descending
order leaves only words with fewer than $r$ disjoint descents.

Suppose the remainder is nonzero and take its largest word $w$.
Mark the right letter of the first descent and resume the search
strictly after it. Repeating this gives $s<r$ marks, since the
chosen descents are disjoint. Thus
\[
            w=B_0y_1B_1\cdots y_sB_s
\]
with each unmarked block $B_i$ increasing, possibly empty.
Evaluate $y_i$ at $E_{i,i+1}$ and each letter of $B_i$ at $E_{i+1,i+1}$.
If $h$ is the remainder, then
\[
 h_{1,s+1}=\sum_{B'_i\sim B_i}
 [B'_0y_1B'_1\cdots y_sB'_s]h=[w]h\ne0,
\]
where $B'_i$ runs through the permutations of $B_i$.
Indeed, every other word in the sum exceeds $w$.
Since $s+1\le r$, this contradicts $h\in\Id(\UT_r)$.

Suppose $f\notin J^4$, as is the case for every nonzero polynomial
of degree seven. Let $r$ be the largest integer with $f\in J^r$.
For $r=0$ we have
\[
 f(X,I,\ldots,I)=\Big(\sum_w c_w\Big)X,\qquad
 \sum_w c_w\ne0,
\]
where $c_w$ is the coefficient of $w$. Thus $\Val_n(f)=M_n$.

If $1\le r\le3$, then $f$ has a nonzero value on $\UT_{r+1}$.
Expand each input in matrix units and choose a tuple of units
that still gives a nonzero value. It contains exactly $r$ strictly
upper triangular units. Fewer would leave some commutator with
two diagonal inputs, while more would make every product zero.
The rule $E_{ij}E_{kl}=\delta_{jk}E_{il}$ explains this count
in terms of paths. We read $E_{ij}$ as an edge from $i$ to $j$.
For instance, $E_{12}E_{23}=E_{13}$, whereas $E_{23}E_{12}=0$.
In a nonzero product the $r$ strict steps visit $r+1$ distinct
vertices. Diagonal units give loops at these vertices.

Keep these $r$ inputs free and let the others vary independently
over diagonal matrices. We call this restriction a \emph{chart}.
The free inputs are \emph{active} and the diagonal ones are
\emph{passive}. If one active input is diagonal, fewer than $r$
nondiagonal inputs remain and the value is zero. By multilinearity
we may therefore take all active inputs to be hollow.

\paragraph{Cut symbols and compatibility.}
Write $f=\sum_w c_w w$. For an ordered list $\alpha=(i_1,\ldots,i_r)$
of the active letters and a decomposition
$w=w_0x_{i_1}w_1\cdots x_{i_r}w_r$, set
\begin{equation}\label{eq:cut-symbol}
 C_\alpha(z_0,\ldots,z_r)=
 \sum_{w=w_0x_{i_1}\cdots x_{i_r}w_r}c_w
 \prod_{\nu=0}^{r}\prod_{\ell\in w_\nu}z_{\nu,\ell}.
\end{equation}
Here $z_{\nu}$ records all passive entries at a vertex and the
$w_\nu$ contain only passive letters. With $z_j$ the data at vertex $j$,
matrix multiplication gives the entire chart:
\begin{equation}\label{eq:joint-cut}
 F(X)_{uv}=\sum_\alpha\sum_{j_0=u,\ j_r=v}
 C_\alpha(z_{j_0},\ldots,z_{j_r})
 \prod_{h=1}^r(X_{i_h})_{j_{h-1},j_h}.
\end{equation}
Here $j_{h-1}\ne j_h$ for each $h$. Identifying vertex data gives
the return coefficients. Summing over cyclic starting points gives
the trace. Differentiation with respect to an active entry deletes
its factor in the product. A unit substitution in a passive slot
sets the corresponding coordinates equal to $1$.
All these operations are linear in the same coefficients $c_w$.
In particular, we must add the contributions to each monomial
before testing whether its coefficient vanishes.

\paragraph{Marking and trace.}
Rotate each word to begin with $x_i$, then remove $x_i$ to get
$G_i\in P_{d-1}$. There is one such representative per cyclic class,
so $G_i=0$ if and only if $\pi f=0$. Cyclicity and the matrix units give
\[
 \tr f(X)=\tr\!\left(X_iG_i(X_{\widehat i})\right),
 \qquad \tr(E_{ab}B)=B_{ba}.
\]
In particular
\[
 \tr f\equiv0\text{ on }M_n
 \ \Longleftrightarrow\ G_i\in\Id(M_n);
 \qquad
 d-1<2n\ \Longrightarrow\
 \bigl(\tr f\equiv0\ \Longleftrightarrow\ \pi f=0\bigr).
\]
The last step uses the least identity degree $2n$ \cite{AL}.

\begin{lemma}\label{lem:triangle-gap-new}
Let $n\ge r\ge2$ and $f\in P_{2r+1}$. Suppose that $\tr f$ vanishes
on $M_n$ whenever $r+1$ inputs are diagonal, for every choice of
these inputs. Then $\pi f\in K\pi s_{2r+1}$. If $f$ is proper,
then $\pi f=0$. Moreover,
$P_{2r}\cap\Id(M_r)=Ks_{2r}$, and the trace kernel in $P_{2r+1}$
on $M_r$ is $\pi^{-1}(K\pi s_{2r+1})$.
\end{lemma}
\begin{proof}
Fix a cyclic word $w$. Assign $E_{11}$ to its first two letters
and the following units, in order, to the remaining letters.
\[
 E_{12},E_{22},E_{23},E_{33},\ldots,E_{r-1,r},E_{rr},E_{r1}.
\]
The cycle forces the order of the edges; only the two loops
at vertex $1$ may switch places. If $w'$ is obtained from $w$
by that switch, the test gives
\[
 0=\tr f(\text{assigned units})=[\pi w](\pi f)+[\pi w'](\pi f).
\]
Rotate $w$ to test each adjacent swap. Thus the coefficients
alternate. Since a $(2r+1)$-cycle has sign $+1$, this gives
$\pi f\in K\pi s_{2r+1}$.

Suppose $f$ is proper. The normalized alternating projection
$\operatorname{Alt}$ commutes with $\pi$ and preserves properness.
Since $s_{2r+1}|_{x_1=1}=s_{2r}\ne0$, we obtain
\[
 \operatorname{Alt}f\in Ks_{2r+1}\cap \Gamma_{2r+1}=0,
 \qquad \pi f=\operatorname{Alt}(\pi f)=\pi(\operatorname{Alt}f)=0.
\]

For $q\in P_{2r}\cap\Id(M_r)$, apply the cycle test to
$x_{2r+1}q$ and then mark $x_{2r+1}$:
\[
 \pi(x_{2r+1}q)\in K\pi s_{2r+1}
 \quad\xrightarrow{\ \mathrm{mark}\ }\quad
 q\in K(2r+1)s_{2r}.
\]
The reverse inclusion is Amitsur--Levitzki. The trace kernel
follows by applying the marked trace test.
\end{proof}

For a nonscalar matrix, the trace is the only constraint on the
diagonal in a suitable basis \cite{Fillmore}.

\begin{lemma}\label{lem:hollow}
If $A$ is nonscalar, every list $d_1,\ldots,d_n$ with sum
$\tr A$ occurs as the diagonal of a matrix similar to $A$.
Every traceless matrix over $K$ is similar to a hollow matrix.
For a diagonal $D$ with distinct entries and every integer $r\geq1$,
the restriction of $\ad_D^r$ to $\mathcal H_n$ is invertible.
\end{lemma}
\begin{proof}
Choose $e_1$ with $Ae_1\notin Ke_1$ and put
$e_2=(A-d_1I)e_1$. In an extension of this basis,
\[
 Ae_1=d_1e_1+e_2,\qquad
 A=\begin{pmatrix}d_1&*\\ e_2&B\end{pmatrix},
 \qquad \tr B=d_2+\cdots+d_n.
\]
Here $e_2$ is the first coordinate vector of the complementary
block. If $B$ is scalar of size at least two, replace $e_3$ by
$e_3+e_1$. The first column is unchanged and the $(2,3)$-entry
becomes $1$. Induction on the complementary block now applies.
For $\tr A=0$ take all $d_i=0$, since $KI\cap\slm_n=0$.
Finally
\[
 \ad_D^r(E_{ij})=(D_{ii}-D_{jj})^rE_{ij}\quad(i\ne j)
\]
is diagonal with no zero eigenvalue on the hollow basis.
\end{proof}

Put $V_f=\slm_n$ if $f$ is traceless and $V_f=M_n$ otherwise.
A family of values is a regular map $F:U\to V_f$ of evaluations,
possibly allowing conjugation.

\begin{lemma}\label{local}\label{w6draft:geometry-local}
Let $U\subset\mathbb A^a$ be open, and let $q$ regular functions
on an open neighborhood of $(u_0,0)$ in $U\times\mathbb A^1_s$
vanish at $(u_0,0)$. Suppose their common zero set in the slice
$s=0$ has local dimension at most $a-q$ at $u_0$. Then the
functions have a common zero with $s\ne0$. We may impose any
additional open conditions that hold at $(u_0,0)$.
\end{lemma}
\begin{proof}
Shrink to the prescribed open set. For any component $Z$ through
$(u_0,0)$, Krull's height theorem \cite{KrullHeight} yields
\[
 \dim Z\ge a+1-q>a-q\ge\dim_{(u_0,0)}(Z\cap\{s=0\}).
\]
Hence $Z\cap\{s\ne0\}$ is nonempty and contains a $K$-point.
\end{proof}

Recall that a cyclic matrix has a cyclic vector and a regular
nilpotent has a single Jordan block. The following recovers
\cite[Corollary~1.8]{PanFourSix}; see also
\cite[Lemma~2]{TangFiveSix}.

\begin{corollary}\label{cert}\label{w6draft:geometry-cert}
Let $F:U\to V_f$ be a family of actual values, with $U$ as above.
Suppose $F(u_0)=N$ and
\[
        \dim_{u_0}F^{-1}(N)\le a-\dim V_f.                 \tag{F}
\]
If $N=0$ or $N$ is nonzero of rank one and square zero, then
$\Val_n(f)=V_f$. If $N$ is regular nilpotent, every cyclic
matrix in $V_f$ is attained. In all cases surjectivity of $dF_{u_0}$
suffices for \textup{(F)}.
\end{corollary}
\begin{proof}
Fix $A\in V_f$. Suppose $R(s)$ is a polynomial curve with $R(0)=N$ and $R(s)\sim sA$ for
$s\ne0$. Indeed, the equation
\[
                         F(u)=R(s)
\]
has $q=\dim V_f$ components. By \textup{(F)} and Lemma~\ref{local},
\[
 \exists (u,s),\quad s\ne0,\quad F(u)=R(s)=g(sA)g^{-1}
 \quad\Longrightarrow\quad A=s^{-1}g^{-1}F(u)g\in\Val_n(f).
\]
If $N=0$, take $R(s)=sA$.

Suppose $N$ has rank one and square zero and $A$ is nonscalar.
Choose a basis in which $A$ has the form
$B=\left(\begin{smallmatrix}u&v\\ w&Z\end{smallmatrix}\right)$
with $u$ a scalar and $v\ne0$. It suffices to choose the first
coordinate functional so that it is not a left eigenvector of
$A$. We keep the first row off the diagonal fixed and set
\[
 R(s)=\begin{pmatrix}su&v\\s^2w&sZ\end{pmatrix}
 =s\,\diag(s^{-1},I)B\diag(s,I)\qquad(s\ne0).
\]
At $s=0$ only the row $v$ survives. Thus $R(0)$ has rank one
and square zero, and a fixed change of basis takes it to $N$.
The curve stays traceless if $A$ is traceless.

For cyclic $A$ and regular nilpotent $N$, use the companion
matrix $R(s)=\operatorname{Comp}(\det(tI-sA))$. Its entries
are polynomial in $s$, and
\[
 R(s)\sim sA\ (s\ne0),\qquad R(0)=\operatorname{Comp}(t^n)\sim N.
\]
Use a fixed conjugation to make the last equality exact.

For the scalar targets ($0$ is immediate), choose a primitive
$n$th root of unity $\zeta$. For the clock and shift put
$U_1e_j=\zeta^je_j$, $V_1e_j=e_{j+1}$ modulo $n$. Then
\[
 U_1V_1=\zeta V_1U_1,\qquad
 \tr(U_1^iV_1^j)=n\,\mathbf1_{(i,j)=(0,0)}
 \quad(0\le i,j<n).
\]
The $n^2$ matrices form a basis by the Vandermonde test on each
band. Each word at a tuple of them is proportional to the
basis element with the sum of the exponents. Thus
\[
 \tr f\not\equiv0\ \Longrightarrow\
 \exists\mathbf X:\ f(\mathbf X)=cI,\quad c\ne0.
\]
See also \cite[Lemma~2.2]{Tang2026}. Write $f=\sum_jL_jx_j$.
For some $j$, $L_j(\mathbf X)$ is a nonzero multiple of a basis
element and hence invertible. Replacing $X_j$ by $c^{-1}\lambda X_j$
gives $\lambda I$ without changing $L_j(\mathbf X)$.

Finally, if $dF_{u_0}$ is onto, then
\[
 \dim_{u_0}F^{-1}(N)\le\dim\ker dF_{u_0}=a-\dim V_f.\qedhere
\]
\end{proof}

Simultaneous conjugation gives
\[
 (df)_{\mathbf A}\big(([H,A_i])_i\big)=[H,f(\mathbf A)].
 \tag{O}
\]
Thus one can test the differential or fiber modulo the orbit directions.

\begin{orbitcriterion}
Let $U$ be open in affine space and let $F:U\to V_f$ be a family of actual values with
$F(u_0)=N$ on the nonzero rank-one square-zero orbit $\mathcal O$.
Write $\epsilon=0$ for the traceless target and $\epsilon=1$ for the
full target. Then \textup{(F)} for the conjugated family
$(g,u)\mapsto gF(u)g^{-1}$ is equivalent to
\[
  \operatorname{codim}_{u_0}F^{-1}(\mathcal O)
      =(n-1)^2+\epsilon .                                      \tag{I}
\]
In particular \textup{(I)} suffices for $\Val_n(f)=V_f$.
On the open set $F_{pq}\ne0$ containing $u_0$, with $p\ne q$,
the equations are
\[
 F_{pq}F_{ij}-F_{iq}F_{pj}=0\quad (i\ne p,\ j\ne q),
 \qquad \tr F=0\ \text{if }\epsilon=1.
\]
Independent differentials of these equations are equivalent to
$\im dF_{u_0}+[M_n,N]=V_f$. Their common zero set may have the
required codimension even when the differentials are dependent.
\end{orbitcriterion}
\begin{proof}
For $F_{pq}\ne0$ the minors give $F_{ij}=(F_{iq}/F_{pq})F_{pj}$.
Writing $H=xy^{\mathsf T}\ne0$, we have
\[
 H^2=(y^{\mathsf T}x)H,\quad
 \mathcal O=\{xy^{\mathsf T}:x,y\ne0,\ y^{\mathsf T}x=0\},
 \quad \dim\mathcal O=n+(n-1)-1.
\]
The final subtraction accounts for $(x,y)\sim(cx,c^{-1}y)$.
For $H_{pq}\ne0$, set
\[
 b_1=He_q,\quad b_2=e_q,\quad
 b_j'=e_j-(H_{pj}/H_{pq})e_q\quad(j\ne p,q).
\]
Only $b_1$ has nonzero $p$-coordinate, and the other vectors
form a basis of the coordinate hyperplane. Since $Hb_2=b_1$,
$Hb_1=Hb'_j=0$, this basis gives a regular local section of
the orbit map. Thus for $\widetilde F(g,u)=gF(u)g^{-1}$,
\[
 \widetilde F^{-1}(N)\ \text{ locally }\ \simeq\
 F^{-1}(\mathcal O)\times Z_{\mathrm{GL}_n}(N),\qquad
 \dim Z_{\mathrm{GL}_n}(N)=n^2-(2n-2).
\]
Inserting this into \textup{(F)} gives
$\operatorname{codim}F^{-1}(\mathcal O)\ge\dim V_f-(2n-2)$.
The displayed equations of the criterion give the reverse bound.

In the ambient matrix space the minors determine the entries
outside row $p$ and column $q$. The equation $y^{\mathsf T}x=0$
has nonzero gradient at every such pair. Hence the common kernel
of the linearized equations in $V_f$ is the tangent space
$[M_n,N]$ to the orbit. Pulling the equations back by $F$ proves
the assertion about differentials.
\end{proof}

If $F=f\circ\phi$, intersect the graph of $\phi$ with the
product of its source and the locus $f^{-1}(\mathcal O)$. The
local dimension inequality for this intersection gives
\[
 \operatorname{codim}_{u_0}F^{-1}(\mathcal O)
 \le \operatorname{codim}_{\phi(u_0)}f^{-1}(\mathcal O)
 \le(n-1)^2+\epsilon.
\]
The last bound counts the equations. Thus \textup{(I)} for $F$
gives equality for the original evaluation. Equivariance and
the same local basis give
$f^{-1}(\mathcal O^\circ)\simeq\mathcal O^\circ\times f^{-1}(N)$ on the orbit chart;
subtracting $\dim\mathcal O$ from the local dimension yields
\textup{(F)} for $f$.

The trace pairing gives $\tr(T[A,N])=\tr([N,T]A)$, hence
$[M_n,N]^\perp=Z(N)$, the centralizer of $N$.
For rank-one square-zero $N$ on $E=K^n$, let $\pi_N:E\to E/\im N$.
We have an exact sequence
\[
 0\longrightarrow[M_n,N]\longrightarrow M_n
 \xrightarrow{H\mapsto(\pi_NH|_{\ker N},\tr H)}
 \operatorname{Hom}(\ker N,E/\im N)\oplus K\longrightarrow0.
\]
Indeed $[A,N](\ker N)\subseteq\im N$. Lift and extend any prescribed
map on $\ker N$, then adjust the trace by a projection onto $\im N$.
Exactness follows from $n^2-((n-1)^2+1)=2n-2$.
The following coordinates are useful when $N$ has
only one nonzero row.

\begin{lemma}\label{lem:rho}
In block sizes $1,m$ let $N=\left(\begin{smallmatrix}0&\rho\\0&0\end{smallmatrix}\right)$
with $\rho\ne0$. Put $L_\rho=\{c\rho:c\in K^m\}$.
The map
\[
 H=\begin{pmatrix}h&r\\w&B\end{pmatrix}
 \longmapsto (w,\ B\bmod L_\rho,\ \tr H)
 \quad\text{in}\quad
 K^m\oplus M_m/L_\rho\oplus K
\]
is onto and has kernel $[M_{m+1},N]$. On $\slm_{m+1}$
omit the last coordinate. The transposed statement holds
at a column value.
\end{lemma}
\begin{proof}
Identify $K^{m+1}/\im N$ with $K^m$. Since
$\ker N=Ke_0\oplus\ker\rho$, the map in the exact sequence is
\[
 \pi_NH|_{\ker N}=(w,B|_{\ker\rho}),\qquad
 \ker(B\mapsto B|_{\ker\rho})=\{c\rho:c\in K^m\}.
\]
The assertion follows by exactness. Restricting to $\slm_n$
removes the trace coordinate. Transposition gives the column case.
\end{proof}

We therefore need $m^2$ more coordinates for the traceless
target and $m^2+1$ for the full target. We can either work
modulo $L_\rho$ or include the matrices $c\rho$ and work with
the whole $m\times m$ block. We call this block the \emph{core}.

Sometimes every value of the chosen family has trace zero even
though $f$ is traceful. We explain how to recover the missing
direction by allowing some of the restricted inputs to vary.
\begin{lemma}\label{np:trace-lift}\label{higher-trace}
Let $f\in P_d$ and suppose $F(u)=f(\mathbf X(u))$ is traceless on an open set
$U\subset\mathbb A^a$ of parameters for a regular tuple.
Among a given collection of inputs choose an inclusion-minimal
subset $S$ for which replacing $X_j(u)$ by independent $Z_j$,
$j\in S$, gives a trace $\tau_S(u,Z)$ not identically zero.
Suppose $F(u_0)=N$ and $\tau_S(u_0,Z)\ne0$ for some $Z$.
If $F$ satisfies \textup{(F)} for $\slm_n$ there, a family of
values of $f$ satisfies \textup{(F)} for $M_n$ over the same $N$.
If $dF_{u_0}$ is onto $\slm_n$, then $df$ is onto $M_n$ at
some tuple with value $N$.
\end{lemma}
\begin{proof}
Fix such $Z$ and $i\in S$. Add $tZ_j$ in the slots
$j\in S\setminus\{i\}$ and $vZ_i$ in slot $i$. Write $G(u,t,v)$
for the result. Minimality and multilinearity give exactly
\[
    \tr G(u,t,v)=v t^{|S|-1}\tau_S(u,Z).
\]
Put $Y=\{(u,t)\mid G(u,t,0)=N\}$ and $q=n^2-1$.
For each component $C$ of $Y$ through $(u_0,0)$, the height
theorem and \textup{(F)} give
\[
 a+1-q\le\dim C\le 1+\dim_{(u_0,0)}(C\cap\{t=0\})\le a+1-q.
\]
Discard the components missing $(u_0,0)$. By Lemma~\ref{local}
we may choose a point with $t\tau_S\ne0$ and, in the differential
case, retain a nonzero $q$-minor in $u$. Locally,
\[
 G=N\iff (u,t)\in Y,\ v=0,\qquad
 \partial_v\tr G=t^{|S|-1}\tau_S\ne0.
\]
Thus the fiber has codimension $q+1$, and the chain rule gives
the differential assertion.
\end{proof}

Choose $S$ on the full parameter space. A smaller irreducible
family may locate the base point, checking rank and trace on
separate nonempty opens; all original variations remain available.

\begin{lemma}[Joint rank and higher-order completion]\label{lem:joint-fiber}
Let $F=f\circ\phi:U\to V_f$ be a regular family of evaluations
on a smooth parameter space (so $\phi$ gives the original input tuple),
and $F(u_0)=N$ be nonzero of rank one with $N^2=0$.
Write $q=\dim V_f$ and $r=\rank dF_{u_0}$. Allow simultaneous
conjugation in $F$ if necessary.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For linear maps $L_1,L_2$ with common source,
\[
 \rank(L_1,L_2)=\rank L_1+\rank(L_2|_{\ker L_1}).
\]
For the original evaluation at $\phi(u_0)$, surjectivity may
be tested by the equivalent orbit-quotient condition
\[
 Z(N)\cap\bigcap_i(\im D_i f)^\perp=
 \begin{cases}KI,&V_f=\slm_n,\\0,&V_f=M_n.\end{cases}
\]
\item Choose $r$ independent output coordinates and eliminate
$r$ input coordinates formally at $u_0$. Let $g_1,\ldots,g_{q-r}$
be the remaining equations on the resulting smooth formal slice.
If their lowest homogeneous parts have common zero locus of
codimension $q-r$, then \textup{(F)} holds. In particular, for
$q-r=1$ it suffices that $g_1\ne0$.
\item Suppose $dF$ on a chosen family has rank $r$, and there
are $q-r$ independent kernel directions on whose span the projected quadratic
term in $V_f/\im dF$ has only the origin as its common zero.
Then \textup{(F)} holds, also for the original input tuple.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i) use the exact sequence
\[
 0\longrightarrow L_2(\ker L_1)\longrightarrow
 \im(L_1,L_2)\xrightarrow{\mathrm{pr}_1}\im L_1\longrightarrow0.
\]
The centralizer criterion follows from the trace pairing and \textup{(O)}.
For (ii) the first $r$ equations, together with complementary parameters,
are a formal coordinate system by the invertible linear part.
In the remaining formal power series ring the initial ideal contains
the lowest forms of the $g_i$. The tangent-cone dimension bounds the
local fiber dimension above by $\dim U-q$; the height theorem gives
the reverse inequality. Completion preserves local dimension.
For (iii) restrict to $r$ independent directions and the indicated
kernel directions. The eliminated coordinates have order at least two
on the remaining slice. Projection to the cokernel kills their linear
contribution, so the first possible residual term is the given
quadratic map. Its zero locus has the required codimension.
The graph-intersection argument after \textup{(I)} (or the same
argument for the point fiber) transfers the codimension to the
original input space.
\end{proof}

\begin{proposition}[Quadratic orbit test]\label{prop:quadratic-orbit}
For $F(u_0+h)=N+L(h)+Q(h)+O(h^3)$ at a nonzero rank-one
square-zero $N$, use the orbit equations in \textup{(I)} and
let $\mathcal R_N$ be their linearization in matrix coordinates,
$B=\mathcal R_NL$, $\mathcal K=\ker B$ and
$c=(n-1)^2+\epsilon-\rank B$. The residual quadratic map
on $\mathcal K$ in $\operatorname{coker}B$ is the class of
\begin{equation}\label{eq:orbit-jet}
 \mathcal R_NQ(h)+
 (L_{pq}(h)L_{ij}(h)-L_{iq}(h)L_{pj}(h))_{i\ne p,j\ne q}.
\end{equation}
The second summand has zero trace coordinate (if present).
If this system has height $c$, then \textup{(I)} holds.
For original slots,
\begin{equation}\label{eq:word-jet}
 Q(h)=\sum_{i<j}\sum_w c_w
 w(A_1,\ldots,h_i,\ldots,h_j,\ldots,A_d).
\end{equation}
\end{proposition}
\begin{proof}
Expanding the equations in \textup{(I)} gives linear term $Bh$
and quadratic term \eqref{eq:orbit-jet}. For the original slots,
multilinearity gives \eqref{eq:word-jet}. Eliminate the independent
linear equations as in Lemma~\ref{lem:joint-fiber}\textup{(ii)}.
The quadratic correction lies in $\im B$, so its class in
$\operatorname{coker}B$ vanishes. The height hypothesis now
gives \textup{(I)}.
\end{proof}

\begin{lemma}[Mixed quadratic height]\label{lem:mixed-height}
For a bilinear system $\Theta(u,v)=M(u)v$ with $c$ output
coordinates and $D_j=\{u:\rank M(u)\le j\}$,
\[
 \operatorname{ht}(\Theta)=
 \min_{0\le j\le c}(\operatorname{codim}_U D_j+j).
\]
Thus height $c$ is equivalent to
$\operatorname{codim}_U D_j\ge c-j$ for all $j$.
\end{lemma}
\begin{proof}
Put $S_j=D_j\setminus D_{j-1}$, where $D_{-1}=\varnothing$.
Over $S_j$ the fiber in $v$ has codimension $j$. Hence
\[
 \operatorname{codim}\Theta^{-1}(0)
 =\min_j(\operatorname{codim}S_j+j)
 =\min_j(\operatorname{codim}D_j+j),
\]
since $D_j=\bigcup_{i\le j}S_i$.
\end{proof}

\paragraph{Original-slot mixed support and height two.}
We apply Proposition~\ref{prop:quadratic-orbit} to
the original slots, and let $W=\operatorname{coker}B$ have
dimension two. Choose $U_i\subseteq\ker D_i f$ independently
in every original slot. On $U=\bigoplus_iU_i$ the linear term
vanishes, so the residual class of \eqref{eq:orbit-jet} is
\[
 \Theta(u)=\sum_{i<j}\Theta_{ij}(u_i,u_j)\in W,\qquad
 \Theta_{ij}=\left[\mathcal R_N f(\mathbf A;i\mapsto u_i,
                                             j\mapsto u_j)\right].
\]
There are no pure-slot squares. Suppose the images of the
$\Theta_{ij}$ span $W$. Join $i,j$ if $\Theta_{ij}\ne0$.
If this graph, after deleting isolated vertices, is not
complete bipartite, then $\operatorname{ht}_U(\Theta)=2$
and Criterion~\textup{(I)} holds. More generally, the only
height-one obstruction is a factorization
\begin{equation*}
 \Theta=\ell\,m,\quad
 \ell=\sum_{i\in I}\ell_i,\quad m=\sum_{j\in J}m_j,\quad
 I\cap J=\varnothing,\quad
 \Theta_{ij}=\ell_i\otimes m_j\ (i\in I,j\in J),
 \tag{SH}
\end{equation*}
where $m_j:U_j\to W$ is linear and all other blocks vanish.
Here the ordered indices in a block merely specify its two
arguments. In particular a triangle of nonzero blocks, or
a block having tensor flattening rank at least two on both
slot sides, excludes this obstruction.

\begin{proof}
The two coordinate quadrics are independent. Since $K[U]$ is
factorial, their ideal has height one precisely when they have
a common linear factor. Write $\Theta=\ell m$. Restriction to
a single slot gives
\[
 0=\Theta|_{U_i}=\ell_i m_i
 \quad\Longrightarrow\quad \ell_i=0\ \text{or}\ m_i=0.
\]
For nonzero $\ell_i,m_j$ the corresponding mixed tensor is
nonzero, giving exactly the complete bipartite support
and the factorization (SH). Conversely (SH) is a common
linear factor. Its mixed blocks have a rank-one flattening
on the $\ell$ side. Finally $U\subseteq\ker B$, and the
dimension inequality for intersection with a linear subspace
at the origin transfers height two from $U$ to $\ker B$
(the equations are homogeneous). Proposition~\ref{prop:quadratic-orbit}
then gives the original orbit fiber criterion.
\end{proof}

\begin{lemma}\label{lem:rank-principle}
Fix the coefficients of $f$. Work with a matrix of regular
functions on an irreducible parameter space.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Finitely many minors that are separately nonzero as functions
are simultaneously nonzero on a nonempty open subset. For a block
triangular square minor it suffices to test the diagonal blocks.
\item For a polynomial minor, assign integer weights to the
independent variables. Expand each entry into terms. If all
contributions of largest total weight in the determinant force
the same disjoint row--column choices with specified terms,
their signed product factors out of the leading part. It suffices
that the coefficient at the remaining weight in the complementary
determinant is nonzero.
\end{enumerate}
\end{lemma}
\begin{proof}
For the nonzero minors $\Delta_i$, irreducibility gives
$\bigcap_i\{\Delta_i\ne0\}=\{\prod_i\Delta_i\ne0\}\ne\varnothing$.
For (ii), replace each variable $x$ by $z^{w(x)}x$. If $D$ is
the maximal weight, then
\[
 [z^D]\det M(z)=\sum_{\sigma}\operatorname{sgn}(\sigma)
 \sum_{\sum d_i=D}\prod_i [z^{d_i}]M_{i,\sigma(i)}(z).
\]
Factor out the forced entries. Up to sign the remaining sum
is the corresponding coefficient of the complementary determinant.
Iteration gives the lexicographic comparison.
\end{proof}

In particular, one term of highest weight suffices if it is
unique. If several terms have the same highest weight, we must
check their signed sum. Throughout these tests the coefficients
of $f$ are fixed. A minor that is nonzero only for generic
coefficients does not settle the exceptional cases.

\paragraph{Adding rows and columns.}
Order the target coordinates as new, old, and (if needed) a
final group. The selected variations then have the form
\[
 \begin{pmatrix}A&0&0\\ B&C&0\\ D&E&F\end{pmatrix},
 \qquad \det=\det A\,\det C\,\det F.
\]
Solve the new equations first and correct the old ones next.
Each diagonal block may be tested at a different point of the
same irreducible family. Lemma~\ref{lem:rank-principle} gives
\emph{one} point where all blocks are invertible.

We use one elimination rule for all the cyclic bands. For a
permutation $\sigma$ of the indices, let
\[
 (Ty)_i=b_i y_i+a_i y_{\sigma(i)}.
\]
On each orbit $J$ of $\sigma$ its determinant is
\begin{equation}\tag{Cyc}\label{eq:cycle-two-weight}
 \prod_{i\in J}b_i+(-1)^{|J|-1}\prod_{i\in J}a_i.
\end{equation}
Indeed, the first choice of the shifted entry forces all the
remaining shifted entries; otherwise the matching is diagonal.
If either coefficient family is nonzero throughout $J$ and this
determinant vanishes, both families are nonzero throughout $J$.
The equations for the right and left kernels then determine each
coordinate from its neighbor. Both kernels are one-dimensional
on $J$ and their generators have no zero coordinate. In a Laurent
polynomial ring, a product of nonzero monomials cannot cancel a
product containing a genuine binomial, since the latter is not a unit.

\begin{lemma}[Cyclic recurrence]\label{lem:cyclic-recurrence}
Let $m>k\ge1$, with subscripts modulo $m$, and
\[
 (Ty)_i=\sum_{j=0}^k a_{ij}y_{i+j},\qquad a_{ik}\ne0.
\]
Let $P_i$ be the $k\times k$ transfer matrix which sends
$(y_i,\ldots,y_{i+k-1})$ to $(y_{i+1},\ldots,y_{i+k})$ using
$y_{i+k}=-\sum_{j<k}(a_{ij}/a_{ik})y_{i+j}$. Then
\[
 \ker T\simeq\ker(P_{m-1}\cdots P_0-I_k),\qquad
 \rank T=m-k+\rank(P_{m-1}\cdots P_0-I_k).
\]
In particular, for $(Ty)_i=e_i y_{i-1}+b_i y_i+d_i y_{i+1}$
with $d_i\ne0$, using the reversed state order gives
\[
 P_i=\begin{pmatrix}-b_i/d_i&-e_i/d_i\\1&0\end{pmatrix}.
\]
When one full coefficient family vanishes, use the reverse
recurrence if available, or the one-shift formula
\eqref{eq:cycle-two-weight}. No transfer calculation requires
division at a zero leading coefficient.
\end{lemma}
\begin{proof}
Let $v_i=(y_i,\ldots,y_{i+k-1})^{\mathsf T}$. Then
\[
 Ty=0\quad\Longleftrightarrow\quad
 v_{i+1}=P_iv_i\ (0\le i<m),\qquad v_m=v_0.
\]
Thus $y\mapsto v_0$ identifies the two kernels. The rank formula
follows by rank--nullity.
\end{proof}
\begin{figure}[htbp]
\centering
\begingroup
\setlength{\unitlength}{1mm}
\begin{picture}(145,47)
\put(10,42){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(14,42){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(18,42){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(22,42){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(26,42){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(30,42){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(34,42){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(38,42){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(42,42){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(10,38){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(14,38){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(18,38){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(22,38){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(26,38){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(30,38){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(34,38){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(38,38){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(42,38){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(10,34){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(14,34){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(18,34){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(22,34){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(26,34){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(30,34){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(34,34){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(38,34){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(42,34){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(10,30){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(14,30){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(18,30){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(22,30){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(26,30){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(30,30){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(34,30){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(38,30){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(42,30){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(10,26){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(14,26){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(18,26){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(22,26){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(26,26){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(30,26){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(34,26){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(38,26){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(42,26){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(10,22){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(14,22){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(18,22){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(22,22){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(26,22){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(30,22){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(34,22){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(38,22){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(42,22){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(10,18){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(14,18){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(18,18){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(22,18){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(26,18){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(30,18){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(34,18){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(38,18){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(42,18){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(10,14){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(14,14){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(18,14){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(22,14){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(26,14){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(30,14){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(34,14){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(38,14){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(42,14){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(10,10){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(14,10){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(18,10){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(22,10){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(26,10){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(30,10){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(34,10){\color{black!8}\rule{3.1mm}{3.1mm}}
\put(38,10){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(42,10){\color{linkblue!75}\rule{3.1mm}{3.1mm}}
\put(29,5){\makebox(0,0){\small Cyclic band system}}
\put(29,0.5){\makebox(0,0){\footnotesize $T\in M_m(K)$}}
\put(72,28){\makebox(0,0){\Large $\longrightarrow$}}
\put(72,21){\makebox(0,0){\footnotesize recurrence}}
\put(107,19){\color{linkblue!75}\rule{10mm}{10mm}}
\put(119,19){\color{linkblue!75}\rule{10mm}{10mm}}
\put(107,31){\color{linkblue!75}\rule{10mm}{10mm}}
\put(119,31){\color{linkblue!75}\rule{10mm}{10mm}}
\put(118,10){\makebox(0,0){\small Two-dimensional system}}
\put(118,5){\makebox(0,0){\footnotesize $P_{m-1}\cdots P_0-I_2$}}
\end{picture}
\endgroup
\caption{The periodic boundary condition for a cyclic three-diagonal system.}
\label{fig:cyclic-recurrence}
\end{figure}

For $m=3$ put $b_i=R_i$, $d_i=D_it_{i+1}$ and $e_i=E_it_{i-1}$.
The recurrence (or expansion over the six permutations) gives
\begin{equation}\label{eq:tri-band}
 \det T=\prod_iR_i+(\prod_iD_i+\prod_iE_i)t_0t_1t_2
 -\sum_{i\bmod3}D_iE_{i+1}t_it_{i+1}R_{i+2}.
\end{equation}
We also use this formula when some coefficient families are absent.
For two nonzero terms in each row whose incidence is a single cycle,
\eqref{eq:cycle-two-weight} shows that a deficient block has corank one
and that every coordinate of its left and right kernel generators is
nonzero. The transfer formulas control the separate bands; the joint
criterion of Lemma~\ref{lem:joint-fiber} is still required for the
simultaneous deficiency of several bands.

Another way to simplify an evaluation is to set two or more
inputs equal. We call this \emph{identifying} the inputs.
\begin{lemma}\label{lem:ident}
For a multilinear operation $P$, identify two of its arguments
$i,j$. The result is zero precisely when $(ij)P=-P$.
Consequently these pairs define an equivalence relation after
including the diagonal, and $P$ alternates within each class.
The statement holds for formal polynomials and for operations
modulo identities.
\end{lemma}
\begin{proof}
Suppress the other inputs and put $Q(x)=P(x,x)$. Then
\[
 Q(x+y)-Q(x)-Q(y)=P(x,y)+P(y,x),\qquad 2Q(x)=((1+(ij))P)(x,x).
\]
Hence $Q=0$ if and only if $(ij)P=-P$. The identity
$(ik)=(ij)(jk)(ij)$ gives transitivity. The transpositions
within each class generate its symmetric group.
\end{proof}

The same idea applies to consecutive vertices on a cycle. For $r\ge2$, let $P$ be a polynomial of
degree at most $r$ on $V^{r+1}$. If $P$ vanishes whenever two
cyclically adjacent arguments coincide, then
\[
 P(X_0,\dots,X_r)=\omega(X_1-X_0,\dots,X_r-X_{r-1})
 \quad\text{for some }\omega\in\bigwedge^r V^*.
\]
Put $U_i=X_i-X_{i-1}$ and keep $X_0$ as a separate coordinate.
In these coordinates the first $r$ coincidences give
\[
 P|_{U_i=0}=0\ (1\le i\le r),\qquad \deg P\le r
 \quad\Longrightarrow\quad P=L(U_1,\ldots,U_r)
\]
with $L$ multilinear: every monomial uses one coordinate of each
$U_i$. The last coincidence gives
\[
 0=L(U_1,\ldots,U_{r-1},-\textstyle\sum_{i<r} U_i)
   =-\sum_{i<r}L(U_1,\ldots,U_{r-1},U_i).
\]
The summands have distinct multidegrees (the $i$th has degree two
in $U_i$), so each vanishes. By Lemma~\ref{lem:ident},
$(i,r)L=-L$ for all $i<r$. These transpositions generate $S_r$.
Conversely, alternation kills every summand in the last display.
Thus a multilinear form vanishes on $\sum_i U_i=0$ exactly
when it is alternating.

\section{Reduction to small orders and proof of Theorem A}\label{sec:mainproof}

For $n\ge3$ in degree seven, Theorem~\ref{thm:two-edge-restrictions} reduces
the proof to $f\in J^3\cap P_7$. Each of the three commutators
needs at least two letters. Thus $Q_i=f|_{x_i=1}$ belongs to
\[
 W_6=J^3\cap P_6
 =\Span\{[x_a,x_b][x_c,x_d][x_e,x_g]\},
\]
where each label other than $i$ occurs once. A second unit
substitution therefore gives zero.

Now keep three inputs free and put independent diagonal matrices
in the other four slots. Each commutator needs an off-diagonal
entry, so only the hollow parts of the active inputs contribute.
There are six orders of the three active labels. For each order
we call the coefficient on a path through four distinct vertices
its \emph{open symbol}. We call the order \emph{open} if this polynomial is nonzero. We regard the diagonal
entries at these vertices as independent variables. To recover the
coefficient of a path that revisits a vertex, we identify the
corresponding diagonal entries.

\begin{lemma}\label{lem:septic-open-symbol}
The open symbols of all three-input restrictions determine every
proper polynomial in \(J^3\cap P_7\). The space of these polynomials
has dimension \(1260\).
\end{lemma}
\begin{proof}
Moving the single letter past the three commutators by
$Px_i=x_iP+[P,x_i]$ and expanding $[AB,x_i]$, we obtain
\[
 f=\sum_i x_iQ_i+p,\qquad Q_i=f|_{x_i=1}\in W_6,
\]
where $p$ is a sum of products of two simple commutators and
one triple commutator. Properness gives $Q_i=0$ for all $i$.
Order each pair increasingly. By skew-symmetry and Jacobi it
suffices to use
\[
 [[x_a,x_b],x_c],\qquad [[x_a,x_c],x_b]\quad(a<b<c).
\]

To recover the coefficient of one such product, choose one
active label in each pair. In the triple take \(b\) for the first
bracket above and \(c\) for the second.
Place the three active labels in factor order along a path through
four distinct vertices. For each passive label, the three successive
diagonal differences are independent. Our product contributes a
signed monomial recording which edge receives each of the four
passive labels. Together with the active order this determines
the ordered partition into brackets. The other triple bracket
vanishes because its inner commutator has two diagonal inputs.
Thus the monomial isolates the desired coefficient, proving
separation and independence. Counting the triple, its position, the ordered pairs and the bracket gives
$\binom73\cdot3\cdot\binom42\cdot2=1260$.
\end{proof}

On three vertices every path of length three revisits a vertex.
The next lemma tells us what we can still detect about $Q_i$.

\begin{lemma}\label{lem:septic-standard-deletion}
Let $r\ge3$ and $q\in W_{2r}:=J^r\cap P_{2r}$. The following
are equivalent:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $q\in Ks_{2r}$.
\item Every $r$-input chart on $M_r$ is diagonal-valued.
\item Every coefficient of a simple closed $r$-edge path in every
$r$-input chart is zero.
\end{enumerate}
Consequently, if $f\in J^r\cap P_{2r+1}$ has only diagonal-valued
$r$-input charts on $M_r$, then
\[
 p=f-\sum_i b_i x_i s_{2r}(\widehat{x_i})                       \tag{U}
\]
is proper, and $p=f$ and $dp=df$ as operations on $M_r$, where
$f|_{x_i=1}=b_i s_{2r}(\widehat{x_i})$. The omitted labels are
read in their original order.
\end{lemma}
\begin{proof}
Amitsur--Levitzki gives (ii) and (iii) from (i). In an evaluation
on a simple cycle each rotation has its own diagonal entry.

Conversely, $W_{2r}$ is spanned by products of $r$ simple
commutators on disjoint pairs. For a fixed order of active letters,
each pair must consist of one active and one passive letter.
Its path coefficient is therefore multilinear in the successive
passive difference vectors $U_1,\ldots,U_r$. In (ii), for
$1\le j<r$, let the $j$th and $(j+1)$st edges be a two-edge
return and keep all other vertices distinct. This open walk on
$r$ vertices is forced by its labeled edges and its endpoints:
the two-edge return must be traversed before the walk leaves the
repeated vertex. Thus the coefficient vanishes for
$U_{j+1}=-U_j$. Polarization gives antisymmetry in adjacent
positions, hence alternation. In (iii), on a simple cycle the
same coefficient vanishes for $\sum_j U_j=0$, giving alternation
by the cyclic difference test after Lemma~\ref{lem:ident}.
Interchanging the letters of a pair changes the sign.
For letters in different pairs, take both as passive and their
partners as active. Alternation of the path coefficient again
changes the sign. Since each word determines its consecutive
pairs, $q$ is alternating.

For the last assertion, set $x_i=1$ in the charts of $f$.
Then (ii) gives $f|_{x_i=1}=b_i s_{2r}(\widehat{x_i})$.
In \textup{(U)} all correction terms indexed by $j\ne i$
vanish under this substitution: a unit kills $s_{2r}$.
Thus
\[
 p|_{x_i=1}=0,\qquad
 f-p\in\Id(M_r),\qquad (f,df)=(p,dp)\text{ on }M_r.
\]
\end{proof}

For $r=3$, the polynomial $p$ in \textup{(U)} lies in the return
kernel of Section~\ref{sec:kernel}. Indeed, the nonclosed paths
$rsrt,rsts$ on three distinct vertices each have a unique
traversal, so their coefficients vanish. Identifying $t$ with
$s$ in the former path also gives zero for $rsrs$.

\begin{theorem}\label{thm:septic-three}
If $f\in P_7$ is not an identity on $M_3$, then $\Val_3(f)=V_f$.
\end{theorem}
\begin{proof}
We distinguish three cases.
\[
\begin{array}{l|l}
 f\notin J^3
  & f|_{\mathrm{UT}_3}\not\equiv0,\quad
     \text{Theorem~\ref{thm:two-edge-restrictions}}\\
 f\in J^3,\ \text{some chart off-diagonal}
  & \text{a return survives; Theorem~\ref{thm:m3-joint-support}}\\
 f\in J^3,\ \text{all charts diagonal-valued}
  & f=p\text{ on }M_3,\quad
     \text{Theorem~\ref{thm:m3-diagonal-kernel}}.
\end{array}
\]
The first case uses $7=2\cdot3+1$. In the last case the proper
polynomial $p$ in \textup{(U)} defines the same operation as $f$ on $M_3$.
\end{proof}

To pass from one full image to larger sizes, we choose a basis
to control two diagonal blocks of the target. Varying a single
input then supplies both off-diagonal blocks independently.

\begin{theorem}[Propagation from finitely many sizes]\label{thm:blocks}
Let $f\in P_d$ and $m\ge2$. If $\Val_s(f)=M_s$
for $m\le s\le 2m-1$, then $\Val_n(f)=M_n$ for every $n\ge m$.
\end{theorem}
\begin{proof}
The case $d=1$ is immediate. Group the words by their last
letter, $f=\sum_j L_jx_j$. At a nonzero scalar evaluation on
clock and shift basis elements in size $m$, some $L_j$ is
nonzero, hence invertible. Fix this $j$. Rescaling $X_j$ gives
all scalar values in size $m$, with the same $L_j$ invertible.
By zero extension $L_j$ is a nonidentity in every size $s\ge m$;
again a nonzero clock and shift evaluation is invertible.
Thus the tuples with $L_j$ invertible form a dense open set.
Whenever $\Val_s(f)=M_s$, their values contain a nonempty
open subset $O_s$ by constructibility and dominance.

For two diagonal values $f(X),f(Y)$ in sizes $p,q$, take
$\diag(sX_i,tY_i)$ in slot $i\ne j$, and
\[
 \begin{pmatrix}s^{1-d}X_j&U\\W&t^{1-d}Y_j\end{pmatrix}
\]
in slot $j$, with $s,t\ne0$. The diagonal blocks are unchanged.
For a word $Dx_jE$ the upper-right term is
$s^{|D|}t^{|E|}D(X)UE(Y)$; at $(s,t)=(1,0)$ the entire
polynomial map is $U\mapsto L_j(X)U$. The lower-left
map is tested at $(s,t)=(0,1)$ and is invertible if $L_j(Y)$
is invertible. Thus the two off-diagonal blocks are arbitrary
for a common generic nonzero $(s,t)$ when both end coefficients
are invertible; if the lower-left block is zero only the first
one is needed. This is the same-slot block construction of
\cite[Proposition~2.1]{VitasAsymptotic}.

Let $g=\max_\lambda\dim\ker(A-\lambda I)$ for $A\in M_n$ and put
$r=n-g$. For $k\le r$ the leading $k\times k$ corner varies
dominantly on the conjugacy class of $A$. Indeed, the invariant
factor decomposition gives $g$ cyclic summands of $K^n$ over $K[A]$.
Choose their generators among the last $n-k$ basis vectors.
If $Z\in M_k$ annihilates the differential of the corner map, then
\[
 0=\tr((Z\oplus0)[X,A])=\tr([A,Z\oplus0]X)\quad(X\in M_n).
\]
Thus $Z\oplus0$ is $K[A]$-linear and kills the generators. Hence
$Z=0$, proving the assertion.
Proceed by strong induction for $n\ge2m$.
If $g\ge m$, choose $m$ eigenvectors for the same eigenvalue.
The leading block is scalar and the lower-left block is zero;
use its regular scalar preimage in size $m$ and any preimage
of the trailing block in size $n-m$, known by induction.
If $g<m$, both $p=\lfloor n/2\rfloor$ and
$q=\lceil n/2\rceil$ satisfy $m\le p,q\le r$.
The conditions that the two corners belong to $O_p,O_q$
are nonempty open conditions on the same irreducible
basis-change group. Choose a basis satisfying both and join
the two blocks. In either case $A$ is an actual value.
\end{proof}

\begin{proposition}[Endpoint matrix and regular border extension]
\label{prop:endpoint-extension}
Let $f\in P_d$, $d\ge3$, and suppose that $f(\mathbf A)=N$
is a nonzero rank-one square-zero value on $M_n$ with
$df_{\mathbf A}$ onto $M_n$ (or onto $\slm_n$ if $f$
is traceless both on $M_n$ and on the target order).
For $i\ne j$ define the $n$ by $n$ matrix $C_{ij}$ by summing the words of $f$ beginning with $x_i$
and ending with $x_j$, deleting these two letters and evaluating
the middle word on $\mathbf A$. Put $C_{ii}=0$,
$C=(C_{ij})\in M_{dn}$ and
\[
 A_r=(A_1,\ldots,A_d),\quad A_c=\begin{pmatrix}A_1\\ \vdots\\ A_d\end{pmatrix},
 \qquad L=A_rC,\quad R=CA_c.
\]
Assume $\rank L=\rank R=n$ and set
$r=\rank C-2n+1$. For $1\le k\le r$ there exists a preimage
of $N\oplus0_k$ on $M_{n+k}$ at which the differential maps
onto $M_{n+k}$ (respectively $\slm_{n+k}$).
In particular for $k=1$ it suffices that $\rank C\ge2n$,
which holds if two blocks $C_{ij},C_{j\ell}$ are
invertible ($i\ne j$, $j\ne\ell$).
\end{proposition}
\begin{proof}
Since $A_rCA_c=N$ has rank one, the map
$\bar C:\ker L\to K^{dn}/\im R$ satisfies
\[
 \rank\bar C=\dim C(\ker L)-\dim(C(\ker L)\cap\im R)
 =(\rank C-n)-(n-1)=r.
\]
Choose a block row $W$ with $WR=0$ and
$WC|_{\ker L}$ onto $K^k$. Set
$B_i=\left(\begin{smallmatrix}A_i&0\\W_i&0\end{smallmatrix}\right)$.
Then $f(\mathbf B)=N\oplus0_k$. Upper-right increments
$U$ give right blocks $(LU,WCU)$, hence both arbitrarily.
Old-block increments correct the upper-left block
by $df_{\mathbf A}$ (the remaining correction
has trace zero in the traceless case); increments
of $W$ correct the lower-left block by $\delta W R$.
This proves regularity and the image conclusion by
the rank-one criterion. The two-block example is a
triangular minor since $C_{jj}=0$.
\end{proof}

In degree seven, rotating words to start at a fixed
letter identifies $\pi s_7$ with $7s_6$. By
Lemma~\ref{lem:triangle-gap-new}, the trace on $M_3$ vanishes
exactly when $\pi f\in K\pi s_7$. If $\pi f\notin K\pi s_7$,
Theorem~\ref{thm:septic-three} gives the full image in size
three. After sizes four and five have been treated,
Theorem~\ref{thm:blocks} gives it for every $n\ge6$.
If $0\ne\pi f\in K\pi s_7$, the trace first becomes nonzero on
$M_4$; the finite seeds are sizes four through seven, then
Theorem~\ref{thm:blocks} applies for $n\ge8$.

\begin{proposition}\label{thm:septic-three-paths}
Let $n\ge4$. Every nonzero proper $f\in J^3\cap P_7$ has image $V_f$.
\end{proposition}
\begin{proof}
If $f$ is traceless, apply Lemma~\ref{lem:septic-open-symbol}.
Otherwise properness and Lemma~\ref{lem:triangle-gap-new} yield
\[
 \tr f\not\equiv0\ \Longrightarrow\ \pi f\ne0
 \ \Longrightarrow\ \exists F\text{ a chart with }\tr F\not\equiv0
 \ \Longrightarrow\ \exists\text{ an open order in }F.
\]
The last step uses specialization to a triangle.
Apply Theorem~\ref{thm:chart-unified} in either case.
\end{proof}

For a nonproper septic, we can now determine the images of its
unit restrictions by returning to the proper case.

\begin{lemma}\label{bridge}
If $q$ is proper, replacing one input by a commutator of two
fresh inputs preserves properness and the entire value set.
In particular, for $n\ge4$ every nonzero $q\in W_6$ has image $V_q$.
\end{lemma}
\begin{proof}
Put $q^+(X,Z,\ldots)=q([X,Z],\ldots)$. A unit kills either the bracket or $q$, so $q^+$ is proper.
By Lemma~\ref{lem:hollow} and conjugation there exist $X,Z$ with
$[X,Z]=A-\tr(A)I/n$. Since $q$ is proper, we have
\[
 q(A,\ldots)=q([X,Z],\ldots)=q^+(X,Z,\ldots)
 \quad\Longrightarrow\quad \Val_n(q)\subseteq\Val_n(q^+)\subseteq\Val_n(q).
\]
For nonzero $q\in W_6$, the polynomial $q^+$ belongs to $J^3$
and has degree seven. For $n\ge4$, $q$ has degree $6<2n$ and so
cannot be an identity. Thus $q^+$ is a nonidentity as well, and
Proposition~\ref{thm:septic-three-paths} applies.
\end{proof}

\begin{theorem}\label{thm:septic-higher}
If $n\ge4$ and $0\ne f\in P_7$, then $\Val_n(f)=V_f$.
\end{theorem}
\begin{proof}
The inequality $7<2n$ excludes nonzero identities.
Theorem~\ref{thm:two-edge-restrictions} and
Proposition~\ref{thm:septic-three-paths} reduce
to $f\in J^3$ with some $Q_i=f|_{x_i=1}\ne0$. For each such $i$,
\[
 V_{Q_i}\overset{\text{Lemma~\ref{bridge}}}=\Val_n(Q_i)
   \ \subseteq\ \Val_n(f)\ \subseteq\ V_f.
\]
If $\tr f\equiv0$ or some $\tr Q_i\not\equiv0$, the two
end spaces coincide. Otherwise $\tr f\not\equiv0$ and every
$Q_i$ is traceless. Apply Theorem~\ref{thm:all-unit-restrictions}.
\end{proof}

\begin{proof}[Proof of Theorem~A]
For $n=1$ we have $\Val_1(f)=f(1,\ldots,1)K$.
For $n=2$ apply \cite[Theorem~2]{KMR}. Suppose $n\ge3$.
An identity has image $\{0\}$. Otherwise
Theorems~\ref{thm:septic-three} and~\ref{thm:septic-higher}
give the assertion for $d=7$, hence also for $d<7$ by the
substitution $f\mapsto f^\sharp$.

The identity assertion follows from Amitsur--Levitzki,
Lemma~\ref{lem:triangle-gap-new} and the basis in
Section~\ref{sec:kernel}, where we use Leron's dimension formula.
Marking the first letter identifies $C_d$ with $P_{d-1}$ and gives
\[
 \tr f\equiv0\iff G_1\in P_{d-1}\cap\Id(M_n)
 =\begin{cases}Ks_6,&(d,n)=(7,3),\\0,&\text{otherwise}.\end{cases}
\]
Since $\pi s_7$ corresponds to $7s_6$, the trace assertions follow.
\end{proof}

\section{One and two active inputs}\label{app:two-input}
\label{app:elementary-two-input}

\begin{theorem}\label{thm:two-edge-restrictions}
Let $n\ge3$ and let $f$ be an ordinary multilinear polynomial
of positive degree $d$ that does not vanish identically on $\UT_3$.
Suppose that $d\le2n+1$ or that $\tr f\equiv0$ on $M_n$.
Then there is a tuple $\mathbf A$ at which $f(\mathbf A)$ has rank
one, $f(\mathbf A)^2=0$, and $(df)_{\mathbf A}$ maps onto $V_f$.
In particular $\Val_n(f)=V_f$.
\end{theorem}

We construct a tuple with value $N=e_1\rho$, where $\rho\ne0$
and $\rho_1=0$. Thus $\rank N=1$ and $N^2=0$. We first vary
the active inputs and conjugate the tuple. If necessary, we then
vary passive inputs to recover the trace.

Only Lemma~\ref{lem:septic-two-marker} uses the bound on $d$.
No bound is needed if $f$ is nonzero on $\UT_2$ or some two-input
chart has nonzero trace. The passive entries are independent.
Thus relabeling preserves nonvanishing, and we may apply
Lemma~\ref{lem:rank-principle} throughout.

The following row argument also applies to three active inputs. Suppose that, as one input varies, the output rows vary
independently in hyperplanes $H_i\subset K^n$. Deleting coordinate
$i$ gives an isomorphism from $H_i$ onto $K^{n-1}$. Assume that the
other inputs vary in an irreducible family invariant under relabeling
the vertices, and that generically $\sum_i H_i=K^n$.

If $H_i=\{\rho:\rho_i=0\}$ for all $i$, the slot gives every
hollow matrix. Choose $N=e_1\rho$ with $\rho_1=0$ and all
other entries of $\rho$ nonzero. For $i>1$,
\[
 \operatorname{diag}([E_{i1},N])=\rho_i(E_{ii}-E_{11})
 \quad\Longrightarrow\quad \mathcal H_n+[M_n,N]=\slm_n.
\]
Otherwise write $H_i=\{\rho\mid\rho w_i=0\}$ with $(w_i)_i=1$.
By relabeling, all coordinates of every $w_i$ are generically
nonzero. Let $p_i$ delete coordinate $i$. We claim that
$p_iw_i,p_iw_j$ are generically independent for $i\ne j$.
Indeed, dependence for one ordered pair implies dependence for all.
If $p_iw_j=c p_iw_i$ and $p_jw_i=d p_jw_j$, comparison at a third
coordinate gives $cd=1$. Hence $w_j=cw_i$ for every pair,
contrary to $\sum_iH_i=K^n$.

It follows that $H_1\cap\{\rho:\rho_1=0\}$ lies in none of the
other $H_i$. Choose $\rho$ in this intersection outside their union
and take $N=e_1\rho$. For $i>1$, the $i$th row of
$[E_{i1},N]=e_i\rho-\rho_iE_{11}$ lies outside $H_i$.
For any $j$ with $\rho_j\ne0$, the bracket $[E_{jj},N]=-\rho_jE_{1j}$
supplies the last missing direction in row one since $(w_1)_j\ne0$.

Apply this argument to $f$. If $f(I,\ldots,I)=cI$ with $c\ne0$,
then $f(X,I,\ldots,I)=cX$ and we take $X=c^{-1}E_{12}$.
Otherwise $f$ vanishes on commuting tuples.
If $f\notin\Id(\UT_2)$, expansion along $12$ gives a slot $X$
whose restriction with all other inputs diagonal satisfies
\[
 E_{ij}\longmapsto c_{ij}E_{ij},\qquad
 \prod_{i\ne j}c_{ij}\not\equiv0.
\]
Apply the coordinate hyperplane case with $X$ supported on the
first row and the diagonal.

If the chart is traceless but $f$ is not, let $S$ be an
inclusion-minimal set of passive slots whose variation restores
nonzero trace. It exists by allowing all slots to vary. Since
$\tau_S$ is linear in $X$,
\[
 \tau_S\not\equiv0\quad\Longrightarrow\quad
 \exists\,E_{ab}:\ \tau_S|_{X=E_{ab}}\not\equiv0.
\]
A permutation puts $E_{ab}$ in the first row or on the diagonal.
The diagonal of $X$ is free, so the trace test and rank test are
both nonzero on the same row family. Lemma~\ref{np:trace-lift}
gives the missing direction, and Corollary~\ref{cert} gives
the image in either trace case.

Henceforth suppose that $f$ is an identity of $\UT_2$. Expanding
on $\UT_3$ along $12,23$ selects two inputs $X,Y$ giving a nonzero
chart $F$. Whenever possible, choose a chart of nonzero trace.
The diagonal parts of $X,Y$ do not affect $F$, since a single
nonloop edge gives an evaluation on a copy of $\UT_2$. For $r\ne t$
there are two ways to label the path from $r$ to $t$ through $s$.
They give
\[
 F_{rt}=\sum_{s\ne r,t}
 \bigl(a_{rst}X_{rs}Y_{st}+b_{rst}Y_{rs}X_{st}\bigr)\quad(r\ne t).
\]
For the closed path from $r$ through $s$ back to $r$, the product
$X_{rs}Y_{sr}$ contributes $A_{rs}E_{rr}+B_{rs}E_{ss}$.
Write $x,y,z$ for the passive data at three vertices and
$a(x,y,z),b(x,y,z)$ for the open coefficients. Identifying the
first and last vertices gives the closed coefficients and their sum
\[
 A(x,y)=a(x,y,x),\qquad B(x,y)=b(y,x,y),\qquad T=A+B.
\]
Thus a nonzero closed coefficient requires a nonzero open coefficient,
and the chart is traceless precisely when $T=0$. Interchanging
$X,Y$ if necessary, we may assume $a\ne0$.

If $b=0$, a cycle $\sigma$ through the vertices other than $i$
tests the row projection:
\[
 \dot X_{ij}\longmapsto
 a_{i,j,\sigma j}Y_{j,\sigma j}\,\dot X_{ij}
 \quad\text{in coordinate }\sigma j.
\]
This weighted permutation gives the isomorphism off coordinate
$i$. If $T=A\ne0$, test spanning separately on a cycle through
all $n$ vertices: $X_{i,i-1}Y_{i-1,i}$ supplies the $i$-axis.
Thus $\sum_i H_i=K^n$ generically. If $T=0$, then
$H_i=\{\rho:\rho_i=0\}$. Apply the row argument; if a trace
lift is needed, $Y$ is unrestricted and $\tau_S$ is linear in $X$.

Now suppose $a,b\ne0$. We choose a family for which $X$ has only
a first row and $Y$ acts on the complementary block, apart from
their arbitrary diagonal parts. More precisely, set $X_{1j}=u_j$
for $j\ne1$, take $Y=0\oplus W$ with $W$ hollow, and set the
other off-diagonal entries to zero. We leave the two diagonals
free for the trace calculation. The value $N$ is supported on
the first row and has $N_{11}=0$.

Varying the first row and column of $X$ gives the corresponding
off-diagonal borders independently. The two matrices of coefficients,
$(a_{1st}W_{st})$ and $(b_{rs1}W_{rs})$, are generically invertible,
as a cycle on the lower vertices shows. Thus $N_{1j}\ne0$ generically
for all $j\ne1$. To fill the remaining coordinates we use the lower
hollow block $H$ of $\dot X$, the entries $z_j=\dot Y_{j1}$ and
the orbit directions $o_j=[E_{j1},N]$.

\begin{lemma}\label{mx:quotient-induction}
Suppose these variations generically span the target modulo the
two borders in some size at least three. Then they do so in every
larger size. Here the target is $\slm_n$ if $T=0$ and $M_n$
otherwise. In the latter case assume $B\ne0$.
\end{lemma}
\begin{proof}
Adjoin $v$ and specialize $W=W_0\oplus0$. Old columns do not
affect $vv$. The new off-diagonal borders are
\[
 R:\ H_{vs}\longmapsto (a_{vst}W_{st})_{t},
 \qquad
 S:\ H_{sv}\longmapsto (b_{rsv}W_{rs})_{r}.
\]
On a cycle through the old lower vertices, $R$ and $S$ are
weighted permutation matrices. For the old minor $\Delta$ we obtain
\[
 \Delta\det R\det S\not\equiv0.
\]
If $B\ne0$, use $z_v$ with coefficient $B_{1v}u_v$ to prescribe
the $vv$-entry. Correct the old projection and then the two borders.

If $B=T=0$, both closed coefficients vanish. Only the $o_j$
affect the diagonal, and their diagonal parts are independent.
The hypothesis in the starting size therefore implies that $H,z$
alone fill the hollow lower block. The same induction extends this
last assertion to larger sizes, where we use the $o_j$ at generic
$W$ to obtain the traceless diagonal.

The specialization $W=W_0\oplus0$ tests only the indicated minor
in the lower block and any required diagonal entries. The original
border maps can be singular there. Returning to unrestricted hollow
$W$, we can require that minor, both original border determinants
and all $N_{1j}$ for $j\ne1$ to be nonzero together.
\end{proof}

To start the induction in size three, write $X_{12}=u,X_{13}=v$,
$Y_{23}=w,Y_{32}=s$ and $p=N_{12}=a_{132}vs$, $q=N_{13}=a_{123}uw$.
On the diagonal entries $22,33$ the variations $H_{23},H_{32}$ give
the two columns of
$\left(\begin{smallmatrix} A_{23}&B_{32}\\B_{23}&A_{32}\end{smallmatrix}\right)$
multiplied by $s,w$, respectively. The other variations give
\[
\begin{array}{c|rrrr}
 &z_2&z_3&o_2&o_3\\ \hline
 11&A_{12}u&A_{13}v&-p&-q\\
 22&B_{12}u&0&p&0\\
 33&0&B_{13}v&0&q\\
 23&C&0&q&0\\
 32&0&E&0&p
\end{array}
\qquad C=b_{213}v,\quad E=b_{312}u.
\]
If $\Delta=A_{23}A_{32}-B_{23}B_{32}\ne0$, we can prescribe
$22,33$ independently. On $11,23$ the columns $z_2,o_2$ have determinant
\[
       A_{12}u q+pC=A_{12}a_{123}u^2w+a_{132}b_{213}v^2s\ne0.
\]
The column $z_3$ then gives the remaining entry $32$. In this case
we may interchange the slots at the outset to ensure $B\ne0$.
Lemma~\ref{mx:quotient-induction} and Corollary~\ref{cert} apply.

For a related two-input construction, see
\cite[Lemma~6]{TangFiveSix}. Here we need both choices of the
input on the first row.

\begin{lemma}\label{np:bidirectional-control}
If $T=0$, either $X$ or $Y$ may be chosen as the input supported
on the first row off the diagonal. On a nonempty open subset of
either family, variations in both inputs together with conjugation
span $\slm_n$.
\end{lemma}
\begin{proof}
For $A=-B\ne0$, the $H$-columns give $E_{22}-E_{33}$.
Modulo this line in the first case, the required minors are
\[
\begin{array}{c|c|c|c}
 &\text{rows}&\text{columns}&\text{determinant}\\ \hline
 A=-B\ne0 &11,23,32&z_2,o_2,z_3&E(A_{12}uq+pC)\\
 A=B=0 &23,32,22,33&z_2,z_3,o_2,o_3&CEpq
\end{array}
\]
Both are nonzero. Apply Lemma~\ref{mx:quotient-induction} in
either order of the active letters.
\end{proof}

When $T=0$ but $f$ has nonzero trace, we must detect that trace
on one of these two families. The following lemma reduces the
problem to placing the two active inputs on a simple cycle.

\begin{lemma}\label{lem:septic-two-marker}
Let $H$ be a linear combination of traces of multilinear words
in $k\ge3$ unrestricted inputs and $j$ diagonal inputs on $M_n$,
where $n\ge3$ and $k+j\le2n+1$. If $H\ne0$, then $H$ is nonzero
at a tuple in which $\ell$ unrestricted inputs are the matrix units
of a directed cycle on $\ell$ distinct vertices and all remaining
inputs are diagonal, for some $3\le\ell\le\min(k,n)$.
\end{lemma}
\begin{proof}
Assume all the indicated evaluations vanish. Multiplying one
unrestricted input on the left by $2n+1-k-j$ new diagonal inputs
preserves this property. Setting them equal to $I$ recovers $H$.
We may therefore assume $k+j=2n+1$.

Fix a cyclic order $\alpha$ of the $k$ unrestricted letters.
The diagonal letters occur in the $k$ gaps between successive
letters of $\alpha$. Assign a vector in $K^j$ to each gap and
replace each diagonal letter by the corresponding coordinate of
its gap vector. Summing with the original coefficients gives a
homogeneous polynomial $P_\alpha$ of degree $j=2n+1-k$. For example,
$D_i$ between $E_{ab}$ and $E_{bc}$ contributes $(D_i)_{bb}$.
Thus on a closed walk we recover the contribution of $\alpha$
by substituting the data at the vertex of each gap.
Write $S_\alpha$ for the analogous polynomial for $\tr s_{2n+1}$.

We induct on $k$. For $3\le k\le n$, a simple $k$-cycle isolates
$\alpha$ and leaves the gap vectors independent, so $P_\alpha=0$.
For $k>n$ we will show that $P_\alpha=q_\alpha S_\alpha$ for some
$q_\alpha\in K$, independent of $\alpha$ once $k\ge n+2$.

Making an unrestricted letter $l$ diagonal preserves the vanishing
condition. In the shorter order $\beta=\alpha\setminus l$ take
the coefficient of the new diagonal letter in the gap formerly
occupied by $l$. This gap specifies exactly where to reinsert $l$.
The resulting coefficient is therefore $P_\alpha$ with the two gap
vectors on either side of $l$ identified. The same rule holds for
$S_\alpha$.

For $k=n+1$ each gap identification kills $P_\alpha$.
By the cyclic difference test,
\[
 P_\alpha\in\bigwedge^n(K^n)^*=K S_\alpha.
\]
To see that $S_\alpha$ spans this line, after identification
$n+1$ passive letters occupy $n$ gaps. Two in the same gap
can be interchanged, which cancels their terms. Before
identification, placing $n$ passive letters in distinct gaps
gives a nonzero coefficient: all rotations of one word have
the same sign.

Now let $k\ge n+2$. By induction, on each identification
$P_\alpha$ is a multiple of $S_\alpha$. To compare the multipliers
for two consecutive identifications, impose both at once. There
remain $k-3\ge j$ gaps whose vectors have not been identified with
any others. Placing the diagonal letters in distinct such gaps
gives a monomial that determines every placement. Only rotations
of one word contribute, all with the same sign, even when $j=0$.
Thus $S_\alpha$ is nonzero on this intersection and the two
multipliers agree. Call the common multiplier $q_\alpha$.

Put $R=P_\alpha-q_\alpha S_\alpha$. For the independent successive
gap differences $D_i$, let $I_i$ be the ideal of their coordinates.
The variable sets are disjoint, so
\[
 R\in\bigcap_{i=1}^{k-1}I_i=\prod_{i=1}^{k-1}I_i,\qquad
 j<k-1\quad\Longrightarrow\quad R=0.
\]
For adjacent letters in $\alpha$, delete the same letter before
and after interchanging them. Both orders give the same shorter
order. Its multiplier applies to both insertion gaps since the
corresponding restrictions of $S_\alpha$ are nonzero by the
preceding placement argument. Thus $q_\alpha$ is invariant under
adjacent transpositions and hence independent of $\alpha$.

For $k=n+1$ the alternating forms vanish on every closed walk on
$n$ vertices, since the differences span at most $n-1$ dimensions.
For $k\ge n+2$ the common multiplier gives
$H=q\,\tr s_{2n+1}=0$ by Amitsur--Levitzki \cite{AL}. This proves
the lemma since multilinearity reduces every evaluation to closed
walks.
\end{proof}

Return to the case $T=0$. If $\tr f\equiv0$,
Lemma~\ref{np:bidirectional-control} and Corollary~\ref{cert}
suffice. Otherwise choose an inclusion-minimal set $S$ of passive
inputs as before. Apply Lemma~\ref{lem:septic-two-marker} to
$\tau_S$ with $k=2+|S|\ge3$ unrestricted inputs. This is the only
use of $d\le2n+1$. If both $X,Y$ occur as edges of the simple
cycle, the tail of one is distinct from both endpoints of the
other, since the cycle has length at least three. Label this tail
$1$ and use its edge for the first row. If only one is an edge,
use it for that row. If neither is an edge, either family works.
Both diagonal parts are free. Thus $\tau_S$ is nonzero on one of
the two families and Lemma~\ref{np:trace-lift} applies.

Suppose that $T\ne0$. The preceding rank tests leave a
single family of possible coefficients. Keeping $X,Y$ free, set as many passive inputs
as possible equal to $I$ while preserving $T\ne0$. The restricted
polynomial is still an identity of $\UT_2$. For the remaining $m$
passive inputs, multilinearity and maximality give
\[
 T(x,y)=\kappa\prod_{l=1}^m(x_l-y_l),\qquad
 T(y,x)=\varepsilon T(x,y),\quad\varepsilon=(-1)^m.
\]
Indeed, if $x_l=y_l$, the closed walk sees only a scalar in that
slot, so its trace vanishes by maximality. This gives one factor
$x_l-y_l$ for each $l$ without requiring a classification in
lower degree. If only one open order remains, the row hyperplane
argument applies. If both remain and $\Delta\ne0$, we have already
proved the assertion by the calculation in size three.

Suppose then that $\Delta=0$. Substituting $B=T-A$ and using
$T(y,x)=\varepsilon T(x,y)$ gives $B(x,y)=\varepsilon A(y,x)$.
Since $T\ne0$, neither coefficient vanishes identically.
In the three-vertex calculation set $L=pC/q$, $R=qE/p$. Use the
orbit columns to eliminate entries $23,32$ from $z_2,z_3$.
For a variation $M$ of the output, the coordinate
$A_{32}M_{22}-\varepsilon A_{23}M_{33}$ vanishes on the line
supplied by $H$. On $11$ and this coordinate the remaining two
columns give
\[
 \begin{pmatrix}
 A_{12}u+L & A_{13}v+R\\
 A_{32}(\varepsilon A_{21}u-L)&
 A_{23}(-A_{31}v+\varepsilon R)
 \end{pmatrix}.
\]
A nonzero determinant suffices as before.
For clarity, the terms involving both $L$ and $R$ combine to
$(A_{32}+\varepsilon A_{23})LR$. Since $LR=CE$ and the weights
of $L$ and $R$ in $s/w$ are opposite and nonzero,
the coefficient multiplying $R$ is
$\varepsilon u(A_{23}A_{12}-A_{32}A_{21})$. If the determinant
vanishes identically, the quotient $A(x,y)/A(y,x)$ therefore
agrees with $A(z,y)/A(y,z)$ for independent $x,y,z$. It depends
only on $y$, and swapping the variables takes it to its inverse.
It is a constant in $\{1,-1\}$. As $T=A+\varepsilon A^{\mathsf{op}}$
is nonzero, the constant is $\varepsilon$, whence $A=B=T/2$.
Here $A^{\mathsf{op}}(x,y)=A(y,x)$.

Using $M_{22}-M_{33}$ as the second coordinate now gives determinant
$2(CE-A_{12}A_{13}uv)$. Interchanging the active slots gives a
second test. If both determinants vanish identically, then for $c=a,b$
\[
 c(y,x,z)c(z,x,y)=\frac{\kappa^2}{4}
     \prod_l (x_l-y_l)(x_l-z_l).
\]
The degree of $c(y,x,z)$ in $(x_l,y_l,z_l)$ is one. By unique
factorization it contains exactly one of $x_l-y_l,x_l-z_l$ for
each $l$. Relabeling gives a monomial in successive differences.

Both types of difference must occur. Indeed, if the first two
vertices have identical passive data, then the first edge $E_{rs}$
commutes with every passive diagonal. So does $E_{rs}+\lambda E_{rr}$,
which is diagonalizable for $\lambda\ne0$. Simultaneous diagonalization
leaves only one free input, giving zero by the $\UT_2$ identity.
Polynomial dependence on $\lambda$ gives the same conclusion at
$\lambda=0$. The argument for the other edge is identical.

Take all remaining passive inputs equal to a diagonal matrix $D$
with distinct entries. Write $\mathcal L=\ad_D$ on the hollow
space and let $s,t$ count the first differences in $a,b$, respectively.
Evaluating on a closed path fixes the two monomial constants at
$(-1)^{m-s}\kappa/2,(-1)^t\kappa/2$. Since $\mathcal L$ multiplies
each edge by the difference of its endpoint entries, setting
$U=\mathcal L^s X$, $V=\mathcal L^{m-s}Y$ and dividing by the
first constant gives
\[
 \Phi_h(U,V)=UV+(-1)^h\mathcal L^h(V)\mathcal L^{-h}(U),
 \qquad h=s+t-m.
\]
Here $U,V$ range over all hollow matrices. The operator $\mathcal L$
is invertible on that space, so $h=0$ and negative $h$ are allowed.

We use a three-cycle in two ways. For $n=3$ we vary both
inputs. For $n=4$ the same cycle occupies the lower block,
and the first row gives the desired rank-one value. To see which
directions the cycle supplies, take $V=\sum E_{i,i+1}$ on three
cyclically indexed vertices and write $\delta_i=d_i-d_{i+1}$ for
the differences of the diagonal entries of $D$. Each reverse edge
$U=E_{i+1,i}$ gives $E_{ii}+E_{i+1,i+1}$, and these span the
diagonal. Each forward edge $U=E_{i,i+1}$ gives
\[
 E_{i,i-1}+(-1)^h(\delta_{i-1}/\delta_i)^h E_{i-1,i+1}.
\]
The determinant on the backward band is $1+(-1)^h$, since only
the two cyclic matchings contribute. For odd $h$ this map has rank
two with normal vector $(\delta_i^{-h})_i$.

For $n=3$ the same construction works for both parities. Use indices
modulo three and put $e=(-1)^h$, $s_i=\delta_i^h$. We use
$B$ for the bilinear form $B(p,q)=p_1q_2+e p_2q_1$. Write
\[
 P_i=(U_{i,i+1}/s_i,V_{i,i+1}),\qquad
 Q_i=(e U_{i+1,i}/s_i,V_{i+1,i}).
\]
Direct multiplication gives
\[
\begin{aligned}
 (\Phi_h)_{i,i-1}&=s_iB(P_i,P_{i+1}),&
 (\Phi_h)_{i-1,i}&=s_{i+1}B(Q_i,Q_{i+1}),\\
 (\Phi_h)_{ii}&=z_i+z_{i-1},&
 z_i&=s_iB(P_i,Q_i).
\end{aligned}
\]
Choose a row $\eta$ with $\sum_i\eta_i=0$, all $\eta_i\ne0$ and
$r_i=\eta_{i-1}/s_i$ pairwise distinct. This requires avoiding
only finitely many lines in a plane. We need pairwise independent
vectors $P_i$ with $B(P_i,P_{i+1})=r_i$. If $e=-1$, the form
$B$ is the determinant. Choose $P_0,P_1$ with determinant $r_0$
and solve the other two equations for $P_2$. If $e=1$, take
$P_i=(1,t_i)$ with $t_i+t_{i+1}=r_i$. Setting $Q_i=-P_{i+1}$
now gives $z_i=-\eta_{i-1}$. The two off-diagonal entries displayed
above equal $\eta_{i-1},\eta_i$, respectively, and
$z_i+z_{i-1}=\eta_i$. Hence
$\Phi_h=(1,1,1)^{\mathsf T}\eta$ has rank one and square zero.

Write $P_i=(x_i,y_i)$, $Q_i=(u_i,v_i)$ and
$\Delta_{ij}=x_i y_j-x_j y_i$. Differentiate the three groups
$B(P_i,P_{i+1})$, $B(Q_i,Q_{i+1})$, $B(P_i,Q_i)$ in this order, with
$i=0,1,2$ in each group, before substituting $Q_i=-P_{i+1}$.
Use all six $P$ columns followed by $u_0,v_0$ and either $u_1$
or $v_1$. The two minors are
\[
 (D_u,D_v)=\Delta_{01}\Delta_{02}^2\Delta_{12}(y_0,e x_0).
\]
Indeed, add mixed row $i$ to row $i$ of the first group. On the $P$ columns,
the modified row $i-1$ and mixed row $i$ now give just
\[
 \begin{pmatrix}e y_{i-1}&x_{i-1}\\-y_{i+1}&-e x_{i+1}\end{pmatrix}
 \quad\text{on }P_i.
\]
The determinants of these blocks are $\Delta_{i-1,i+1}$.
Moving the $Q$ group to the end and interleaving the pairs
each contribute a minus sign. The last three rows give
\[
 \det\begin{pmatrix}
 -y_2&-e x_2&*\\0&0&-\ell\\-e y_0&-x_0&0
 \end{pmatrix}=\ell\Delta_{02},\qquad \ell=y_0\ \text{or}\ e x_0.
\]
Pairwise independence makes at least one minor nonzero. Since
$z\mapsto(z_i+z_{i-1})_i$ is invertible, the differential has rank nine.

For $n=4$ put $D=\diag(0,1,2,3)$, keep the cycle $V$ on
$1,2,3$ and take $U=\sum_{i=1}^3E_{0i}$. The value is $N=U$.
Varying $U$ on the cycle gives the three lower diagonal entries
and the backward directions computed above. Modulo the lower
diagonal, the orbit direction $[E_{i0},N]$ and the variation
of $V$ by $E_{i0}$ give, respectively,
\[
 -E_{00}+E_{i,i+1}+E_{i,i-1},\qquad
 E_{00}+a_iE_{i,i+1}+b_iE_{i,i-1},
 \quad
 a_i=(d_i/d_{i+1})^h,\quad b_i=(d_i/d_{i-1})^h.
\]
The orbit columns project onto the forward band. Subtracting
$a_i$ times the first column from the second leaves $1+a_i$ at
$00$ and $b_i-a_i$ at $(i,i-1)$. For even $h$ only the entry
$00$ is missing. For odd $h$ we also need one backward direction.
Take $i=1,2$. The rational numbers $1+a_i$ are positive, whereas
$\delta_i^{-h}(b_i-a_i)$ have opposite signs, since
$\delta_1=\delta_2=-1$ and $d_1<d_2<d_3$. The two columns therefore
give independent directions in the remaining two coordinates.

All these variations come from the original slots or from
simultaneous conjugation. Up to invertible diagonal rescalings,
the lower block of $\dot U$ and column zero of $\dot V$ give
$H,z$. We have thus filled the target modulo the borders in size
four. Lemma~\ref{mx:quotient-induction} now covers all larger sizes,
and Corollary~\ref{cert} completes the proof of
Theorem~\ref{thm:two-edge-restrictions}.

\section{One slot and the two returns on \texorpdfstring{$3\times3$}{3 by 3} matrices}\label{app:three-proofs}

Fix all but one input at generic matrices. The image of the
remaining slot is a subspace of $M_3$ contained in the image of
the polynomial. We refine the argument of
\cite[Theorem~6.5]{PanFourSix} to obtain a differential criterion.

\begin{theorem}\label{m3draft:rank-six}\label{thm:original-slot-rank-six}
Let $h\in P_d$ and let $\mathcal L$ be the image of one slot on $M_3$
with the other inputs fixed generically. Put $\mathcal L_0=\mathcal L\cap\slm_3$.
If $\dim \mathcal L_0\ge5$, then $\Val_3(h)=V_h$. Equivalently, the
required slot rank is at least five for traceless $h$ and at
least six for traceful $h$.

If $\dim \mathcal L_0\ge6$, there is a tuple $\mathbf A$ such that
\[
 \rank h(\mathbf A)=1,\qquad h(\mathbf A)^2=0,\qquad
 \im(dh)_{\mathbf A}=V_h.
\]
\end{theorem}

\begin{proof}
Since $\tr|_{\mathcal L}\ne0$ generically if and only if $\tr h\not\equiv0$,
we have $\dim \mathcal L_0=\dim \mathcal L-\epsilon$. We use cyclic descent to
study the rank-one locus in a subspace of $\mathcal L_0$.

Take independent $u,t,\mathbf z$ and a primitive cube root $\zeta$.
Set
\[
 \begin{gathered}
 L=K(u,t,\mathbf z),\quad F=K(u^3,t,\mathbf z),\quad
 U=\diag(u,\zeta u,\zeta^2u),\quad V=E_{12}+E_{23}+tE_{31},\\
 \sigma(u)=\zeta u,\quad \sigma|_F=1,\qquad
 V^3=tI,\quad VUV^{-1}=\sigma(U).
 \end{gathered}
\]
For each $j$ the three $U^iV^j$ give a Vandermonde basis of
one band over $L$. Consequently
\[
 D=\{T\in M_3(L):\sigma(T)=VTV^{-1}\}
   =\bigoplus_{0\le i,j<3}F\,U^iV^j,\qquad
 \{\tr T,\det T:T\in D\}\subseteq F.
\]
The descent condition fixes the nine coefficients, and
conjugation preserves trace and determinant.

Let $\nu_t$ be the order at $t=0$. Since $\sigma$ fixes $t$,
\[
 \nu_t(\operatorname{Norm}_{L/F}c)=
 \sum_{i=0}^2\nu_t(\sigma^i c)=3\nu_t(c)\qquad(c\in L^\times).
\]
In particular $\operatorname{Norm}_{L/F}c=t^e$ implies $3\mid e$.
Expand each frozen input in this basis with nine independent
coefficients from $\mathbf z$. The change of coordinates over
$K(u,t)$ preserves the slot rank and the rank of its trace row.
Choose a five-dimensional traceless $F$-subspace $W$ of the slot
image on $D$. Take $S=W$ if $h$ is traceless. Otherwise adjoin
one value of nonzero trace. Thus
\[
 W=S\cap\ker\tr,\qquad \dim_F S=5+\epsilon.
\]

To find a rank-one matrix $xy^{\mathsf T}$ in $W$ after scalar
extension, we use $\tr(Txy^{\mathsf T})=y^{\mathsf T}Tx$.
Since $D\otimes_F L\simeq M_3(L)$, the trace pairing becomes
nondegenerate after scalar extension and hence is nondegenerate on $D$ over $F$.
The four-dimensional space $W^\perp$ contains $I$ because $W$ is traceless. We will
also need the same calculation in dimension three. For $k=3,4$,
take any $F$-independent $T_1=I,T_2,\ldots,T_k$ in $D$ and set
\[
 A_k(x)=[T_1x,\ldots,T_kx],\qquad
 \sigma(A_k)(x)=V A_k(V^{-1}x).
\]
Suppose the generic rank is $r<k$. The exterior product of
$r$ independent rows, divided by the gcd of its coordinates,
is a primitive homogeneous vector $p$ of degree $e\le r$.
Its line depends only on the row space, so
\[
 \sigma(p)(x)=c\,p(V^{-1}x),\qquad
 p(x)=\operatorname{Norm}_{L/F}(c)t^{-e}p(x).
\]
Indeed both sides of the first proportionality are primitive
before scaling, so $c\in L^\times$ by unique factorization.
Iterating three times gives the second identity. Thus $3\mid e$.
Degree zero would give a constant proper row space and hence
a constant relation among the $T_i$, which remain independent
over $L$. Therefore $r=e=3$. For $k=3$ this rules out rank
loss. For $k=4$ the cubic maximal minors are coprime, also
over an algebraic closure $E$ of $L$ by taking the product
of the distinct normalized conjugates of any common factor.

Choose $T_1=I,T_2,T_3,T_4$ as a basis of $W^\perp$.
The maximal minors of $A_4(x)$ have no common factor, hence
\[
 \mathcal Z_4=\{[x]\in\mathbb P^2_E:\rank A_4(x)<3\}
 \quad\text{is finite}.
\]
A curve in $\mathcal Z_4$ would give a common factor. The transpose test
uses
\[
 \sigma(T_i^{\mathsf T})=V^{-\mathsf T}T_i^{\mathsf T}V^{\mathsf T},
 \qquad (V^{-\mathsf T})^3=t^{-1}I.
\]
Its norm obstruction is $t^{-e}$ in place of $t^e$. In particular
$\rank A_4(x)\le 1$ is impossible: its projective left kernel
would give a line in the finite transpose locus. Thus
\[
 [xy^{\mathsf T}]\in\mathbb P(W_E)
   \ \Longleftrightarrow\ y^{\mathsf T}A_4(x)=0,\qquad
 [x]\in\mathcal Z_4,\quad [y]\in\mathbb P(\ker A_4(x)^{\mathsf T}).
\]
The left kernel at each $[x]\in\mathcal Z_4$ is one-dimensional.
The section is nonempty: four hyperplanes meet the
four-dimensional Segre variety in $\mathbb P^8$.
Since $(xy^{\mathsf T})^2=(y^{\mathsf T}x)xy^{\mathsf T}$,
$S_E\cap\mathcal O$ is precisely this finite collection of lines
with the origin removed. Locally its codimension in $S_E$ is
$\dim S-1=4+\epsilon$. The slot contains $S_E$, so criterion
\textup{(I)} gives actual values over $E$. The preimage equations
for any target over $K$ then have a $K$-solution by the
Nullstellensatz.

For the differential assertion take $\dim_F W=6$ in
the preceding construction. Such a choice is possible over $F$
because extending scalars preserves the ranks of the slot and its
trace row. Now $W^\perp=\langle I,T_2,T_3\rangle$.
The cubic
\[
                g(x)=\det[x,T_2x,T_3x]
\]
is nonzero by the exterior product argument. It has no repeated
factor over $E$. Indeed a repeated factor of a cubic would be a
line, unique and therefore defined over $L$ after normalization.
Its equation $l$ would satisfy $\sigma(l)(x)=c\,l(V^{-1}x)$ by
the transformation law for $g$. This would give
$\operatorname{Norm}_{L/F}(c)=t$, contradicting the divisibility
condition above.

Choose a smooth point $[x]$ on $g=0$ over $E$. The three columns
have rank two there, since at rank one all first derivatives of
the determinant vanish. Let $y^{\mathsf T}$ span their left kernel.
Near $([x],[y])$ two of the equations $y^{\mathsf T}A_3(x)=0$
determine $[y]$ using a nonzero $2\times 2$ minor. The remaining
equation is $g=0$ up to a unit. Hence the projective rank-one
section is locally a graph over this smooth curve. Its affine cone
is smooth of dimension two at $N=xy^{\mathsf T}$. Since the
nonzero traceless rank-one matrices form a single orbit, we get
\[
 \dim(W_E\cap[M_3(E),N])=2,\qquad
 W_E+[M_3(E),N]=\slm_3(E)
\]
by $6+4-2=8$. Indeed the minors define the rank-one locus near
$N$, and trace already vanishes on $W_E$, so the tangent space
of the intersection is $W_E\cap[M_3(E),N]$. Varying the free slot
supplies $W_E$, and \textup{(O)} supplies the orbit tangent.
If $\tr h\not\equiv0$, the same slot also gives a direction of
nonzero trace. We can express all requirements on the original
tuple by the vanishing of the $2\times2$ minors and the trace,
together with the nonvanishing of one entry and one maximal Jacobian
minor. The Nullstellensatz again gives a tuple over $K$.
\end{proof}

\paragraph{A joint differential test for a hollow slot.}
Let $\mathcal H_3$ be the space of hollow matrices. Suppose
at a fixed background that one slot maps a linear subspace
$U$ isomorphically onto $\mathcal H_3$ by $B$. For a variation
$Z$ of another slot write $D_Zh(X)$ for the response at $X\in U$.
If $\ell=\tr(D_Zh)\circ B^{-1}$ is nonzero on $\mathcal H_3$,
then a rank-one square-zero value has differential rank nine.
Indeed, choose $i,j$ with $\ell(E_{ij})\ne0$ and let $k$ be
the third index. Take
\[
 N=pE_{ij}+qE_{ik},\quad pq\ell(N)\ne0,\qquad X=B^{-1}N.
\]
By equivariance,
\[
 \mathcal H_3+\langle[E_{ji},N],[E_{ki},N]\rangle
 =\mathcal H_3+\langle p(E_{jj}-E_{ii}),q(E_{kk}-E_{ii})\rangle
 =\slm_3.
\]
Since $\tr D_Zh(X)=\ell(N)\ne0$, the differential is onto.
Here $B(U)=\mathcal H_3$ is essential. Surjectivity after
projection onto $\mathcal H_3$ alone does not suffice.

We now apply Theorem~\ref{thm:original-slot-rank-six} to the
three-input charts of Section~\ref{sec:mainproof} on $M_3$.
Vary one active input and fix the other two. A walk contributes
to the column indexed by its moving edge and the row indexed by
its endpoints. Its weight is the path symbol times the two fixed
edge entries. Let $M$ and $D$ be the off-diagonal and diagonal
rows of this linear map. The moving input ranges over the
six-dimensional space $\mathcal H_3$, so rank six is equivalent to
$\ker M\cap\ker D=0$. It suffices to prove that $M$ is invertible
or that $D$ is injective on $\ker M$.

The following table lists the possible walks without loops and
the information we record for each. Here $r,s,t$ are distinct.
\[
\begin{array}{ccll}
&\text{walk}&\text{type}&\text{support recorded}\\ \hline
a&rsrt&\text{first backtrack}&\text{orders}\\
b&rsts&\text{last backtrack}&\text{orders}\\
c&rsrs&\text{both backtracks}&\text{middle labels}\\
d&rstr&\text{triangle}&\text{orders}
\end{array}
\]
The path $rsrt$ returns to $r$ in its first two steps, and $rsts$
returns to $s$ in its last two.
We record a word
when its coefficient is a nonzero polynomial in the passive
diagonal entries. On $rsrs$ the outer edges coincide,
so for each middle label we add the two coefficients obtained by
exchanging the outer letters. If this sum is nonzero, one of the
two ordered coefficients is nonzero on $rsrs$. We recover that
coefficient by setting $t=s$ in $rsrt$ or $t=r$ in $rsts$.
Thus each label in $c$ is the middle letter of a word in $a\cap b$.
Each labeled three-vertex backtrack has a unique traversal from
start to finish. On a triangle the three rotations give separate
diagonal entries.

We write $0$ for an empty support and $63=2^6-1$ for the set
of all six words. For instance, $(a,b,c)=(0,63,0)$ means that
all six last returns occur and there are no other returns.

\begin{proposition}\label{thm:m3-slot-support}
Let a multilinear septic $f\in J^3$ have a three-input chart on
$M_3$ in which at least one return occurs.
Call a letter exceptional if it starts a word in $a$ or ends a
word in $b$, and write $E$ for the set of exceptional letters.
Then some original slot has generic rank at least six, or $c=0$
and one of the following holds up to relabeling and reversal.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $|E|=1$. With exceptional letter $X$, the two possibilities are
\[
 (a,b)=(\{XYZ\},\{YZX\})\quad\text{or}\quad
        (\{XYZ,XZY\},\{YZX,ZYX\}).
\]
\item $|E|=3$ and either $(a,b)=(0,63)$ or both
supports are nonempty.
\end{enumerate}
In \textup{(ii)}, if two exceptional letters each occur exactly once
in the specified positions, a slot again has generic rank at least
six. In every case where this rank bound holds, $\Val_3(f)=V_f$.
\end{proposition}

\begin{proof}
Work over the rational function field in the passive entries.
Unless otherwise stated, give the retained entries independent
weights and apply Lemma~\ref{lem:rank-principle}. Since
\[
 f^{\rm rev}(X_1,\ldots,X_7)
 =f(X_1^{\mathsf T},\ldots,X_7^{\mathsf T})^{\mathsf T},
\]
reversal interchanges $a$ and $b$ up to reversing words and
preserves slot ranks. The image assertion then follows from
Theorem~\ref{thm:original-slot-rank-six}.

The recorded supports satisfy the cut-symbol specialization
\eqref{eq:cut-symbol}; not every formal support need be realizable.
We first separate $c\ne0$ from $c=0$, and in the latter case use
the number of exceptional letters.

We first show that if $c$ is nonempty, the six off-diagonal rows
alone give an invertible matrix $M$ for some slot.

First suppose $Y,Z\in c$. Freeze $Y$ on the edges $i\to i+1$
and $Z$ on their reverses, modulo three. The two bands of $X$
map separately to the corresponding output bands. In the
positive band put $X_{i,i+1}=Y_{i,i+1}w_i$ and
$t_i=Y_{i,i+1}Z_{i+1,i}$. Dividing output $i,i+1$ by
$Y_{i,i+1}$ gives
\[
 (A_i t_{i-1}+B_i t_{i+1}+C_i t_i)w_i
       +E_i t_{i-1}w_{i-1}+D_i t_{i+1}w_{i+1}.
\]
The five coefficients correspond respectively to $ZYX\in a$,
$XYZ\in b$, $Z\in c$, $ZXY\in a$, $YXZ\in b$.
Thus all $C_i$ are nonzero. Since $Y\in c$, either $ZYX$ or
$XYZ$ occurs in both $a,b$, so at least one of $A,B$ is present.
In \eqref{eq:tri-band} put $R_i=A_it_{i-1}+B_it_{i+1}+C_it_i$.
The nonzero coefficients $[t_0^3]=C_0A_1B_2$ when both
$A,B$ occur, and $[t_0^2t_1]=C_0A_1A_2$ when only $A$
occurs, prove invertibility. In the second case the transposition
term that could use this weight requires $B_2$. Reverse the indices
for $B$ alone. The negative
band follows by reversing the vertex orientation and exchanging
$Y,Z$. The two nonvanishing conditions hold simultaneously.

Next suppose $c$ contains only one label. If a letter ends a word
in $a$ and starts a word in $b$, vary that letter and freeze the
other two on $01,10$. A path ending at $2$ uses the moving letter last. It
therefore uses its own output edge after the frozen return.
Similarly, a path starting at $2$ must use the moving letter
first. The assumed orders make these four multipliers nonzero,
since the two possible assignments of the frozen labels use
different monomials. An output on $01,10$ cannot visit $2$,
so only two-vertex walks remain. The sole middle label in $c$
selects a weighted permutation on these two coordinates, reversed
exactly when this label is the moving letter.

Otherwise the final letters of $a$ and the initial letters of $b$
form disjoint nonempty sets. Since there are three letters, one set
is a singleton. By reversal we may assume it is the first.
Label the letters so that $c=\{Y\}$ and $XYZ$ belongs to both
supports. Then $a\subseteq\{XYZ,YXZ\}$ and
$b\subseteq\{XYZ,YXZ,XZY,YZX\}$. Write $r=[YXZ\in a]$ and
$s=[YXZ\in b]$, using brackets for indicators. If $r=s=0$, vary
$X$ with $Y,Z$ on opposite bands. Both blocks are diagonal, one using $XYZ\in b$
and the other $Y\in c$ with a possible extra term from $XZY\in b$.

If $r$ or $s$ is nonzero, we vary $Z$. For distinct $i,j,k$
the only walks contributing to row $ij$ are the first return
$ikij$, the last return $ijkj$ and the two-vertex walk $ijij$.
They give the following entries.
\[
\begin{array}{c|l}
\text{column}&\text{terms, up to separate passive factors}\\ \hline
ij & X_{ik}Y_{ki}+r Y_{ik}X_{ki}+X_{ij}Y_{ji}\\
kj & X_{ij}Y_{jk}+s Y_{ij}X_{jk}\\
jk & [XZY\in b]X_{ij}Y_{kj}+[YZX\in b]Y_{ij}X_{kj}
\end{array}
\]
Take $X$ supported on $01,02,12,21$ and $Y$ on $01,10,20,21$.
Write $[ij,kl]=X_{ij}Y_{kl}$ and $t_{ij}=[ij,ji]$.
Ordering the rows and columns as $(01,21),(02,12),(10,20)$
gives a block upper triangular matrix with diagonal blocks
\[
\begin{pmatrix}t_{02}+t_{01}&s[12,01]\\{}[21,10]&r t_{02}\end{pmatrix},
\quad
\begin{pmatrix}t_{01}+t_{02}&[02,21]\\{}[12,20]&r t_{01}+t_{12}\end{pmatrix},
\quad
\begin{pmatrix}t_{12}&s[02,10]\\s[01,20]&r t_{12}\end{pmatrix},
\]
where each summand carries its own nonzero passive factor.
The middle determinant contains $t_{01}t_{12}$ exactly once.
If $r=1$, the first and third determinants contain $t_{02}^2$
and $t_{12}^2$, respectively. If $r=0$, then $s=1$ and the
off-diagonal products in both determinants are nonzero.

It remains to consider $c=\varnothing$. Call $i\to i+1$ a positive
edge and its reverse a negative edge, with indices modulo three.
In a backtrack with positive output, exactly one letter uses a
negative edge. This is the exceptional letter, the first in a
word of $a$ and the last in a word of $b$. For instance, $Z$
is exceptional in
\[
 (ZYX,ZXY)\ \text{in }a,\qquad (XYZ,YXZ)\ \text{in }b.
\]
The same rule holds with all signs reversed.

Suppose $Y,Z$ are the two exceptional letters. Vary $X$.
Its two bands contribute separately to the off-diagonal output,
even for arbitrary $Y,Z$. On the positive band put $X_i^+=Y_i^+w_i$
and divide the output at $(i,i+1)$ by $Y_i^+$. The resulting matrix is
\[
 N(t)+Q N'(s)Q^{-1},\qquad
 t_i=Y_i^+Z_i^-,\quad s_i=Z_i^+Y_i^-,\quad
 Q=\operatorname{diag}(q_i),\quad q_i=Z_i^+/Y_i^+.
\]
The parameters $t_i,s_i,q_i$ vary independently on the torus.
Both $N,N'$ are nonzero bands of
Lemma~\ref{lem:band-factor-multi}. If one is invertible,
specialize the other weights to zero. Otherwise they have rank
two. If the only nonzero families were diagonal, the band
would be invertible; thus $N'$ has an off-diagonal entry,
say $N'_{ij}$. For a specified forward-shift entry $N'_{01}$ its cofactor
in $N$ is
\[
 D_1D_2t_2t_0-E_1t_0(A_2t_1+B_2t_0).
\]
If the forward shift occurs, the first monomial survives;
otherwise both a backward shift and a diagonal term occur,
so the second survives. Reflecting the indices treats the
other shift. In the $(2,1)$ bidegree in $(t,s)$ the Laurent
coefficient of $q_i/q_j$ is this nonzero cofactor times
$N'_{ij}$. Hence the determinant is nonzero. Vertex reversal
proves the other block nonzero simultaneously. For separated
pure returns, Theorem~\ref{thm:fixed-pure-complete} gives regularity.

Suppose instead that only $Z$ is exceptional. Vary $Z$.
Each band maps to its opposite. With $u_i=X_i^+,v_i=Y_i^+$,
the positive output is
\[
 (a_i u_{i-1}v_i+a'_i v_{i-1}u_i)Z^-_{i-1}
 +(b_i u_i v_{i+1}+b'_i v_i u_{i+1})Z^-_{i+1},
\]
where the orders are $ZXY,ZYX,XYZ,YXZ$ respectively.
After reindexing one shift as the diagonal, the other is a
three-cycle. By (Cyc), one nonzero shift
suffices. So does a binomial shift against a monomial shift.
If both shifts have only one term and the
two words are not cyclic rotations, the end of the first word
is the beginning of the second. Varying that common letter
gives a diagonal matrix for the hollow projection with nonzero multipliers.
The only cases left are a pair of cyclic rotations and both
shifts with two terms. After relabeling these are exactly
the two supports in part~\textup{(i)}.

Finally suppose all three letters are exceptional. If two of them
each occur exactly once in the specified positions, freeze these two
on opposite bands. For either output sign the frozen letter of
opposite sign must be exceptional. Its unique word fixes the
position of the moving letter, so the three rows for this sign
use a single cyclic shift of its three coordinates. This gives
two weighted permutation blocks.

If both supports are nonempty we are in \textup{(ii)}. Otherwise
we may assume by reversal that only $a$ is nonempty. With at most
four words, two of the three initial letters must each occur just
once, so the preceding argument applies. With five words, label
the missing one $XYZ$. Take $Y$ supported on $10,12,20,21$
and $Z$ on $01,02,10,20$. Each walk has the form $rsrt$, giving
the following possible columns for the $X$ slot.
\[
\begin{array}{c|cccccc}
\text{row}&01&02&10&20&12&21\\\hline
\text{column}&01&02&21&12&10,12,01&20,21,02.
\end{array}
\]
Each indicated entry is a single term. The first four rows force
their columns, leaving columns $10,20$ for the last two rows,
respectively. In row order the forced terms come from the words
$ZYX,ZYX,YXZ,YXZ,XZY,XZY$, all present. With six words we reverse all words to obtain
$(0,63)$, the remaining possibility in \textup{(ii)}.
\end{proof}

We defer the remaining return cases to Section~\ref{sec:joint}.
We first consider the other possibility, where all charts are
diagonal-valued. After the unit reduction this
is the subject of Section~\ref{app:m3diag-kernel}.

\section{Diagonal-valued charts on \texorpdfstring{$3\times3$}{3 by 3} matrices}\label{sec:kernel}\label{app:m3diag-kernel}

A nonclosed walk of length three on three vertices without loops
has a first or a last return. Let $N$ consist of the proper
polynomials in $J^3\cap P_7$ for which both returns vanish in
every order. Equivalently, all their three-input charts on $M_3$
are diagonal-valued.

\begin{theorem}\label{thm:m3-diagonal-kernel}
Every $f\in N$ which is not an identity on $M_3$ has image $V_f$.
\end{theorem}
\begin{proof}
Identify disjoint groups of variables of sizes $\lambda_1,\ldots,
\lambda_s$, using a distinct variable for each group. Denote the
resulting operation by $f_\lambda$. We have
\[
 \Val_3(f_\lambda)\subseteq\Val_3(f).
\]
We consider successively $\lambda=(3),(2,2),(2)$, passing to
the next case only if all preceding restrictions vanish on $M_3$.
A nonzero triple restriction gives $M_3$. For traceless $f$, a
nonzero two-pair restriction gives $\slm_3$.

For traceful $f$ we can always choose a triple or two pairs so that the
restriction still has nonzero trace. Indeed, take a triangle with nonzero
trace by Lemma~\ref{lem:triangle-gap-new}. By properness the four passive arguments lie in the diagonal
quotient $\mathcal D/KI$. Expanding in a basis of this plane gives
\[
 \dim(\mathcal D/KI)=2\quad\Longrightarrow\quad
 (\text{multiplicities up to order})\in\{(4,0),(3,1),(2,2)\}.
\]
At least one term has nonzero trace. Thus, if all triple
restrictions vanish and $f$ is traceful, we choose the two pairs
from a term of type $(2,2)$ and keep this choice below.

To bound the number of operations that can occur, we first describe $N$ in
terms of its path coefficients.
For each of the three successive edges, record the vector of matrix entries
and the vector of diagonal differences (head minus tail), both indexed by
the input labels. Denote the resulting pairs by $(x,p),(y,q),(z,r)$. On the
first edge $[a,b]$ contributes $x_ap_b-x_bp_a$, and $[[a,b],c]$ contributes
the same expression multiplied by $p_c$. By
Lemma~\ref{lem:septic-open-symbol} the symbols distinguish the bracket
products. Polarization gives the same conclusion after identifying inputs.
Write the symbol as $F_1+F_2+F_3$, where $F_j$ collects the terms with the
triple bracket in position $j$. The first return sets $q=-p$ and the last
sets $r=-q$.

Separating degrees after the two return substitutions gives
\[
 (F_1+F_2+F_3)|_{q=-p}=0\ \Longrightarrow\ F_3|_{q=-p}=0,
 \qquad
 (F_1+F_2+F_3)|_{r=-q}=0\ \Longrightarrow\ F_1|_{r=-q}=0.
\]
Indeed the terms quadratic in $r$ belong to $F_3$ alone in
the first test, and the terms quadratic in $p$ belong to $F_1$
alone in the second. Polarization in the repeated vector,
together with the two pair swaps, alternates the first four
labels of $F_3$ and the last four of $F_1$.

If $F_1=F_3=0$, fix $q$. In the five multilinear slots
$(x,p,y,z,r)$, $F_2$ vanishes when any one is $q$:
for $p,r$ use the two returns, for $x,z$ skew-symmetry,
and for $y$ the triple bracket. If $q_D\ne0$, replace each
of these five vectors $v$ by
\[
 v-\frac{v_D}{q_D}q.
\]
This leaves $F_2$ unchanged and removes $D$ from those five
slots. The three occurrences of $D$ in a triple identification
would therefore have to come from $q$ alone, of degree two.
Thus the restriction is zero, also at $q_D=0$ by polynomiality.
The same test works if $F_1,F_3$ vanish only after identification.

To count the symbols, we let $S_7$ permute the labels. Write
$[\lambda]$ for the Specht module indexed by a partition $\lambda$ and $*$
for induction from the product of symmetric groups on disjoint labels. We
use the two forms of Pieri's rule \cite[Appendix~A]{FH}.
Multiplying by $[k]$ adds $k$ boxes in distinct columns, a horizontal strip.
Multiplying by $[1^k]$ adds them in distinct rows. Each allowed diagram
occurs once.

Setting $k$ inputs equal and polarizing gives the subspace fixed by
permutations of those inputs. By Frobenius reciprocity we find its
constituents by deleting a horizontal $k$-strip. In particular, the
symmetrizer on three labels averages over their six permutations. The common
kernel of all such symmetrizers is a submodule. It consists precisely of the
shapes with at most two columns, since these admit no horizontal
three-strip.

By Lemma~\ref{lem:septic-open-symbol} the three placements of the triple
bracket give independent copies of the module induced from the three
brackets. The triple Lie bracket affords $[21]$ by skewness and the Jacobi
identity. Thus the end projections $f\mapsto(F_1,F_3)$ map $N$ into
$2([21]*[1^4])$.

To see that the map is onto, alternate $Q=[[a,b][d,e],c][f,g]$ in $d,e,f,g$.
The factor $p_c+q_c$ kills the first return, and alternation kills the last.
The first end is $[[a,b],c]$ times the alternating product of the two pairs.
The other end vanishes. Reversing the words gives the other projection. This
sequence splits because representations of $S_7$ are semisimple in
characteristic zero.
Writing $K_0$ for the kernel of the end projections, we have
\[
 0\longrightarrow K_0\longrightarrow N
 \xrightarrow{(F_1,F_3)}2\bigl([21]*[1^4]\bigr)\longrightarrow0.
\]
In particular, the quotient has dimension
$2\binom73\dim[21]=140$. The splitting here concerns formal
polynomials, before quotienting by identities.

The kernel lies in the middle module $[1^2]*[21]*[1^2]$. Our argument for
$F_2$ shows that it contains only constituents with at most two columns.
Conversely, either return in a middle symbol repeats $q$ three times up to
sign. Fixing the other four labels in the polarized symbol leaves a
symmetrization on these three positions. Hence every constituent with at
most two columns lies in the kernel. Pieri's rule now gives the following
multiplicities.
\[
\begin{array}{c|ccccc}
&[3211]&[31^4]&[2^21^3]&[2^31]&[21^5]\\\hline
\text{end quotient}&2&2&2&0&2\\
\text{kernel}&0&0&2&2&1
\end{array}
\qquad (\dim N=202).
\]
For the kernel row transpose the diagrams, keeping at most two
rows. The successive horizontal two-strips are
\[
 \begin{array}{c|l}
 (2,1)\ \mapsto &(4,1),\ (3,2)\\
 (4,1)\ \mapsto &(6,1),\ (5,2),\ (4,3)\\
 (3,2)\ \mapsto &(5,2),\ (4,3).
 \end{array}
\]
Transpose back to obtain
$K_0\simeq 2[2^21^3]\oplus2[2^31]\oplus[21^5]$. Thus
\[
 \dim K_0=2\cdot14+2\cdot14+6=62,\qquad \dim N=140+62=202.
\]
This count is before taking the quotient by identities.

Distinct polynomials can define the same operation on $M_3$. We therefore
pass to $N/I$, where $I=N\cap\Id(M_3)$. A single family of identities gives
all the upper bounds we need. For $i\ne j$, list the other five variables in
increasing order as $R$ and set $\epsilon_{ij}=\operatorname{sgn}(i,j,R)$,
using the indices in $R$. Define
\[
 F_{ij}=\epsilon_{ij}\bigl(s_6(x_ix_j,R)
          -x_i s_6(x_j,R)-x_j s_6(x_i,R)\bigr).
\]
These are identities on $M_3$ by Amitsur--Levitzki. Substituting a unit in
any slot shows that they are proper. Alternating within consecutive pairs
expresses $s_6$ as a sum of products of three commutators, so $F_{ij}\in
J^3$. Each labeled walk $rsrt$ or $rsts$ on three distinct vertices has a
unique traversal. Both return coefficients therefore vanish and $F_{ij}\in
I$.

By \cite[Corollary~25]{Leron}, the identity space has dimension $48$.
The seven identities $B_i=x_i s_6(\widehat{x_i})$ are independent
modulo the proper identities, since setting $x_k=1$ gives
$\delta_{ik}s_6(\widehat{x_i})$. Thus $\dim I\le41$.

To prove equality, suppose $\sum_{i\ne j}c_{ij}F_{ij}=0$.
For a permutation $w$, divide its coefficient by $\operatorname{sgn}(w)$.
Moving a two-letter block past one letter changes the alternating
sign of the six blocks but preserves the sign of the expanded word. Hence
\[
 \sum_{r=1}^6(-1)^{r-1}c_{w_r,w_{r+1}}
 =\sum_{j\ne w_1}(c_{w_1j}-c_{jw_1}).
\]
Comparing endings $abc$ and $acb$ gives
$c_{ab}-c_{ac}=c_{bc}-c_{cb}$. These column differences are additive
in the column indices, as we can use a common row outside any three
columns. Thus $c_{ab}=u_a+v_b$ off the diagonal and
$u_b-u_c=2(v_b-v_c)$. Interchanging positions two and three in the
display now gives $2(v_{w_3}-v_{w_2})=0$. Hence all $c_{ij}$ are
equal, and constant coefficients indeed give a relation.
Any $41$ of the $F_{ij}$ therefore form a basis of $I$.
Relabeling permutes the ordered pairs with a sign twist.
The signed ordered-pair module has decomposition
\[
 [1^5]*[1]*[1]=[1^7]\oplus2[21^5]\oplus[2^21^3]\oplus[31^4].
\]
Removing the sign line gives $I$. The resulting multiplicity
bounds in $N/I$ are $2,1,3,2,1$ in the order used above.

Suppose first that setting three inputs equal to $D$ gives a nonzero
operation. We call the four remaining inputs $X_1,\ldots,X_4$ singletons. In
tuples write $ij=E_{ij}$. A subscript such as $D_{ij}$ denotes the variation
of every occurrence of $D$ by $E_{ij}$. Put $P=[a,b][[c,d],e][f,g]$ and keep
$Q$ as above.

For $S_i=(D,X_1,\ldots,\widehat{X_i},\ldots,X_4)$ put
\[
 L_i=(-1)^{i-1}\operatorname{Alt}_{d,e,f,g}
       Q(D,X_i,D;S_i),\qquad R_i=L_i^{\mathrm{rev}}.
\]
Here the arguments in $S_i$ occupy $d,e,f,g$ in order,
and the alternation is unnormalized. In each end term,
two copies of $D$ must lie in the triple bracket and one
in the alternating product. The middle kernel vanishes on
triples. Thus the eight $L_i,R_i$ span the formal triple
restrictions, with singleton representation
$2[211]\oplus2[1^4]$ by deletion of a horizontal three-strip.

If identifying two singletons still gives a nonzero operation, relabel them
as the first two. Then $L_2=-L_1$, $L_3=L_4=0$, and the same holds for the
$R_i$. Thus the restriction is $(aL_1+bR_1)(D;X,X,Y,Z)/4$ for some
$(a,b)\ne(0,0)$. To evaluate it, put $U=[D,X]$, $V_i=[D,i]$, $W_i=[j,k]$ for
cyclic permutations $(i,j,k)$ of $(X,Y,Z)$. Pairing $D$ with each letter
gives
\[
\begin{aligned}
 A&=\sum_i(V_i W_i+W_i V_i),&
 B&=\sum_i([V_i,D]W_i+[W_i,D]V_i),\\
 L_1/4&=[U,D]A+UB,&
 R_1/4&=A[U,D]+([A,D]-B)U.
\end{aligned}
\]
The conjugacy orbit of a nonzero rank-one square-zero matrix supplies four
of the nine directions. For $ab(a-b)\ne0$, take
$(D,X,Y,Z)=(01-10,10,20,11)$. The value is $-bE_{21}$. We use
$02,12,10,00,11+22$ as coordinates modulo the orbit tangent space, where
$11+22$ denotes the sum of two entries. In these coordinates the
differential columns $Y_{12},Y_{02},D_{12}+Z_{02},D_{02},X_{02}$ give the
blocks
\[
             \diag(a,a,-3a),\qquad
             \begin{pmatrix}a-b&b\\a-b&a+b\end{pmatrix}.
\]
If $ab(a-b)=0$, transposition and scaling reduce the coefficients to
$(a,b)=(1,t)$ with $t=0,1$. At $(10+21,02,00,01)$ the value is
$(1+3t)E_{02}$. Grouping the quotient coordinates $20$, $10,21$ and
$11,00+22$ by the weight $j-i$ of $ij$ gives the following blocks. The
subscripts indicate the variations used.
\[
 \underset{X_{20}}{(2+2t)},\quad
 \underset{X_{10},Z_{20}}{\begin{pmatrix}t&2t-1\\ t-4&2t-1\end{pmatrix}},
 \quad
 \underset{Y_{20},X_{00}}{\begin{pmatrix}2t-1&-3\\4t-2&3t-2\end{pmatrix}}.
\]
The quotient determinants are $-3a^4(a-b)$ and
$8(t+1)(2t-1)^2(3t+4)$, the latter equal to $32,112$ for $t=0,1$.
Thus the differential has rank $5+4=9$ including the orbit directions,
and Corollary~\ref{cert} applies.
Suppose instead that identifying any two singletons gives zero. The
operation then alternates in the four singletons by Lemma~\ref{lem:ident}.
Averaging a representative with signs gives an alternating representative of
the same operation. Our bounds for $N/I$ allow at most one copy of $[1^4]$
after identifying a triple.
Normalize the nonzero alternating triple restriction to
$h=-\sum_i L_i/2$. We do not impose any symmetry on its original
lift $f\in N$.

\paragraph{The rank-one shared slot.}
For $S_i=(B_1,B_2,B_3,B_4)$ and $U_i=[D,X_i]$, the pairing expansion is
\begin{equation}\label{eq:triple-pairings}
 L_i=4(-1)^{i-1}\sum_{ab\mid cd}\varepsilon_{ab\mid cd}
 \big([U_i[B_a,B_b],D][B_c,B_d]
     +[U_i[B_c,B_d],D][B_a,B_b]\big),
\end{equation}
where the pairings $12\mid34,13\mid24,14\mid23$ have
signs $+,-,+$. This is just the alternation within and between
the two pairs.

\begin{proposition}[Rank-one triple slice]\label{prop:rankone-triple}
For
\[
 D=E_{01},\qquad
 \mathbf X^0=(E_{00},E_{10},E_{12},E_{20}),\qquad
 \mathbf A=(D,D,D,\mathbf X^0),
\]
every original lift $f$ of $h$ has value $-2E_{01}$ and
differential of rank at least eight. The only possible
missing coordinate is $\ell(H)=H_{22}-H_{00}-H_{11}$.
If the rank is eight, let $g_f$ be the one residual formal
equation after eliminating eight independent point equations
at $\mathbf A$. The expected-dimensional fiber condition
is equivalent to $g_f\not\equiv0$.
\end{proposition}
\begin{proof}
Let $B$ denote the derivative in the common variable $D$.
By \eqref{eq:triple-pairings}, for $H=(h_{ij})$ we have
\[
 \begin{aligned}
 (BH)_{ij}&=-2h_{ij}-4\delta_{i0}\delta_{j1}h_{01}
                  &&(i\ne j),\\
 \diag(BH)&=2\diag(h_{11}-h_{22},h_{00}-h_{22},
                       h_{00}+h_{11}-2h_{22}).
 \end{aligned}
\]
Hence $\ker B=KI$ and $\im B=\ker\ell\subseteq\im df_{\mathbf A}$.
By homogeneity,
$3h(D;\mathbf X^0)=B(D)=-6E_{01}$.
If $\rank df_{\mathbf A}=8$, Lemma~\ref{lem:joint-fiber} gives
\[
 \widehat{\mathcal O}_{f^{-1}(-2E_{01}),\mathbf A}
 \simeq K[[t_1,\ldots,t_{55}]]/(g_f).
\]
This ring has dimension $54$ precisely when $g_f\ne0$.
\end{proof}

\begin{lemma}[The fixed-shared-slot family]\label{lem:triple-propagation}
For $D=E_{01}$ and arbitrary singletons $\mathbf X$,
one has $h(D;\mathbf X)\in KD$. If $df_{\mathbf A}$ has
rank eight and $g_f\equiv0$, then
\[
 \rank df_{(D,D,D,\mathbf X)}\le8
 \qquad\text{whenever }h(D;\mathbf X)\ne0.
\]
\end{lemma}
\begin{proof}
Put $A_X=[D,X]$, $\phi(X)=X_{10}$, $\tau(X)=X_{00}-X_{11}$,
$\chi(X)=X_{12}$ and $\psi(X)=X_{20}$. We have
\[
 A_XD=\phi(X)D,\qquad DA_X=-\phi(X)D.
\]
Up to a scalar, \eqref{eq:triple-pairings} writes $h$
as the full alternation of
$[A_XA_Y,D]Q+[A_XQ,D]A_Y$ in $X,Y,Z,W$, where $Q=[Z,W]$.
The first term is zero. Modulo $KD$ the second equals
\[
 \phi(Q)\big(\phi(Y)XD+\phi(X)DY\big).
\]
Antisymmetrizing in $X,Y$ replaces the parenthesis by
$\phi(Y)[X,D]-\phi(X)[Y,D]$. Now
\[
\begin{aligned}
 \phi([Z,W])&=(\phi\wedge\tau+\chi\wedge\psi)(Z,W),\\
 [X,D]&\equiv\phi(X)(E_{11}-E_{00})
          +\psi(X)E_{21}-\chi(X)E_{02}\pmod{KD}.
\end{aligned}
\]
The full alternation is zero modulo $KD$: in each exterior
product one of $\phi,\chi,\psi$ occurs twice. This proves the
first assertion.

For the second assertion, take eight independent output coordinates
$z_1,\ldots,z_8$ centered at the value and complete them to formal
parameters. If $g_f=0$, the ninth centered coordinate satisfies
\[
 z_9=\sum_{i=1}^8 b_i z_i,\qquad
 dz_9\equiv\sum_{i=1}^8 b_i\,dz_i\pmod{(z_1,\ldots,z_8)}.
\]
Hence all maximal Jacobian minors vanish on every formal arc
in the fiber through $\mathbf A$.

Interpolate $\mathbf X(t)=\mathbf X^0+t(\mathbf X-\mathbf X^0)$,
and write $h(D;\mathbf X(t))=c(t)D$. Since $c(0)=-2$, scaling
the fourth singleton by $-2/c(t)$ defines a formal arc through
$\mathbf A$ in that fiber. Its coordinates are rational in $t$.
The maximal minors, being zero as formal series, are zero as
rational functions. At $t=1$ the arc is defined if $c(1)\ne0$.
Scaling an original input by a nonzero scalar preserves
differential rank by multilinearity. This proves the assertion.
\end{proof}

\paragraph{Original coefficient compatibility.}
Let $U=E_{02}$ and $W=E_{21}$. Use indices $0,1,2$ for the
three original slots occupied by $D$ and $3,4,5,6$ for the
singletons. At $\mathbf A$ write
\[
 D_i f(U)=a_i E_{02},\qquad
 D_i f(W)=b_i E_{21}.
\]
Indeed, the total diagonal-torus weight at the base is
$\epsilon_0-\epsilon_1$, the weight of the removed slot.
Thus an inserted off-diagonal matrix unit can contribute only
in its own position. Define the mixed coefficient matrix
\begin{equation}\label{eq:triple-mixed-matrix}
 M_{ij}=\begin{cases}
 \ell\big(f(\mathbf A\text{ with slots }i,j
                      \text{ replaced by }U,W)\big),&i\ne j,\\
 0,&i=j.
 \end{cases}
\end{equation}
In particular $M_{ii}=0$ by original multilinearity, not by
symmetry. Write $a=(a_0,a_1,a_2)$, $b=(b_0,b_1,b_2)$ and
$\mathbf1=(1,1,1)^{\mathsf T}$. The shared derivative gives
$a\mathbf1=b\mathbf1=-2$.

\begin{lemma}[Normal transport and slot compatibility]
\label{lem:triple-compatibility}
Suppose $f\in N$ has the normalized triple restriction $h$ and
the original differential has rank at most eight at every
$(D,D,D,\mathbf X)$ with $h(D;\mathbf X)\ne0$.
Then
\begin{equation}\label{eq:triple-compatibility}
 M\mathbf1=2a^{\mathsf T},\qquad
 \mathbf1^{\mathsf T}M=2b,\qquad a_i+8b_i=-6
 \quad(0\le i\le2).
\end{equation}
The two contractions follow from orbit transport. The scalar
identity also uses the return relations and the multiplicity
bounds for $N/I$.
\end{lemma}
\begin{proof}
\emph{Normal transport.}
The full diagonal torus gives the weight $\epsilon_0-\epsilon_1$
to the base tuple, and replacing a triple slot by $H=E_{kl}$
changes the weight to $\epsilon_k-\epsilon_l$. In particular
$D_i f(W)=b_i W$.

By conjugation the rank hypothesis holds for every nonzero
rank-one square-zero $D'$ and arbitrary singletons.
Fix $\mathbf X^0$. Near $D$ in its orbit we have
\[
 h(D';\mathbf X^0)\ne0,\qquad
 8\le\rank L_{D'}\le9-\dim KI=8,\qquad
 L_{D'}=d_{D'}h(D';\mathbf X^0).
\]
Indeed, an eight-row minor persists and $KI\subseteq\ker L_{D'}$.
Choose a regular local normal $\lambda_{D'}$ with $\lambda_D=\ell$.
The rank hypothesis gives $\im D_i f\subseteq\im L_{D'}$, so
$\lambda_{D'}D_i f=0$ for each slot.

Let $e_0,e_1,e_2$ be the standard column vectors. The rank-one
square-zero surface
\[
 D(s,t)=(e_0+t e_2)
     (e_1^{\mathsf T}+s e_2^{\mathsf T}-st e_0^{\mathsf T})
 =D+sU+tW+st(E_{22}-E_{00})-st^2E_{20}
\]
has shared value $c(s,t)D(s,t)$ by
Lemma~\ref{lem:triple-propagation} and conjugation, where
$c(0,0)=-2$. Taking the coefficient of $st$ after applying
$\ell$, and using $\ell L_D=0$ to discard the curvature term
in the input, gives
\begin{equation}\label{eq:triple-shared-curvature}
 \ell\big(d^2_Dh(U,W)\big)=
 -2\ell(E_{22}-E_{00})=-4.
\end{equation}
Here $d^2_Dh$ differentiates twice in the shared slot with
the four singletons fixed.
Differentiate $\lambda_{D+tW}(L_{D+tW}U)=0$ at $t=0$.
Since $L_DU=-2U$, \eqref{eq:triple-shared-curvature} gives
$-2\lambda'_W(U)-4=0$. Likewise $\lambda'_U(W)=-2$.
Now differentiate the original-slot identity
\[
 \lambda_{D+tW}\big(D_i f(U)\big|_{(D+tW,D+tW,D+tW,\mathbf X^0)}\big)=0.
\]
Multilinearity gives
$-2a_i+\sum_{j\ne i}M_{ij}=0$.
The same argument with $U,W$ exchanged gives
$-2b_j+\sum_{i\ne j}M_{ij}=0$.
This proves the two sum identities without imposing any
symmetry on $f$ and without using the return equations.

\emph{Reduction of the slot difference by polarization.}
It remains to prove
\begin{equation}\label{eq:triple-slot-difference}
 (a_0-a_1)+8(b_0-b_1)=0.
\end{equation}
Put $\tau=(01)$ and $F(H;\mathbf X)=(1-\tau)f(H,D,D,\mathbf X)$,
where permutations act on polynomial labels. We will show that $F$
alternates in the four singletons, and then obtain
\eqref{eq:triple-slot-difference} from two normal relations.
Write
\[
 A=E_{00},\quad B=E_{11},\quad V=E_{10},\quad
 S=E_{12},\quad T=E_{20},\qquad \pi_{ij}(H)=H_{ij}.
\]
For each $\mathbf X$ denote the shared derivative by $L_{\mathbf X}$ and
write $h(D;\mathbf X)=c(\mathbf X)D$.
Let
\[
 J=\Span\{D,U,W,B-A,A+B+2E_{22}\},\qquad
 J^\perp=\Span\{\ell,\pi_{10},\pi_{12},\pi_{20}\}.
\]
Suppose $c=c(\mathbf X)\ne0$. On the rank-one square-zero orbit
$\mathcal O$ we have $h(D';\mathbf X)=c(D',\mathbf X)D'$. Hence
\[
 L_{\mathbf X}(D)=3cD,\qquad
 L_{\mathbf X}(H)\equiv cH\pmod{KD}\quad(H\in T_D\mathcal O).
\]
It follows that $T_D\mathcal O=\Span\{D,U,W,B-A\}\subseteq
\im L_{\mathbf X}$. To obtain $J$ we need one further direction.

Consider $L_{\mathbf X}(E_{22})$. By properness and alternation
it suffices to choose four distinct singletons among $A,B$ and
the six off-diagonal matrix units.
In the positive root system with order $0,2,1$, the negative
roots are exactly the weights of $V,S,T$. Their sum is
$-2(\epsilon_0-\epsilon_1)$; the weight of any set of four distinct
singletons is at least this sum in the root order.
Thus $L_{\mathbf X}(E_{22})$ has no entries in positions $10,12,20$.
A diagonal contribution is possible only from the two sets
$\{A,V,S,T\}$ and $\{B,V,S,T\}$. Formula
\eqref{eq:triple-pairings} gives, in the indicated orders,
\[
\begin{array}{c|r|c}
\mathbf X &c(\mathbf X)&\diag L_{\mathbf X}(E_{22})\\\hline
(A,V,S,T)&-2&(-2,-2,-4)\\
(B,V,S,T)& 2&(2,2,4)
\end{array}
\]
Consequently $L_{\mathbf X}(E_{22})$ is congruent to
$c(\mathbf X)(A+B+2E_{22})$ modulo the four tangent directions.
This proves the inclusion of $J$.

For $\mathbf X=(S,T,A+V,Y)$, use the four rows
$(\ell,\pi_{10},\pi_{12},\pi_{20})$ and the three columns $(V,S,T)$
of $L_{\mathbf X}$. Directly from \eqref{eq:triple-pairings} this
block is $\binom{r}{cI_3}$, with
\[
\begin{array}{c|r|rrr}
Y&c&r_1&r_2&r_3\\\hline
 A&2&0&0&0\\ B&-2&-10&0&0\\
 A+W&2&0&-2&0\\ A+U&2&0&0&2
\end{array}
\]
The four normals $\ell,\ell-5\pi_{10},\ell+\pi_{12},
\ell-\pi_{20}$ span $J^\perp$. The rank-eight tests and
independence persist on an open set of the other three
singletons (keep the four choices of $Y$).

Now consider a repeated singleton, for instance
$\mathbf X(t)=(Z+tY,Z,X_3,X_4)$. By alternation of $h$,
$L_{\mathbf X(t)}=tL_{(Y,Z,X_3,X_4)}$.
For $(Z,X_3,X_4)$ in the open set just described, each of the four
choices of $Y$ has $c(Y,Z,X_3,X_4)\ne0$ and its normal
$\lambda_Y$ annihilates $F(H;\mathbf X(t))$ for $t\ne0$ by the
full-family rank hypothesis. Set $t=0$. The four normals span
$J^\perp$, so $F(H;Z,Z,X_3,X_4)\in J$. Polynomiality extends
this to all triples, and permuting the singleton positions
gives the assertion for each repeated pair.
In particular, $\ell F$ is alternating by polarization.

\emph{Separating the nonalternating summands.}
Let $\mathcal W$ be the space of operations
$(1-\tau)f(H,D,D,\mathbf X)$ for $f\in N$.
The operation of applying $1-\tau$ and identifying slots $1,2$
kills the trivial and sign constituents on labels $0,1,2$,
and has rank at most one on each $[21]$.
For a partition $\lambda$ of four, Frobenius reciprocity bounds
the multiplicity of $[\lambda]$ in $\mathcal W$ by that in the
$[21]$ restriction of $N/I$; equivalently, use $[21]*[\lambda]$.
Pieri's rule and the preceding decomposition of $N/I$ give
\[
\begin{array}{c|rrrrr|r}
 & [3211]&[31^4]&[2^21^3]&[2^31]&[21^5]&\text{bound}\\\hline
 N/I&2&1&3&2&1&\\
 {[21]*[4]}&0&0&0&0&0&0\\
 {[21]*[31]}&1&0&0&0&0&2\\
 {[21]*[22]}&1&0&0&1&0&4\\
 {[21]*[211]}&2&1&1&1&0&10\\
 {[21]*[1^4]}&1&1&1&0&1&7
\end{array}
\]
For the middle three rows one may use the Pieri differences
$[31]=[3]*[1]-[4]$,
$[22]=[2]*[2]-[4]-[31]$ and
$[211]=[2]*[1]*[1]-[4]-2[31]-[22]$ in the representation ring.

Let $Y_\lambda$ be the Young symmetrizer, row sum times signed
column sum, for the row-standard tableau on labels $3,4,5,6$.
It acts with rank one on $[\lambda]$ and kills all other
irreducibles. Thus $Y_\lambda\mathcal W$ has dimensions bounded
by $2,4,10,7$ for $\lambda=31,22,211,1^4$.
Word reversal $\iota$ acts on $\mathcal W$ by transposition
combined with conjugation interchanging vertices $0,1$:
this fixes $D$ and preserves $\ell$, so on scalar normal functions
it acts by the same twisted transpose on the inputs. In particular
$\ker(F\mapsto\ell F)$ is stable under $S_4$ and $\iota$.

Here are explicit dual generators of the Young-symmetrized
spaces. Use the polynomial
\[
 Q_{abc}=\tfrac14\operatorname{Alt}_{d,e,u,v}
               ([[x_a,x_b][x_d,x_e],x_c][x_u,x_v])
\]
with the four complementary labels in increasing order.
Its cut symbol is a scalar multiple of
\[
 (x_ap_b-x_bp_a)(p_c+q_c)
 \operatorname{Alt}_{d,e,u,v}(y_d q_e z_u r_v)
\]
in the edge notation of Section~\ref{sec:kernel}.
Indeed the commutator with $x_c$ measures the difference
across the first two edges. At $q=-p$ this difference vanishes,
and at $r=-q$ the alternating determinant has dependent columns.
Thus both $Q_{abc}$ and its reversal belong to $N$.
Its three-pair expansion is
\begin{equation}\label{eq:slot-q-pair}
 Q_{abc}=\sum_{de\mid uv}\varepsilon_{de\mid uv}
       \big([C P,x_c]R+[C R,x_c]P\big),
 \quad C=[x_a,x_b],\ P=[x_d,x_e],\ R=[x_u,x_v],
\end{equation}
with pairing signs $+,-,+$.
For $\varepsilon=\pm1$ set
\[
 q_{abc}=q_{abc}^{\lambda,\varepsilon}
 =d_{\lambda,abc}^{-1}(1-\tau)Y_\lambda
       (Q_{abc}+\varepsilon\iota Q_{abc})(H,D,D,\mathbf X).
\]
Use these scalar divisors $d_{\lambda,abc}$ (only to keep entries small);
unlisted divisors among the displayed generators are one:
\[
\begin{array}{c|l}
\lambda & abc:d_{\lambda,abc}\\\hline
22&340:2\\
211&013:4;\quad 031,032,034,043,230,340:2\\
1^4&012:48;\quad013:12;\quad032:6;\quad340:4;\quad034:2.
\end{array}
\]
Write $e_k=E_{ij}$ for $k=3i+j$ and
$L_{k;abcd}(F)=\ell F(e_k;e_a,e_b,e_c,e_d)$.
The following list defines $G_j$ and $L_j$ within each indicated
block $(\lambda,\varepsilon)$, using the corresponding $q_{abc}$:
\[
\begin{array}{c c|c|l|r}
\lambda&\varepsilon&L_j&G_j&\mu_j\\\hline
31&\pm&0;0356&q_{034}&-\varepsilon\\
22&\pm&0;0536&q_{034}-q_{340}&4\\
  & &0;0635&q_{340}&\varepsilon\\\hline
211&+&0;3506&q_{230}+q_{340}&1\\
   &&3;0056&q_{034}+q_{043}-q_{340}&-4\\
   &&3;2634&q_{013}+q_{032}+q_{043}&-2\\
   &&5;0036&q_{013}+q_{031}&4\\
   &&5;0634&q_{013}+q_{035}+q_{230}&1\\\hline
211&-&0;3506&q_{013}-2q_{031}-q_{034}-q_{035}-q_{340}&6\\
   &&3;0056&q_{043}-q_{230}&12\\
   &&3;1356&q_{013}+q_{031}&8\\
   &&3;2603&q_{031}+q_{034}-2q_{035}&4\\
   &&3;5604&q_{013}+q_{035}+q_{230}&4
\end{array}
\]
For the same block these choices satisfy the diagonal identity
\begin{equation}\label{eq:slot-specht-duality}
                   L_i(G_j)=\mu_j\delta_{ij}.
\end{equation}
To verify the entries, let $R_\lambda,C_\lambda$ be the row
and column groups of the tableau. For $\mathbf Z=(H,D,D,\mathbf X)$,
substitute in \eqref{eq:slot-q-pair} using
\[
 q_{abc}(H;\mathbf X)=\frac1{d_{\lambda,abc}}
 \sum_{r\in R_\lambda,\,c\in C_\lambda}\operatorname{sgn}(c)\,
 \big((1-\tau)(1+\varepsilon\iota)Q_{abc}
                  (\mathbf Z_{rc})\big).
\]
Here $(\mathbf Z_{rc})_j=Z_{r(c(j))}$, with $r,c$ extended
by the identity on the first three labels. The same relabeling
acts on all four complementary letters in each pairing.
Apply the indicated output functional to this formula.
The row and column groups are specified by the tableau; in shape
$211$, for example, $r\in S_{34}$ and $c\in S_{356}$.
Evaluate multiplication by
$E_{ij}E_{kl}=\delta_{jk}E_{il}$, and take
$\ell(E_{ii})=(-1,-1,1)_i$, $\ell(E_{ij})=0$ for $i\ne j$.
For instance in shape $22$ the two displayed tests on
$(q_{034},q_{340})$ are $(4,0)$ and
$(\varepsilon,\varepsilon)$; taking their indicated difference
gives \eqref{eq:slot-specht-duality}. This calculation uses the
three pairings and the row and column groups, not a rank certificate.

The nonzero $\mu_j$ prove independence. The combined numbers
of positive and negative generators are $2,4,10$, respectively,
so the upper bounds imply that they are bases of the indicated
reversal eigenspaces. Consequently the explicit interpolation
identity is
\begin{equation}\label{eq:slot-specht-intertwiner}
 Y_\lambda F^{\varepsilon}=
 \sum_j\frac{L_j(Y_\lambda F^{\varepsilon})}{\mu_j}G_j,
 \qquad F^{\varepsilon}=(F+\varepsilon\iota F)/2.
\end{equation}
For the central projection $P_\lambda$ onto the $\lambda$-isotypic
component, put $m_\lambda=\dim[\lambda]$. The Young symmetrizer
identity $Y_\lambda^2=(24/m_\lambda)Y_\lambda$ gives
\[
 P_\lambda F=\frac{m_\lambda^2}{24^2}
   \sum_{\gamma\in S_4}\gamma
   \sum_{\varepsilon,j}
   \frac{L_j(Y_\lambda(\gamma^{-1}F)^\varepsilon)}{\mu_j}G_j.
\]
Indeed the conjugate sum of $Y_\lambda$ is central, and its trace
on $[\lambda]$ is $24^2/m_\lambda$. Since $\ell F$ is alternating
and the normal map commutes with relabeling and reversal
(the latter by twisted transposition), all coefficients on the
right vanish for $\lambda=31,22,211$. Hence $F$ alternates.

\emph{Two normal relations on the alternating summand.}
Define
\[
\begin{aligned}
 \mathcal T(F)&=F(U;A,V,S,T)_{02}+8F(W;A,V,S,T)_{21},\\
 R_1(F)&=F(T;T,V,B,S)_{20}+\ell F(T;A,V,B,S),\\
 R_2(F)&=-\ell F(A;V,B,S,T).
\end{aligned}
\]
Use now $\lambda=1^4$ in the same definition of $q_{abc}$.
For $L_{k;abcd;l}$ take the $l$th output entry (row-major),
instead of $\ell$. The generators and their diagonal
evaluations, together with the three linear forms, are
\[
\begin{array}{c|c|l|r|rrr}
\varepsilon&L_j&G_j&\mu_j&\mathcal T&R_1&R_2\\\hline
+&0;0356;8&q_{013}&1&0&-1&2\\
 &0;3456;4&q_{012}+q_{032}+q_{340}&2&-48&8&-8\\
 &0;0456;1&q_{340}&1&-6&2&-3\\
 &5;0346;0&q_{032}+q_{340}&1&-48&8&-8\\\hline
-&0;2356;2&q_{012}&-1&0&2&-4\\
 &3;0356;3&q_{034}&-1&-6&3&-5\\
 &3;0567;7&q_{032}&-1&6&0&-1
\end{array}
\]
Within each reversal block $L_i(G_j)=\mu_j\delta_{ij}$,
by \eqref{eq:slot-q-pair} and the same substitution rule.
There are seven independent operations, so the dimension
bound proves that these are a basis. On the positive block, $-12R_1-6R_2$ takes the values
$(0,-48,-6,-48)$, and on the negative block it takes
$(0,-6,6)$. Comparison on these two bases gives
\begin{equation}\label{eq:slot-two-normals}
 \boxed{\mathcal T=-12R_1-6R_2}
\end{equation}
on the alternating operation space.

Finally, for $\mathbf X=(A+tT,V,B,S)$ the projected shared
derivative on columns $(V,S,T)$ is
\[
 \begin{pmatrix}0&0&-2\\ 2t&0&0\\0&2t&0\\0&0&2t\end{pmatrix},
 \qquad c(\mathbf X)=2t.
\]
Together with $J$ this gives rank eight for $t\ne0$ and normal
$t\ell+\pi_{20}$. The rank hypothesis applied to the pencil
shows that
$(t\ell+\pi_{20})F(T;A+tT,V,B,S)=0$.
Its coefficient of $t$ is $R_1(F)$. At $(V,B,S,T)$ the shared
derivative has rank eight and normal $\ell$ by
\eqref{eq:triple-pairings} (the scalar is $-2$); hence $R_2(F)=0$.
Equation \eqref{eq:slot-two-normals} now gives $\mathcal T(F)=0$,
which is \eqref{eq:triple-slot-difference}.
Permuting the three original slots makes $a_i+8b_i$ constant.
Summing gives $3(a_i+8b_i)=-18$.
\end{proof}

\paragraph{The rank hypothesis in normal transport.}
For any smooth shared-input family with $\im L_i(D')\subseteq
\im B(D')$ of constant shared rank, differentiating a local normal
$\lambda L_i(U)=0$ gives
\[
 \sum_{j\ne i}\lambda D^2_{ji}f(W,U)=-(\partial_W\lambda)L_i(U).
\]
The two returns alone do not imply
\eqref{eq:triple-slot-difference}: $q=Q_{560}$ from
\eqref{eq:slot-q-pair} has
$(1-\tau)q(H,D,D,A,V,S,T)=2H_{02}U$.
Even rank eight at the original tuple is insufficient: add
$(1-\tau)q/2$ to the lift of $h$ averaged over the three
identified slots. The added term has zero triple restriction,
and its individual derivatives at the base are opposite
in the first two slots (with image $KU$), zero otherwise.
This preserves base rank eight but violates
\eqref{eq:triple-slot-difference}.

\begin{theorem}[Nonvanishing for every alternating triple lift]
\label{thm:triple-nonvanishing}
For every $f\in N$ whose triple restriction is $h$, the
point fiber at $\mathbf A$ has the expected dimension:
\[
             \dim_{\mathbf A} f^{-1}(-2E_{01})=54.
\]
In particular, if $\rank df_{\mathbf A}=8$, then
$g_f\not\equiv0$, with no symmetry condition on the
original lift.
\end{theorem}
\begin{proof}
If $\rank df_{\mathbf A}=9$, the assertion follows from the
Jacobian criterion. Suppose $\rank df_{\mathbf A}=8$ and $g_f=0$.
By Lemma~\ref{lem:triple-propagation} we may apply
Lemma~\ref{lem:triple-compatibility}. By
\eqref{eq:triple-compatibility}, the variations in $U$ and $W$
belong to $\ker df_{\mathbf A}$ precisely when their coefficient
vectors lie in $\ker a$ and $\ker b$, respectively.

The corrections in formal elimination have order at least two
and $\ell df_{\mathbf A}=0$. Thus $g_f=0$ forces the projected
quadratic term to vanish on $\ker df_{\mathbf A}$. Polarization gives
\[
 M|_{\ker a\times\ker b}=0.
\]
Since $a\mathbf1=b\mathbf1=-2$, the projections onto these kernels
along $K\mathbf1$ are $P_a=I+\frac12\mathbf1a$ and
$P_b=I+\frac12\mathbf1b$. Using $M\mathbf1=2a^{\mathsf T}$,
$\mathbf1^{\mathsf T}M=2b$ and $\mathbf1^{\mathsf T}M\mathbf1=-4$,
we obtain
\[
 0=P_a^{\mathsf T}MP_b=M+a^{\mathsf T}b.
\]
The zero diagonal in \eqref{eq:triple-mixed-matrix} now gives
\[
 a_i b_i=0,\qquad a_i+8b_i=-6
       \quad(0\le i\le2).
\]
Each $a_i$ is therefore $0$ or $-6$, contradicting
$\sum_i a_i=-2$ in characteristic zero.
This proves $g_f\ne0$ and hence the dimension assertion
by Proposition~\ref{prop:rankone-triple}.
\end{proof}

Thus the original seven-slot fiber has the expected dimension
in the alternating case. By Corollary~\ref{cert}, every nonzero
triple restriction considered above gives $\Val_3(f)=M_3$.

\paragraph{Two-pair restrictions.}
Now suppose that every restriction to a triple vanishes on $M_3$. Choose a
representative in an $S_7$-stable complement to $I$ in $N$. Each triple
symmetrizer sends it into both $I$ and the complement, hence to zero. Only
the last three columns of the table remain.

Set two inputs equal to $D$ and two others equal to $B$.
Denote the resulting operation by $v(D,B;X_1,X_2,X_3)$. Deleting two horizontal two-strips from the
last three shapes leaves $(1^3),(2,1)$ and no shape, respectively. Thus the
space of these operations embeds in $3[1^3]\oplus2[21]$. Its alternating
part has dimension at most three. Identifying $X_1=X_3$ leaves dimension at
most two, since a transposition fixes a line in $[21]$ and kills the sign
component upon averaging.

We next show that all these operations have proportional traces. Before
identifying the pairs, sum the cyclic rotations of the symbol with $r=-p-q$.
Each triple symmetrizer vanishes, so a term with three equal vector
arguments is zero. Among the four passive arguments only terms with two
copies each of $p,q$ survive. Replacing $p$ by $p+\lambda q$ leaves the sum
unchanged, since every new term contains at least three copies of $q$. The
same holds with $p,q$ interchanged. These elementary operations generate
$\mathrm{SL}_2$, so in particular $(p,q)\mapsto(q,-p-q)$ preserves the sum.
It follows that the sum is cyclically invariant in the active arguments
$x,y,z$ alone. Its full symmetrization is zero, so it alternates in these
three arguments.

Swapping $p,q$ also preserves the sum, since $(p,q)\mapsto(q,-p)$ lies in
$\mathrm{SL}_2$ and the degree in each vector is even. The passive labels
therefore give the permutation module on the three pairings of four labels.
The coefficient sum vanishes at $p=q$, excluding the constant line and
leaving the plane $[22]$. Triangle traces thus lie in $[1^3]*[22]$. Its only
constituent with at most two columns is a single $[2^21^3]$. Indeed, the three possible vertical strips give
\[
 [1^3]*[22]=[331]\oplus[3211]\oplus[2^2 1^3].
\]
The first two shapes have three columns. The triangle
traces determine the entire trace by Lemma~\ref{lem:triangle-gap-new}.
Identifying two pairs now leaves at most one sign copy. In particular all
these traces alternate in the three singletons.

To find explicit representatives we use exterior variables to record the
signs of permutations. Attach a separate variable to each matrix in each of
two lists. Variables in the same list anticommute and square to zero.
Variables in different lists commute. Let $L,M$ be the sums of the matrices
in the two lists multiplied by their variables. Put $H=[L,M],\ J=[L^2,M],\
R=[L,M^2]$ in this calculation. In each expression take the coefficient of
the product of all the variables in list order. This gives five operations,
with $X,Y,Z$ denoting the singletons.
\[
\begin{array}{c|cc|l}
 & L&M&\text{expressions}\\\hline
 U,V & DBXY&DBZ& L^2RH,\quad L^2JM^2\\
 A,C,T & DBXYZ&DB & HJL^2,\quad L^2JH,\quad (HJ+RL^2)L^2.
\end{array}
\]
Equivalently, number the positions from zero. To obtain $U,V,A,C$, alternate
$P$ separately on the two lists, placing the first list in positions
$0125,0123,02356,01235$, respectively, and divide by $2,8,4,4$. For $T$ do
the same with $Q$, placing the first list in positions $03456$ and dividing
by four. To check the constants, expand a word and erase the indices within
each list. If its two subsequences have permutations $\sigma,\tau$,
the resulting word in $L,M$ has sign
$\operatorname{sgn}(\sigma)\operatorname{sgn}(\tau)$.
There is no sign for moving one list past the other. For example,
$HM+MH=R$.
Before we identify the two copies of each of $D,B$, every triple
identification vanishes by alternation within the two lists. For $P$ each
return repeats one passive vector three times, so it also vanishes. For $Q$
the last four positions alternate as in $L_i$. The operations $A,C,T$
alternate in $X,Y,Z$. Their independence follows from the following diagonal
entries.
\[
\begin{array}{c|ccc}
 (D,B;X,Y,Z)&A&C&T\\\hline
 (01,10;00,02,20)&(-3,-3,-3)&(-3,-3,-3)&(-9,1,-1)\\
 (01,12;10,21,20)&(2,-5,0)&(0,-5,2)&(3,-5,-1).
\end{array}
\]
For a relation $uA+v'C+wT=0$, subtracting the second entry
from the first in the first row gives $-10w=0$. The two outer
entries in the second row then give $2u=2v'=0$. Thus $A,C,T$
form a basis of the alternating part.
To compare their traces, put $\tau(v)=-\tr v(01,12;10,21,20)/3$.
The second row gives $\tau(A)=\tau(C)=\tau(T)=1$.
For a fixed operation $v$ we abbreviate $\tau(v)$ to $\tau$.

If $v$ is not alternating, we may relabel the singletons so that setting
$X=Z=S$ gives a nonzero operation. Write $Y=W$. The value column below shows
that the corresponding restrictions of $U,V$ are independent. Since the
bound is two, our operation is $aU+bV$ on this restriction.
The trace vanishes on $X=Z$ because it alternates. The original
two-pair operation can still have $\tau\ne0$.

At a nonzero multiple of $02$, the entries $20$, $10,21$ and $11$ give
coordinates in $\slm_3$ modulo the orbit tangent space. To obtain the blocks
below, add $\epsilon E_{ij}$ to the indicated input in the list formulas and
take the coefficient of $\epsilon$. The weights separate the blocks.
\[
\begin{array}{c|c|ccc}
(D,B;S,W)&\text{value}&20&10,21&11\\\hline
(10+21,01+12;02,20)&-3bE_{02}&
 \underset{S_{20}}{3b}&
 \underset{B_{20},S_{10}}{\begin{pmatrix}-3b&3a-3b\\-3b&3a\end{pmatrix}}&
 \underset{S_{11}}{-2b}\\[4pt]
(10+21,00;01,02),\ b=0&-4aE_{02}&
 \underset{W_{20}}{4a}&
 \underset{S_{20},W_{10}}{\begin{pmatrix}8a&0\\2a&-2a\end{pmatrix}}&
 \underset{B_{20}}{-3a}
\end{array}
\]
The products of the three block determinants are $54b^4$ and $192a^4$,
respectively. Use the first row if $b\ne0$ and the second otherwise.
Together with the orbit directions these variations span $\slm_3$. We can
now vary $X$ alone while keeping $Z$ fixed. Adding $00$ in the first row or
$10$ in the second gives a trace derivative of $-12\tau$ or $-6\tau$,
respectively, as one checks on $T$. This supplies the extra direction
whenever $\tau\ne0$. Corollary~\ref{w6draft:geometry-cert} applies in either target space.

It remains to treat alternating $v$. Write $v=uA+v' C+wT$, so $\tau=u+v'+w$.
Each input in the following tuple has a single weight.
\[
 (D,B;X,Y,Z)=(02,10+21;10,mE_{11}+nE_{22},eE_{01}+f'E_{12}).
\]
The total weight is two, so the value is a multiple of $E_{02}$. In weight
$-1$ the columns $D_{10}, Z_{20}$ in rows $10,21$ are
\[
\begin{pmatrix}
 f'\{m(2u+3v'+3w)-n(v'+w)\}&2m\tau+n(u+3w)\\
 e\{-m(3u+2v'+5w)+2n\tau\}&2m\tau-n(2u+3v'+3w)
\end{pmatrix}.
\]
For weight zero take the differential columns $P_0=D_{00}$ and
$Q_0=(m+n)Y_{20}$. Extract the four coefficients by taking $Y=11,22$ and $Z=01,12$
in turn. In a derivative with respect to $D$ or $B$ include both
occurrences.
\[
\begin{array}{c|cccc}
 &me&mf'&ne&nf'\\\hline
 (v)_{02}&-v'-w&-u-3w&-2\tau&3u+2v'+5w\\
 (D_{20})_{20}&3v'-w&3u+5w&3\tau-w&-6u-3v'-7w\\
 \tr P_0&-3\tau&-3\tau&-3\tau&9\tau\\
 \tr Q_0&-3\tau&-3\tau&-3\tau&-3\tau\\
 (P_0)_{11}&-u-2w&-v'&-4u-2v'-5w&2u+3v'+2w\\
 (Q_0-P_0)_{11}&3u+5w&3v'-w&6u+2v'+8w&-2u-v'-3w
\end{array}
\]
If $\tau\ne0$, the value and the weight $-2$ component are generically
nonzero, by the $ne$ entry in the first row and the sum $6\tau$ of the
first three entries in the second row. In the weight $-1$
determinant the coefficient of $e$ is
\[
 -\bigl(2m\tau+n(u+3w)\bigr)
 \bigl(-m(3u+2v'+5w)+2n\tau\bigr)\ne0.
\]
The coefficients of $m$ in the first factor and $n$ in the
second are both $2\tau$. In the last row the linear combination with
coefficients $-2,2,3,0$ equals $12\tau$. Choose a nonzero entry among its first three columns,
set the two parameters in its monomial to one and the others to zero. Then
$P_0$ has nonzero trace, while $Q_0-P_0$ is traceless with nonzero $11$
entry. This proves generic independence modulo the diagonal direction
$(1,0,-1)$ from conjugation.

If $\tau=0$, put $w=-u-v'$. In the rows for $(v)_{02},(D_{20})_{20},(P_0)_{11}$
the coefficients of $me,mf'$ are respectively
\[
 (u,2u+3v'),\qquad (u+4v',-2u-5v'),\qquad (u+2v',-v').
\]
Their coefficient matrices in $(u,v')$ have determinants
$3,3,-1$. Thus each row is nonzero for every nonzero $(u,v')$.
The weight $-1$ determinant is
\[
 n\{em(2u+3v')^2+f'(n-m)u^2\}.
\]
If it vanished identically, we would have $u=2u+3v'=0$, which is excluded.
In either case all required nonvanishing conditions hold simultaneously on a
nonempty open set. Conjugation supplies weights one and two and the
indicated diagonal. Thus at a nonzero multiple of $02$ the differential maps
onto $V_f$, and Corollary~\ref{w6draft:geometry-cert} applies.

Finally suppose that all restrictions to a triple or to two disjoint pairs
vanish. Then $f$ is traceless by the argument at the start of the proof. The
common kernel of these tests on operations contains only copies of $[21^5]$.
Indeed, taking invariants is exact, and the strip calculations show that
both other two-column shapes survive the test with two pairs. At most one
copy of $[21^5]$ occurs in $N/I$, and identifying one pair leaves a single
$[1^5]$ in it.

To exhibit the remaining operation, use $L_j$ locally for the alternation in
$Y_1,\ldots,Y_6$ given by
\[
 L_j=\operatorname{Alt}_6(Y_1\cdots Y_jD Y_{j+1}\cdots Y_6).
\]
On $M_3$ one has $L_2=-L_4$. Indeed $L_0=L_6=0$ and
\[
 0=\tfrac1{5!}\operatorname{Alt}_6s_6(Y_1D,Y_2,\ldots,Y_6)
 =\sum_{j=1}^6 L_j,\qquad
 0=s_7(D,Y_1,\ldots,Y_6)=\sum_{j=0}^6(-1)^j L_j.
\]
We have $L_4-L_2=\operatorname{Alt}_6(Y_1Y_2[Y_3Y_4,D]Y_5Y_6)$.
Alternating within the three consecutive pairs puts it in $J^3$ and proves
properness. Every three-input chart vanishes on $M_3$ because at least three
alternating inputs are diagonal modulo scalars, a space of dimension two.
Thus $L_4-L_2$ lies in $N$, and properness excludes the sign type $[1^7]$.

When $Y_1=D$, this difference gives twice the restriction of $L_4$. The
evaluation below shows that it is nonzero, so it spans the space obtained by
identifying one pair. Some pair in $f$ must give a nonzero multiple, since
vanishing on every pair would make $f$ alternating. For $L_4$ with $Y_1=D$,
the value at
$(D;Y_2,\ldots,Y_6)=(00;01,02,10,12,21)$ is $-E_{02}$. In coordinates
$20,10,21,11$, varying $Y_3,Y_2,Y_5,Y_3$ by $20,20,20,11$, respectively,
gives $\diag(-1,1,-2,1)$. To see this take the coefficient of
$\xi_1\cdots\xi_6$ in $L^4D L^2$ with $L=\sum_iY_i\xi_i$ and exterior
variables $\xi_i$. Corollary~\ref{cert} completes the proof.
\end{proof}

The same calculations determine the ranks of the return and trace maps. Let
$R$ record all first and last returns on the proper component of
Lemma~\ref{lem:septic-open-symbol}. The entries below are multiplicities.
For the final column we use the Specht dimensions $35,15,14,14,6$ given by
the hook-length formula.
\[
\begin{array}{c|ccccc|c}
 & [3211]&[31^4]&[2^21^3]&[2^31]&[21^5]&\dim\\ \hline
 N   &2&2&4&2&3&202\\
 N/I &2&1&3&2&1&161\\
 \pi N&2&1&1&0&0&99
\end{array}
\]
For an identified set $S$, polarization replaces the test by
$e_S=|S|!^{-1}\sum_{\sigma\in\mathfrak S_S}\sigma$. For disjoint
sets use the product of the averages. At each stage take the
submodule
\[
 \bigcap_{g\in\mathfrak S_7}\ker(g e_S g^{-1})
\]
inside the previously undetected space, replacing $e_S$ by the
product for a two-pair test. On a simple summand the intersection
is zero if the test has nonzero image. Averaging is exact; Pieri's
rule gives the following images on the singleton labels.

A dash means that an earlier test has already detected that type.
\[
\begin{array}{c|ccccc}
 & [3211]&[31^4]&[2^21^3]&[2^31]&[21^5]\\ \hline
 3 &[211]&[1^4]&0&0&0\\
 2+2 &-&-&[1^3]&[21]&0\\
 2 &-&-&-&-&[1^5]
\end{array}
\]
For the first row, identifying two more singletons kills $[1^4]$
and leaves one dimension in each $[211]$. The independent restrictions
of $L_1,R_1$ give two copies, and $h$ gives the sign copy.
Every nonzero triple restriction has nonzero trace.
In the second row $A,C,T$ give three sign copies. Identifying $X,Z$
leaves one dimension in each $[21]$, and $U,V$ give two independent
restrictions. Only the parameter $\tau$ contributes to trace.
The last one-pair test gives a nonzero traceless operation.
For example, the two independent restrictions of $U,V$ cannot
come from one copy of $[21]$, since its transposition-fixed
space has dimension one. The same argument applies to $L_1,R_1$
in $[211]$. Thus every upper bound is attained, and
\[
 \dim(N/I)=2\cdot35+15+3\cdot14+2\cdot14+6=161.
\]
For a nonzero nonalternating triple restriction, the differential
is surjective at the point constructed above. In the alternating
case it suffices to consider $h$. By Proposition~\ref{prop:rankone-triple},
$B(E_{00})=2(E_{11}+E_{22})$, whence $\tr B(E_{00})=4\ne0$.
Thus no nonzero triple restriction has identically zero trace,
and the trace map is injective on this space.
On the common kernel of the triple tests the preceding strip
calculation allows at most one trace copy, and $\tau(T)=1$
exhibits it. Hence
\[
 \pi N\simeq 2[3211]\oplus[31^4]\oplus[2^21^3].
\]

The $F_{ij}$ span $I$ and any $41$ of them
form a basis. Lemma~\ref{lem:triangle-gap-new} identifies formal and actual
traces here. Subtracting the last row from the second shows that the
traceless operations in $N/I$ form an $S_7$-module isomorphic to the kernel
of the two end projections. Both have dimension $62$. To distinguish the spaces, the
multilinear polynomial giving $A$ before identification belongs
to $K_0$ and has nonzero trace. The only common type of $K_0$
and $\pi N$ is $[2^21^3]$, with multiplicity one in the latter.
Hence
\[
 \pi K_0\simeq [2^21^3],\qquad
 \dim(K_0\cap\ker\pi)=62-14=48.
\]
On the full return kernel the split exact sequence is
\[
 0\longrightarrow I\longrightarrow N\cap\ker\pi
 \longrightarrow \ker\bigl(\pi:N/I\longrightarrow C_7\bigr)
 \longrightarrow0.
\]
In particular $\dim(N\cap\ker\pi)=41+62=103$. Since $\ker R=N$, we
obtain
\[
 \rank R=1260-202=1058,\qquad
 \rank(R,\pi)=\rank R+\dim\pi N=1058+99=1157.
\]

Their decomposition also follows directly. The seven polynomials
$(-1)^{i-1}x_i s_6(\widehat{x_i})$ are permuted with the sign
of the permutation, so their span is $[1^6]*[1]$. Therefore
\[
 P_7\cap\Id(M_3)
 \simeq [1^7]\oplus3[21^5]\oplus[2^21^3]\oplus[31^4],
 \qquad \dim(P_7\cap\Id(M_3))=48.
\]
This space contains nonproper polynomials, whereas
$K_0\cap\ker\pi$ consists entirely of proper ones.
\section{Joint differentials and exceptional supports on \texorpdfstring{$3\times3$}{3 by 3} matrices}\label{sec:joint}

\begin{theorem}\label{thm:m3-joint-support}
Let $f\in J^3$ be a multilinear septic on $M_3$.
Suppose a chart with four passive diagonal inputs has at least
one return, so at least one of the sets $a,b,c$ is nonempty. Then $\Val_3(f)=V_f$.
\end{theorem}

By Proposition~\ref{thm:m3-slot-support} and
Theorem~\ref{thm:original-slot-rank-six}, only $c=0$ remains:
\[
\begin{array}{ll}
\tr F=0&\text{Proposition~\ref{prop:zerotrace}},\\
\tr F\ne0,\ |E|=3&\text{Theorem~\ref{thm:three-regular}},\\
\tr F\ne0,\ |E|=1&\text{Theorem~\ref{thm:m3-five-profiles}}.
\end{array}
\]
The proof of Theorem~\ref{thm:three-regular} uses
Section~\ref{tech:4} and Lemma~\ref{lem:dihedral-norm}, both
independent of the image assertion. Work over the field of rational
functions in the passive entries. For a labeled triangle $\mathcal C$
and a permutation $\sigma$ of its vertices,
\[
 T_{\sigma\mathcal C}=P_\sigma\sigma(T_{\mathcal C}),\qquad
 \theta_{\sigma\mathcal C}=\sigma(\theta_{\mathcal C}),\qquad
 \theta=\sum_iT_i.
\]
Thus relabeling preserves nonvanishing, though the coefficients
may differ at fixed passive entries. We use \eqref{eq:cut-symbol}
and Lemma~\ref{lem:rank-principle} throughout.

\begin{proposition}\label{prop:zerotrace}
Let $f\in P_7\cap J^3$ on $M_3$. Suppose that a three-input
chart has at least one return and has zero trace. Then
$\Val_3(f)=V_f$, even if $f$ itself has nonzero trace.
\end{proposition}
\begin{proof}
By Proposition~\ref{thm:m3-slot-support} and
Theorem~\ref{thm:original-slot-rank-six}, we may assume $c=0$
and, up to reversal and relabeling, either $a,b\ne\varnothing$
or $(a,b)=(0,63)$. In both cases we construct a value
$N=e_0\rho\ne0$ of the chart $F$ with $\rho_0=0$ and
\[
 \im d_{\rm active}F+[M_3,N]=\slm_3.
\]
We keep enough free inputs to use Lemma~\ref{lem:septic-two-marker}
if a trace direction is needed.
For each directed edge $ij$, collect the three entries
$(X_{ij},Y_{ij},Z_{ij})$ of the active inputs into one vector
in $K^3$. We use the notation
\[
        A=01,\quad B=02,\quad C=10,\quad D=20,\quad U=12,\quad V=21
\]
for these vectors. Let $P,L,T$ denote the trilinear forms
for the first return, last return and triangle, with supports
$a,b,d$, respectively. For instance, $P(U,V,C)$ is the contribution
of the walk $1210$ to entry $10$. The arguments specify the
ordered vertices, so a different walk can have different coefficients.

Consider a row value $N=pE_{01}+qE_{02}\ne0$. Simultaneous
conjugation already supplies $[M_3,N]$. To see which directions
are still needed, apply Lemma~\ref{lem:rho} with $\rho=(p,q)$.
The linear form $(a,b)\mapsto pb-qa$ has kernel $K\rho$.
Thus for a variation $H$ of the output we can use the following
four coordinates on $\slm_3/[M_3,N]$,
\[
 H_{10},\qquad H_{20},\qquad
 Q_1=pH_{12}-qH_{11},\qquad Q_2=qH_{21}-pH_{22}.
 \tag{S}\label{eq:row-S}
\]
This also works if $p=0$ or $q=0$. Indeed only $(p,q)\ne0$
is needed for the functional to have rank one.
It suffices to make these four forms independent as the active
inputs vary.

Suppose first that both returns occur. Take $C=D=0$ and let
$A,B,U,V$ vary freely. The only possibly nonzero entries are
$p=L(A,U,V)$ and $q=L(B,V,U)$, both generically nonzero.
In particular this family allows arbitrary entries on $01,12$.

From now on, $C,D$ denote variations of the two zero vectors
at this base point. The first two coordinates in \eqref{eq:row-S} are
\[
               H_{10}=P(U,V,C),\qquad H_{20}=P(V,U,D).
\]
Each is nonzero and they involve disjoint sets of variables.
Write $K_C,K_D$ for their respective kernel planes. Lemma~\ref{lem:joint-fiber}
reduces the joint rank to independence of $Q_1,Q_2$ on
$K_C\oplus K_D$.
The walk expansion gives
\[
\begin{array}{ll}
 H_{12}=P(C,A,U)+L(U,D,B), & H_{11}=T(C,B,V)+T(U,D,A),\\
 H_{21}=P(D,B,V)+L(V,C,A), & H_{22}=T(V,C,B)+T(D,A,U).
\end{array}                                                       \tag{R}\label{eq:row-R}
\]

Call two words that are reverses of each other a reversal pair.
We may assume $a$ is not a reversal pair, transposing the chart
if needed. Indeed, if both supports are such pairs, equal middle
labels give exactly two exceptional letters. Distinct middle labels
give three exceptional letters of which two occur only once.
Both cases are settled by Proposition~\ref{thm:m3-slot-support}.
For the reversed polynomial $f^{\rm rev}$,
$df^{\rm rev}_{\mathbf A}(\mathbf H)
  =(df_{\mathbf A^{\mathsf T}}(\mathbf H^{\mathsf T}))^{\mathsf T}$.
Thus transposition preserves the rank and turns the row test
into a column test. Reversing a directed two-edge path still
gives the same path up to a permutation of the vertices.

Let $\lambda=P(U,V,-)$, $K_C=\ker\lambda$, and let $E_{\rm last}$ be the
set of last labels in $a$. The required claim is
$P(-,A,U)|_{K_C}\not\equiv0$. If it failed generically, then
\[
 P(-,A,U)\in \langle\lambda\rangle\text{ for generic }A
 \quad\Longrightarrow\quad \rank P(-,-,U)=1
\]
over the parameter field. The nonzero first-label support
would be $E_{\rm last}$, the support of $\lambda$. For a rank-one
matrix $rs^{\mathsf T}$ with zero diagonal,
$r_i s_i=0$ for every $i$; thus the middle-label support
would be disjoint from $E_{\rm last}$. Each word uses distinct first
and last labels in $E_{\rm last}$, so $|E_{\rm last}|=2$ and every word has
the remaining label in the middle. The two possible words
are reverses and both must occur (both end labels occur).
This contradicts our choice of $a$.

If a triangle occurs, set $B=0$. Then $q=0$ and generically
$p\ne0$. On $K_C\oplus K_D$, the last two coordinates of \eqref{eq:row-S}
become $pP(C,A,U)$ and $-pT(D,A,U)$. The first is nonzero by
the claim. For the second, zero trace requires at least two
rotations in some triangle class. Thus $T(-,-,U)$ has at least two nonzero rows and
two nonzero columns. By the same zero-diagonal observation its
rank is at least two. Thus as $A$ varies the covectors $T(-,A,U)$
cannot all annihilate $K_D$. This proves independence.

If there is no triangle, then $d=0$. Restricting $Q_1,Q_2$
to directions $C\in K_C$ and $D\in K_D$ gives the matrix
\[
 \diag(p,q)
 \begin{pmatrix}
  P(C,A,U)&L(U,D,B)\\
  L(V,C,A)&P(D,B,V)
 \end{pmatrix}.                                                    \tag{R$_0$}
\]
We need one choice of $C,D$ making this matrix invertible.
Fix generic $U,V$ and passive data. As $A,C$ vary, the first
column before scaling has generically nonzero first coordinate.
If it spans the plane or the first axis, then by exchanging
vertices $1,2$ the second column spans the plane or the second
axis, respectively. The first column depends on $A,C$ and the
second on $B,D$, so we can make them independent. We can also
impose $pq\ne0$ by openness.

It remains to rule out a fixed line other than a coordinate axis.
Such a line gives $P(C,A,U)=k L(V,C,A)$ on $K_C$, where $k\ne0$
depends only on $U,V$ and passive data. The coefficient of $A_j$
in the difference is a linear form in $C$ that vanishes on $K_C$,
so it is proportional to $\lambda$. For $j\in E_{\rm last}$ its $C_j$
coefficient is zero while $\lambda_j\ne0$. Thus the coefficient
of $A_j$ vanishes for every $C$. Comparing the $C_i$ terms gives
\[
 ijl\in a,\quad j\in E_{\rm last}
 \quad\Longrightarrow\quad
 lij\in b,\qquad k\in K(\text{passive data})^\times U_l/V_l.
\]
This is impossible if $|E_{\rm last}|=3$, since different terminal labels
force different ratios. If $E_{\rm last}=\{l\}$, restriction merely sets
$C_l=0$. Then no word of $b$ ends in $l$, since any such term
would survive and $P(C,A,U)$ omits $A_l$. Any $ijl\in a$
forces $lij\in b$, so the exceptional letters are precisely
$i,j$, a case settled by Proposition~\ref{thm:m3-slot-support}.

Finally let $E_{\rm last}=\{i,j\}$ and let $h$ be the remaining letter.
As $a$ is not a reversal pair, we may interchange $i,j$ so that
$hij\in a$. The preceding implication fixes $k$ as $U_j/V_j$ up to a passive
factor, so $hji\notin a$. A word must end in $i$,
so $jhi\in a$. Write $F_r$ for the coefficient of $C_r A_h$
in the difference. Proportionality to $\lambda$ gives
$F_i\lambda_j=F_j\lambda_i$, an equality linear in $U_h$.
Only $\lambda_j$ depends on $U_h$, with nonzero coefficient
from $hij$. Thus $F_i=F_j=0$, since $\lambda_i\ne0$.
But $F_j$ has a nonzero $U_i$ term from $jhi$, which
$kL(V,C,A)$ cannot supply. This proves independence in \eqref{eq:row-S}
when both returns occur.

Now suppose $(a,b,c)=(0,63,0)$, so only last returns occur and
all six orders contribute. For any label $h$ take $A,B,U$
arbitrary, $C=V=e_h$ and $D=0$. We may also scale $C,V$
independently. The only possible outputs are again $p=L(A,U,V)$
and $q=L(B,V,U)$, with the entries on $01,12$ free.

With primes for variations, the first two coordinates of \eqref{eq:row-S} are
$L(C,B,D')$ and $L(D',A,C)$. On the two coordinates of $D'$
other than $h$, say $i,k$, their matrix has the form
\[
  \begin{pmatrix}
    \lambda_1 B_k & \lambda_2 B_i\\
    \lambda_3 A_k & \lambda_4 A_i
  \end{pmatrix},
\]
where all four passive coefficients are nonzero by full support.
Its determinant is generically nonzero because the two products
have different weights. When $d=0$, vary $D'_h$ to obtain
$H_{12}=L(U,D',B)$ and $C'_i$, $i\ne h$, to obtain $H_{21}$
via $L(V,C',A)$. These two variations leave the first two
coordinates zero and supply the other two independently.

If $d\ne0$, zero trace requires at least two rotations of a
triangle. At most one rotation puts $h$ in the middle, so
we may name $i,k$ so that some triangle word is $ikh$ or $hki$.
Set $B=e_k$ and take $U$ generic. Since both $A_i,A_k$ occur in
$p$, choose $A_i\ne0$ and solve for $A_k$ to make $p=0$. Then $q\ne0$,
and the first two coordinates are still independent, using $D'_i$
and $D'_k$ successively. On $C',V'$ the other coordinates reduce to
\[
 Q_1=-q\bigl(T(C',B,V)+T(C,B,V')\bigr),\qquad
 Q_2=q\bigl(L(V',C,A)+L(V,C',A)\bigr).
\]
Here $p=0$ does not invalidate \eqref{eq:row-S}, since $q\ne0$.
The first form is nonzero at index $i$ by the chosen triangle
and vanishes at index $k$. The second is nonzero at index $k$
because $A_i\ne0$. This proves independence.

It remains to recover the trace direction if needed. Both families
allow arbitrary diagonal parts for the three marked inputs, and
in the second family the two multiples of
$e_h$ may independently be zero. Thus either family contains
every test on a subset of the path $01,12$, with the remaining
marked letters diagonal.

If $\tr f\equiv0$, Corollary~\ref{w6draft:geometry-cert} suffices. Otherwise choose
an inclusion-minimal set $S$ of passive inputs on the full chart,
with all active inputs free, as in Lemma~\ref{higher-trace}.
Simultaneous conjugation preserves minimality, since the
replacement inputs are unrestricted. Apply
Lemma~\ref{lem:septic-two-marker}
to $\tau_S$. On $M_3$ the cycle is a triangle. Each released input
must occur as an edge. A diagonal value in a released slot
could be absorbed into the original free diagonal in that slot,
contrary to minimality. Hence the marked edges form
a subset of a directed two-edge path up to vertex permutation.
Thus $\tau_S$ is nonzero somewhere on our family. By irreducibility
we can keep it nonzero at a point satisfying the rank condition.
Applying Lemma~\ref{higher-trace} with all active variations
and simultaneous conjugation finishes the proof.
\end{proof}

\begin{theorem}[Three exceptional letters]\label{thm:three-regular}
Suppose $c=0$, $|E|=3$ and the chart trace is nonzero.
There is a nonzero rank-one square-zero value with original
differential onto $M_3$.
\end{theorem}
\begin{proof}
If both supports are nonempty, apply Theorem~\ref{cor:unified-two-return}.
Otherwise reverse the words if necessary so that $a=0$.
All three letters occur at the last position in $b$. If $|b|\le4$,
two occur exactly once, and the weighted permutation argument of
that theorem applies. Hence $5\le|b|\le6$.
\paragraph{One-sided returns with five or six orders.}
Suppose every root-row test below fails over the generic passive
field. Use $C=V=e_h$, $D=0$, $B=e_k$ for distinct labels
$i,k,h$, and take $A,U$ generic. We require
\[
 hki,\ kih,\ khi\in b.
\]
The $D'_i,D'_k$ pivots in Proposition~\ref{prop:zerotrace} are triangular with nonzero
diagonal, using $hki,kih$. We have
$q=L(B,V,U)\ne0$ by $khi$, and $p=L(A,U,V)\ne0$
since at most one order is missing. On $J_l=(C'_l,V'_l)$
for $l=i,k$ and on $D'_h$ both pivots vanish.
The pair $J_k$ supplies $Q_2$ alone, through the term
$q L(V,C'_k,A)$ with word $hki$.
On $J_i$ the trace $\Omega$ uses both assignments $ikh,hki$
around $1021$, so is nonzero. There $Q_1=-qH_{11}$.
Thus failure forces $H_{11}=r_k^-\Omega$ on $J_i$.
This is the ratio at vertex 1 on the negative triangle
with opposite edge $02$ labeled $k$, valid for both assignments
even if one trace coefficient vanishes. The independent rows
$\Omega,Q_2$ on $J_i,J_k$ force $Q_1+qr_k^-\Omega$ to vanish
also on $D'_h$. Consequently
\[
 p L(U,e_h,e_k)
   =q\bigl(T(U,e_h,A)-r_k^- t^+(A,U,e_h)\bigr).             \tag{L}\label{eq:tag-L}
\]
Here $t^+$ sums the three starts on $0120$, and $T$ starts
at vertex 1. All occurrences carry the coefficients of their
own walks.

With missing word $xyz$, take $(i,h,k)=(x,y,z)$.
The three orders required above are $yzx,zxy,zyx$.
The left side vanishes. Thus the positive triangle starting
at 1 with opposite label $y$ has ratio $r_z^-$ to its trace.
Interchange vertices 0 and 2, transporting the passive data.
This gives equality of the negative ratio with opposite label
$y$ and the positive ratio with opposite label $z$, for both
assignments. Indeed the transported scalar is uniquely fixed
by the nonzero trace row. Now $(i,h,k)=(x,z,y)$ is also
admissible, using $zyx,yxz,yzx$. The right side of \eqref{eq:tag-L} vanishes but $xzy$ occurs
on the left. This proves regularity for five orders.

With all six orders, the comparison on $J_i$ holds for every
$k$ and, by transport, at every vertex in either orientation.
If only one trace class occurs, these comparisons kill the
triangle entries on the other class. Cancelling $U_i$ from
$L(U,e_h,e_k)$ and $q$ in \eqref{eq:tag-L} is then impossible, since $p$
uses both $A_iU_k,A_kU_i$ and the right side uses only one.
Thus both classes occur.

For a fixed directed
triangle divide each of its three diagonal coefficients by the
total trace coefficient of the assignment. The preceding
proportionality, applied at each vertex, says that the normalized
coefficient at vertex $j$ depends only on the label $l$ on the
opposite edge. Indeed, at vertex $1$ the two assignments on
$J_i$ have the same label $k$ on the opposite edge $02$ and
exchange the other two labels. Permuting the vertices gives
all the comparisons. Write $r_{jl}$ for these coefficients.
Their sum along each permutation is one. Swapping two labels gives
\[
 r_{ji}+r_{kl}=r_{jl}+r_{ki},\qquad
 r_{ji}=r_{j1}+r_{1i}-r_{11}.
\]
Thus all rows have the same differences between columns.

If a row is nonconstant, relabel vertices and choose $i$ with
$r_{1i}$ different from both $r_{1h},r_{1k}$. Then also
$r_{2i}\ne r_{2h}$. Set $A_k=0$, $A_i\ne0$ and take $B,U$ generic.
Again $H_{10},H_{20}$ are independent and $pq\ne0$.
On $J_i,J_k$ the ratios $Q_1/\Omega$ are $-qr_{1k},-qr_{1i}$.
On the two coordinates of $J_i$ the ratios $Q_2/\Omega$ are
$-pr_{2i},-pr_{2h}$, since $A_k=0$ kills the last returns there.
Divide each column by its trace entry. The two columns of $J_i$
and either column of $J_k$ now have determinant, up to sign,
\[
 pq(r_{1i}-r_{1k})(r_{2i}-r_{2h})
\]
in the rows $\Omega,Q_1,Q_2$. This is nonzero, contradicting
the assumed rank bound. Hence each row is constant. Applying
the same argument to both directed triangles, we see that the
diagonal output has the form
\[
              s^+t^+(A,U,D)+s^-t^-(B,V,C)
\]
with vectors $s^\pm$ of coordinate sum one. For a vertex
transposition $\sigma$ interchanging the two triangles we have
$s^-=P_\sigma\,\sigma(s^+)$. On substituting these ratios in \eqref{eq:tag-L}, the difference
$s^+_1-s^-_1$ is nonzero since the left side is nonzero.
In particular these two vectors are fixed as the active triples vary.
Here $t^\pm$ are the traces of the two directed triangles.
Write $\delta=s^+-s^-$, and denote the active triples on
$i\to i+1,i\to i-1$ by $v_i,w_i$, respectively, modulo three.
For an assignment $\sigma$ of the three labels to the three
vertices, denote by $T,T',P_i,R_i$ its coefficients in
\[
 t^+,\quad t^-,\quad F_{i+1,i+2},\quad F_{i+2,i+1},
\]
respectively. We suppress $\sigma$ in $T_\sigma,T'_\sigma,
P_i^\sigma,R_i^\sigma$ while the labels at the vertices are fixed.
These eight entries use all $v$, all $w$,
only $w_i$ among the $w$'s, and only $v_i$ among the $v$'s.
All weights are nonzero.

\paragraph{The root-row identities.}
Recall that
$(v_0,v_1,v_2)=(A,U,D)$ and $(w_0,w_1,w_2)=(B,C,V)$.
In \eqref{eq:tag-L} take $\sigma=(k,i,h)$ in vertex order.
The single-start triangle term there is $s^+_1 t^+$ and
$r_k^-=s^-_1$.
There $p=L(A,U,e_h)$, $q=R_1 U_i$ and
$L(U,e_h,e_k)=P_0 U_i$. Hence
\[
 P_0 L(A,U,e_h)=\delta_1 R_1 t^+(A,U,e_h).
\]
In particular $\delta_1\ne0$. Comparing $A_kU_i$ and
$A_iU_k$ shows that $P_2/T$ depends only on $\sigma(2)=h$.
More precisely, with $\sigma'=(i,k,h)$ the two coefficient
equations are
\[
 P_0^\sigma P_2^\sigma=\delta_1 R_1^\sigma T_\sigma,\qquad
 P_0^\sigma P_2^{\sigma'}=\delta_1 R_1^\sigma T_{\sigma'} .
\]
The superscripts on $P_0$ and $R_1$ stay fixed because $B=e_k$
is fixed before the common $U_i$ is cancelled.
Cycling vertices and then reflecting them, with their passive
data, gives for each $\{i,j,k\}=\{0,1,2\}$
\[
 P_jP_k=\delta_i R_iT,\qquad
 R_jR_k=-\delta_i P_iT',\qquad P_i/T\text{ depends only on }i,\sigma(i).
 \tag{LR}\label{eq:tag-LR}
\]
Reflection exchanges the orientations, hence negates the
transported difference. All $\delta_i$ are nonzero. Multiplying
the forward laws with indices $j,k$ gives
$P_i\prod_lP_l=\delta_j\delta_k R_jR_k T^2$. Substituting the
reverse law and cancelling $P_i$ yields
\[
 \prod P_i=-T^2T'\prod\delta_i,\qquad
 P_iR_i=-\delta_{i+1}\delta_{i+2}TT'.                         \tag{LR2}\label{eq:tag-LR2}
\]

\paragraph{Reduction to one trilinear form.}
Prescribe $t^+=1,t^-=-1$ and the hollow entries of
$N=\mathbf1\delta^{\mathsf T}$. Then $\diag N$ has entries $\delta_i$
and $N^2=(\sum_i\delta_i)N=0$. Normalize each of the eight outputs
by its prescribed value and put $d_{i,\sigma(i)}=P_i/(T\delta_{i+2})$.
Replace $(w_i)_l$ by $d_{il}(w_i)_l$. By \eqref{eq:tag-LR}
and \eqref{eq:tag-LR2}, the normalized
weights for zero, one, two and three substitutions are
\[
 T,\quad Td_{i,\sigma(i)},\quad
 Td_{j,\sigma(j)}d_{k,\sigma(k)},\quad T\prod_i d_{i,\sigma(i)}.
\]
Thus after the invertible input change all eight evaluations
use the same trilinear form with coefficients $T=T^\sigma$,
and all targets are one. Write $w$ for the rescaled columns.

\paragraph{The contraction pencil.}
In this paragraph only, $T$ denotes the common form and the six capital letters below denote scalars.
Write its coefficients in order $012,021,102,120,201,210$
as $A,B,C,D,E,F$. In the pair-difference coordinates the
prescribed values are $T(v_0,v_1,v_2)=1$ and zero for every
nonempty substitution by $u_i=w_i-v_i$.
The contraction $T(x,y,z)=y^{\mathsf T}M(x)z$ has
\[
 M(x)=
 \begin{pmatrix}0&E x_2&C x_1\\ F x_2&0&A x_0\\
 D x_1&B x_0&0\end{pmatrix},\qquad
 \det M(x)=\Delta x_0x_1x_2,\quad \Delta=ADE+BCF.
 \tag{DP}\label{eq:tag-DP}
\]
If $\Delta\ne0$, set
\[
\begin{array}{ll}
 u_0=e_1+e_2,&v_0=e_0+(A/C)e_2,\\
 u_1=e_0+e_1,&v_1=De_1-Fe_2,\\
 u_2=e_0-(F/C)e_2,&v_2=Ce_1-Ee_2.
\end{array}
\]
Writing $Y=(v_1,u_1)$, $Z=(v_2,u_2)$, one obtains
\[
 Y^{\mathsf T}M(u_0)Z=0,\qquad
 Y^{\mathsf T}M(v_0)Z=\diag(-\Delta,0).
\]
The first columns of $Y,Z$ are the left and right kernel
vectors of $M(u_0)$; its rank is two. Varying $Y,Z$ gives
the three entries other than $11$ in the first matrix
(rows numbered $1,2$), and varying $u_0$ along $e_0$
gives its $11$ entry $-\Delta$. On the kernel of these
four responses, changes of bases of the two planes give
the three tangent directions to the rank-one second
matrix; varying $v_0$ along $e_2$ gives its $22$ entry $F$.
Thus the eight-coordinate differential is onto. Scale
one pair by $-1/\Delta$ to obtain the prescribed value.

The change from $w$ to $u$ acts by invertible finite differences
on the eight outputs. Undoing both changes, we obtain $N$.
The original differential therefore contains the hollow space
and a trace direction. Modulo hollow matrices the commutators
$[E_{ij},N]$ have diagonals $\delta_i(E_{ii}-E_{jj})$.
They supply the traceless plane, giving rank nine.

\paragraph{Common triangle factors and cyclic compatibility.}
It remains to exclude $\Delta=0$. From here on $T,T'$ again
denote the two trace coefficients of a fixed assignment.
Let $A_\alpha$ be the cut coefficient on $(0,1,2,0)$
for the assignment $\alpha$ of the three active letters.
Work in the polynomial ring in the independent passive
entries, and let $\rho$ rotate the vertex labels and
$\tau$ cyclically rotate the active word in its three
positions. By the normalization above, all six
$A_\alpha$ are nonzero: if a diagonal coordinate
vanished identically, cyclic vertex relabeling would
kill all three; the trace-class assumption then applies.
Write
\[
 A_\alpha=g B_\alpha,\qquad
 \gcd_\alpha B_\alpha=1.
\]
The normalization gives
$\rho(A_{\tau\alpha})/A_\alpha=s_1^+/s_0^+$ independently
of $\alpha$. The primitive tuples $(B_\alpha)_\alpha$ and
$(\rho B_{\tau\alpha})_\alpha$ are therefore proportional
by a constant $\xi\in K^\times$: in lowest terms the
denominator of the proportionality divides every entry of
the first tuple, and the numerator every entry of the
second. Iteration gives $\xi^3=1$. In particular
\begin{equation*}
 \boxed{\displaystyle
  s_j^+=\frac{\xi^j\rho^j g}
               {g+\xi\rho g+\xi^2\rho^2g}.}
 \tag{TG}\label{eq:tag-TG}
\end{equation*}
This is an identity of rational functions in the passive
data. It also holds using the gcd of only one nonzero
cyclic trace class. The denominator is nonzero because
the class has nonzero trace. The cut coefficients are multiaffine in the four passive slots,
so $g$ and the primitive tuple occupy disjoint subsets of slots.
If the primitive tuple has degree at most two, its minimum
order on each collision is zero. Otherwise cyclic compatibility
makes all its entries vanish on all three collision loci.
A nonzero multilinear polynomial in at most two slots with
these vanishings is necessarily a scalar multiple of the
exterior product of the two difference vectors:
vanishing on the three coincidence hyperplanes kills the scalar
direction on either side and the symmetric quadratic part on
the two-dimensional difference space (three different lines).
Such entries in fixed slots are proportional, contradicting
primitivity. This argument includes nonproper symbols.

Cancel the cyclic common factor
$h=\gcd(g,\rho g,\rho^2g)$, and write $G=g/h$.
Since $\rho h=\eta h$ with $\eta^3=1$, put
$\lambda=\xi\eta$ and
\[
 S=G+\lambda\rho G+\lambda^2\rho^2G,\qquad
 s_j^+=\lambda^j\rho^jG/S.
\]
Let $\kappa$ interchange vertices $1,2$ while fixing vertex
$0$; then $\kappa\rho\kappa=\rho^{-1}$ and
$s_j^-=\kappa(s_{-j}^+)$. We claim that $S$ and $\kappa S$ are associates.
Otherwise take an irreducible factor $D$ of $S$ absent from
$\kappa S$. By multiaffinity it has multiplicity one.
It divides at most one of $G,\rho G,\rho^2G$, since two would
force all three. Thus two coordinates of $\delta$ have simple
poles along $D$, say those complementary to $i$.
The trace $T=hSB_\sigma$ has order one there and $T'$ order
zero, since the other factors use disjoint passive slots,
also after reflection. Hence the right side of the second
identity in \eqref{eq:tag-LR2} has order $-1$, impossible for $P_iR_i$.
Thus $\kappa S=\pm S$. Since $\rho S=\lambda^{-1}S$ and
reflection inverts the rotation, $\lambda=1$.

\paragraph{Collision orders by polarization.}
Put $p=z_1-z_0$, $q=z_2-z_1$, $r=p+q$ and use the orders
$\nu_p,\nu_q,\nu_r$ in the corresponding collision ideals.
For the triangle and last return of each word the original
first-return vanishing and adjacent-collision factors give
\[
 A_\alpha\in I_r^2\cap I_p\cap I_q,\qquad
 L_\alpha\in I_q^2\cap I_p\cap I_r,\qquad
 L_\alpha\equiv A_\alpha\pmod{I_p^2}.
 \tag{VC}\label{eq:tag-VC}
\]
Indeed the nonadjacent equality $z_2=z_0$ and the adjacent
equality $z_3=z_2$ are independent before restriction to the
triangle, giving $I_r^2$. The two adjacent equalities in the
last return give $I_q^2$; its restriction at $r=0$ is a first return and hence vanishes. After factoring the first-step
difference, changing $z_3$ by $p$ proves the congruence.
These arguments do not require properness.

We use two elementary degree observations, with the vertex
action $\rho(p,q)=(q,-r)$ and $\kappa(p,q)=(r,-q)$.
Independent collision orders add to a lower bound on degree,
since independent difference coordinates generate their ideals.

\emph{(i)} In degree at most three, the orders $(1,1,2)$
as lower bounds force zero cyclic average. In coordinates
$(p,r)$ the polynomial $Q(p,r)$ has bidegree $(1,2)$, with
$Q(r,r)=0$ by the remaining collision. Write $Q(a;b,c)$
for its polarization in the quadratic variable.
The three rotations sum to
\[
 Q(p,r)+Q(r,p)-Q(r,p-r)
 =Q(p,r)+2Q(r;p,r)=0
\]
by differentiating $Q(r,r)=0$.
This also disposes of scalar-coordinate terms, since the
independent orders already exhaust degree three.

\emph{(ii)} If a nonzero polynomial $H$ of degree at most four
vanishes on all collisions, has zero cyclic sum and
$\kappa H=\chi H$ ($\chi=\pm1$), its orders are
\[
 (\nu_p,\nu_q,\nu_r)(H)=
 \begin{cases}(1,1,1),&\chi=-1,\\ (1,2,1),&\chi=1.\end{cases}
 \tag{HO}\label{eq:tag-HO}
\]
In fact put $m=\nu_p(H)=\nu_r(H)$ and $n=\nu_q(H)$.
The cyclic sum forces $n\ge m$ (otherwise its lowest-order
term at $p=0$ is unique). If $m\ge2$, degree forces
$m=n=2$ and bidegree $(2,2)$ in $p,q$. Order two at $r=0$
then gives both shear identities
$H(p,q)=H(p,p+q)=H(p+q,q)$ by expanding in $r$.
The successive shears
\[
 (p,q)\mapsto(p+q,q)\mapsto(p+q,-p)\mapsto(q,-p)\mapsto(q,-p-q)
\]
preserve $H$. Thus the cyclic sum is $3H$, a contradiction.
Hence $m=1$. Also $n\le3$ and its
parity is the reflection character (the reflection fixes
$q=0$ pointwise and negates its normal). To exclude $n=3$,
use bidegree $(1,3)$ and $H(q,q)=0$. Its polarized identity
$H(p,q)+3H(q;p,q,q)=0$ shows the bidegree $(1,3)$ part
of $H(q,-r)$ equals $H(p,q)$, while $H(-r,p)=-H(q,p)$
has bidegree $(3,1)$. The cyclic sum would have
$(1,3)$ part $2H$, a contradiction.
No Specht splitting or comparison between different
passive-slot components is needed.

\emph{Reduction of the common factors.}
If $\deg g\ge2$, the primitive tuple has degree at most two
and minimum order zero at every collision, as observed above.
Thus \eqref{eq:tag-VC} gives $\nu(g)\ge(1,1,2)$.
If $\deg g=1$ and $\nu_r(g)=0$, cyclic compatibility would
force all primitive entries to have order at least two at
both $p$ and $q$, impossible in degree three.
If $\deg g=1$ and $\nu_r(g)>0$, then $g$ is a linear
difference at $r$, so $h$ is constant and $\lambda=1$ gives
$S=0$. Constant $g$ gives uniform diagonal, contrary to
$\delta_1\ne0$.

Let $d$ be the common collision order of $h$.
If $d=0$, $G=g/h$ retains the three lower bounds; (i) and
$S\ne0$ force $\deg G=4$, hence $h$ constant.
If $d\ge2$, $\deg h\ge4$ gives uniform diagonal.
If $d=1$, $\deg h\ge2$ and $G$ vanishes at $r=0$.
A degree at most one $G$ then has zero cyclic sum.
Consequently $\deg h=\deg G=2$ and $h$ is an exterior
product of two passive differences, cyclic invariant.
In every remaining case $\deg g=4$, $\xi=\eta=1$; cyclic
compatibility makes the constant primitive entries $B_+,B_-$
depend only on parity.
The full trace factor $S_f=g+\rho g+\rho^2g$ satisfies
$\kappa S_f=\varepsilon S_f$, $\varepsilon=\pm1$
(the sign includes that of $h$). Put
\[
 H=g-\varepsilon\kappa g\ne0,\qquad
 \delta_j=\rho^jH/S_f.
\]
This $H$ has zero cyclic sum, vanishes at all three
collisions, and $\kappa H=-\varepsilon H$.
Its orders follow directly from \eqref{eq:tag-HO}.

\paragraph{The final cyclic product.}
By \eqref{eq:tag-LR}, $L_\alpha/B_\alpha=L_l$ depends only on the
last label $l$ of $\alpha$. Indeed $T=B_\sigma S_f$ and
$T'=\varepsilon B_{\bar\sigma}S_f$, with the bar indicating
opposite parity. For $l=\sigma(i)$ the path of $P_i$ is
$i+1\to i+2\to i\to i+2$, of weight
$B_\sigma\rho^{i+1}L_l$. Its reverse-orientation counterpart
$R_i$ has weight $B_{\bar\sigma}\rho^{i+2}\kappa L_l$.
The second equality in \eqref{eq:tag-LR2} now reads
\[
 B_\sigma B_{\bar\sigma}(\rho^{i+1}L_l)(\rho^{i+2}\kappa L_l)
 =-\varepsilon B_\sigma B_{\bar\sigma}
       (\rho^{i+1}H)(\rho^{i+2}H).
\]
Indeed the two denominators $S_f$ in the differences cancel
$S_f^2$ in $TT'$. Cancel the nonzero parity factors, then
apply $\rho^{-(i+1)}$ to the whole equality. This gives
\[
 L_l(\rho\kappa L_l)=-\varepsilon H\rho H .                   \tag{FC}\label{eq:tag-FC}
\]
The reflection $\rho\kappa$ fixes the collision $p=0$
and exchanges $q=0$ and $r=0$.
If $\varepsilon=1$, the $q$ order on the left is at
least three by \eqref{eq:tag-VC}, but the right has order two.
Hence $\varepsilon=-1$. Now $\nu(H)=(1,2,1)$ and
$\nu(\rho H)=(1,1,2)$ in the order $p,q,r$. Writing
$\nu(L_l)=(u,v,w)$, \eqref{eq:tag-FC} gives
$(2u,v+w,v+w)=(2,3,3)$. Since $v\ge2$ and $w\ge1$,
$\nu(L_l)=(1,2,1)=\nu(H)$.

We use Lemma~\ref{lem:dihedral-norm}, which applies to a
reflection fixing several simultaneous collision pairs as well.
Here $s=\rho\kappa$ fixes $p=0$, $H$ is $\kappa$-even, and
\eqref{eq:tag-FC} is its factor identity. The equal collision-order triples
supply the order hypothesis of that lemma. Moreover \eqref{eq:tag-VC} gives
$L_l\equiv g\equiv H\pmod{I_p^2}$ since $\kappa g$ has order
two there. As $\nu_p(H)=1$, the initial forms agree.
Dihedral norm rigidity gives directly
\[
 \prod_{i=0}^2\rho^i L_l=\prod_{i=0}^2\rho^iH.
\]

Finally $d_{i,\sigma(i)}=\rho^{i+1}L_{\sigma(i)}/\rho^{i+2}H$.
For a fixed vertex $i$, the three even assignments send $i$
to the three different labels. Thus each label contributes
one full cyclic product to the numerator. Hence
\[
 \prod_{\sigma\ {\rm even}}\prod_i d_{i,\sigma(i)}
 =\frac{\prod_l\prod_i\rho^i L_l}{(\prod_i\rho^iH)^3}=1.
\]
 But \eqref{eq:tag-LR2} gives $\prod_i d_{i,\sigma(i)}
=-T'/T=B_-/B_+$ for each even assignment, because
$\varepsilon=-1$. Therefore $B_-^3=B_+^3$, contrary to
$\Delta=S_f^3(B_+^3+B_-^3)=0$. All nonzero minors and
nonvanishings used above specialize simultaneously on a
nonempty open set of the relevant parameter space.
\end{proof}

Corollary~\ref{cert} settles the case $|E|=3$.
For $|E|=1$ we obtain the following result in arbitrary degree.

\begin{theorem}\label{thm:m3-five-profiles}
Let $f\in J^3$ be multilinear of arbitrary degree on $M_3$.
Suppose a three-input chart with all other inputs diagonal has
nonzero trace, $c=0$ and one of the two pairs of return supports
in Proposition~\ref{thm:m3-slot-support}\textup{(i)}. Then at
some tuple the value of $f$ is nonzero of rank one and square
zero, and the differential of $f$ is onto $M_3$.
\end{theorem}
\begin{proof}
In the notation of Proposition~\ref{thm:m3-slot-support}\textup{(i)},
the first profile has $a=\{XYZ\}$ and $b=\{YZX\}$. The second
adds $XZY$ to $a$ and $ZYX$ to $b$.
In every degree, $f\in J^3$ implies
\[
 \#\{\text{nondiagonal inputs}\}<3\quad\Longrightarrow\quad f=0,
\]
since at least one commutator then has two diagonal arguments.
Thus the walk expansion still applies.
Write $F$ for the chart and use the notation of
Proposition~\ref{prop:zerotrace} with labels $X,Y,Z$. Work over
the field of passive parameters. A solution over its algebraic
closure suffices by the Nullstellensatz, since we can impose
nonvanishing of an entry of the value and of a full minor by
adjoining their inverses. Suppose there is no such solution.
We first determine what this forces on the diagonal coefficients
in \eqref{eq:row-R} and \eqref{eq:row-S} with the trace appended.

Set $C=D=0$ and, in label order $X,Y,Z$, take
\[
 A=\lambda(a_0,a,a'),\qquad B=(b_0,b,b'),\qquad
 U=(1,1,u),\qquad V=(1,1,v).
\]
The parameters are independent except that $a_0=b_0=0$ in the
second profile. In the forms $P(A),P'(B)$ below we omit the
factor $\lambda$ from $A$. The row value has two generically
nonzero entries $p=\lambda p_0$ and $q$. Solving $H_{10}=H_{20}=0$
for the variations gives $C_Z=cv C_Y,D_Z=du D_Y$. Here $c,d$
denote scalars local to this calculation. They vanish in the first
profile and are nonzero ratios of passive coefficients in the
second. On this kernel the last-return terms in $H_{12},H_{21}$
vanish, since they use $D_Z,C_Z$ in the first profile and
$B_X,A_X$ in the second. Hence
\[
 H_{12}=\lambda P(A)C_X,\quad H_{21}=P'(B)D_X,\qquad
 P(A)=P_1au+P_2a',\quad P'(B)=P'_1bv+P'_2b',
\]
where $P_1,P'_1$ are the first-return coefficients of $XYZ$
on $1012,2021$ and $P_2,P'_2$ those of $XZY$ (zero if absent).

Divide $Q_1,Q_2$ by $-q,-p$, respectively. The three remaining
coordinates are $(H_{11}-(p/q)H_{12},H_{22}-(q/p)H_{21},\tr H)$.
Write $[ijk]$ for the column of diagonal coefficients in
coordinates $(11,22,\tr)$ when the edges $C,B,V$ carry the labels
$i,j,k$, respectively. Define $[ijk]'$ similarly for $D,A,U$.
After dividing both $D$ columns by $\lambda$, the columns
for $C_Y,D_Y$ are
\[
 b'[YZX]+b_0v[YXZ]+cvb[ZYX],\qquad
 a'[YZX]'+a_0u[YXZ]'+dua[ZYX]'.
\]
The $C_X,D_X$ pair is
\[
 bv[XYZ]+b'[XZY]-\lambda^2\kappa e_1,\qquad
 au[XYZ]'+a'[XZY]'-\lambda^{-2}\kappa'e_2,
\]
where $\kappa=(p_0/q)P(A),\ \kappa'=(q/p_0)P'(B)$.

Each $Y$ column generically has nonzero trace, since its two
available terms use opposite cyclic classes. If the columns
were independent, both $X$ columns would have to lie in their
span for every $\lambda$ to avoid full rank. Comparing the
coefficients of $\lambda^2$ and $\lambda^{-2}$ would put
$e_1,e_2$ in this span, forcing it to be the plane of zero trace.
Thus all $2$ by $2$ minors of the $Y$ columns vanish.
In the first profile the two lists of weights are
$(b',b_0v)$ and $(a',a_0u)$. In the second they are
$(b',vb)$ and $(a',ua)$, with $c,d$ absorbed into the coefficients.
In either case the four pairwise products are distinct monomials.
Taking their coefficients in the exterior product of the two
columns shows that each vector from one list is proportional to
each nonzero vector from the other. Both lists contain a nonzero
vector, so all four vectors lie on one line.

In the first profile mark the edge labeled $Y$. In the second
mark the edge immediately following $X$. The four assignments in
the $Y$ pair are exactly those whose marked edge ends at $0$.
By relabeling
vertices, every diagonal coefficient vector is its trace
coefficient times a vector $s_j$ of sum one depending only on
the endpoint $j$ of the marked edge. Indeed, on each of these lines the trace functional is
nonzero, so its intersection with the trace-zero plane is zero.
Thus an assignment of zero trace has zero diagonal vector.
The two orientations give the same $s_j$ here because the two
lists were compared in a single exterior product.

Write $w_j=((s_j-s_0)_1,(s_j-s_0)_2)^{\mathsf T}$.
Denote the traces of $[XYZ],[XZY]$ by $\theta,\psi$ and their
primed counterparts by $\theta',\psi'$. Modulo the $Y$ line,
the two $X$ columns become
\[
 bv\theta w_2+b'\psi w_i-\lambda^2\kappa e_1,\qquad
 au\theta' w_1+a'\psi'w_j-\lambda^{-2}\kappa'e_2,
\]
where $(i,j)=(1,2)$ in the first profile and $(2,1)$ in the
second. Their determinant vanishes identically. Otherwise the
first two pivots, the line spanned by the $Y$ columns and the
two independent quotient columns would give the five directions
required by Lemma~\ref{lem:rho}.

Write $\phi,\chi$ for the constant parts of these columns. Expanding gives
\[
 0=\det(\phi,\chi)+P(A)P'(B)
       -\lambda^2\kappa\chi_2-\lambda^{-2}\kappa'\phi_1.
\]
The return $YZX$ contributes a nonzero multiple of $au$
to $p_0$ and of $bv$ to $q$. The only possible additional terms,
from $ZYX$, are multiples of $a'$ and $b'$, respectively.
Thus clearing denominators and setting $a'=b'=0$ keeps
$p_0q\ne0$ generically. We specialize the identity, so the $Y$ columns need
no longer span a line at the chosen point. Divide the
constant term of the determinant in $\lambda$ by $abuv$ to obtain
\[
    \theta\theta'\det(w_2,w_1)+P_1P'_1=0.
\]
Since $P_1P'_1\ne0$, both traces and $\det(w_2,w_1)$ are nonzero.
The coefficients of $\lambda^{\pm2}$ give $(w_2)_1=(w_1)_2=0$,
so $(w_1)_1(w_2)_2\ne0$. Permuting the vertices shows that
each row of the matrix with columns $s_j$ is constant off the diagonal. The
column sums are one, so $s_j=s+t e_j$ with common $s$ and
$t\ne0$. In the first profile the same powers for general
$a',b'$ force $\psi=\psi'=0$. In both profiles the constant
term reads
\[
 P(A)P'(B)=t^2(au\theta'+a'\psi')(bv\theta+b'\psi).
\]
Comparing the four coefficients of $(au,a')$ against $(bv,b')$
gives a rank-one matrix identity over the passive field,
\[
 \binom{P_1}{P_2}(P'_1,P'_2)
   =t^2\binom{\theta'}{\psi'}(\theta,\psi).
\]
Its upper left entry is nonzero. Put
$r_{12}=P_1/(t\theta')$ and $r_{21}=P'_1/(t\theta)$.
The first row and column give
\[
 r_{12}r_{21}=1,\qquad
 (P_1,P_2)=r_{12}t(\theta',\psi'),\qquad
 (P'_1,P'_2)=r_{21}t(\theta,\psi).
\]
This comparison includes $P_2=0$ or $P'_2=0$ without dividing
by a possibly vanishing coefficient. In particular both second
trace coefficients are nonzero in the second profile.

This proportionality lets us write the chart as a bilinear
map in $X$ and a new hollow matrix $W$. First replace the
output $F$ by $M=F-\diag(s)\tr F$. This linear change fixes
traceless matrices and is invertible since $1-\sum s_i=t\ne0$.
For distinct $a,b,c$ let $\theta_{abc},\psi_{abc}$ be the trace
coefficients of $Y_{ab}Z_{bc}X_{ca}$ and $Z_{ab}Y_{bc}X_{ca}$.
Define the off-diagonal entries of $W$ by
\[
 W_{ac}=t(\theta_{abc}Y_{ab}Z_{bc}+\psi_{abc}Z_{ab}Y_{bc}).
\]
The preceding proportionality and its vertex permutations give
the first-return terms $r_{bc}X_{ba} W_{ac}$ with
$r_{bc}r_{cb}=1$. For the last returns apply the same argument to
\[
 G(X,Y,Z)=F(X^{\mathsf T},Z^{\mathsf T},Y^{\mathsf T})^{\mathsf T}.
\]
The passive matrices are diagonal. Transposing and exchanging
inputs preserve the assumption that no such tuple exists. The
profile of $G$ is the same, with first and last returns interchanged.
On the triangle $abc$ we have
$\theta^G_{abc}=\theta_{cba}$ and $\psi^G_{abc}=\psi_{cba}$.
In the second profile the marked endpoint is the middle vertex
$b$ of the consecutive pair in either order. In the first profile
this holds for the order $Y,Z$. For $Z,Y$ the endpoint can change,
but $\psi_{abc}=0$ and the line argument gives zero for the whole
diagonal vector. Hence $s^G_j=s_j$ and $t^G=t$, so
\[
 W^G(Y,Z)=W(Z^{\mathsf T},Y^{\mathsf T})^{\mathsf T}.
\]
For example, $Y_{ab}Z_{bc}X_{ca}$ in $G$ reads
$Y_{cb}Z_{ba}X_{ac}$ in $F$ after the two substitutions.
To recover $F$, evaluate $G$ at
$(X^{\mathsf T},Z^{\mathsf T},Y^{\mathsf T})$ and transpose.
The first return in entry $cb$ gives the following term at $bc$,
\[
 r^G_{cb}(X^{\mathsf T})_{ca}
       W^G(Z^{\mathsf T},Y^{\mathsf T})_{ab}
 =r^G_{cb}W(Y,Z)_{ba}X_{ac}.
\]
Together the two return calculations give
\[
 M_{bb}=\sum_{a,c:\ |\{a,b,c\}|=3} X_{ca}W_{ac},
 \qquad M_{bc}=r_{bc}X_{ba}W_{ac}+s_{bc}W_{ba}X_{ac}
 \quad(a\notin\{b,c\}),
\]
where $s_{bc}=r^G_{cb}$ and hence $s_{bc}s_{cb}=1$.

We use the following observation twice. On $(K^\times)^3$ put
\[
 \phi(c_0,c_1,c_2)=(c_0c_1,c_1c_2,c_2c_0)=(a,b,c).
\]
Then
\[
 c_0^2=ac/b,\qquad c_1=a/c_0,\qquad c_2=c/c_0,\qquad
 \det d\phi=2c_0c_1c_2\ne0.
\]
Thus $\phi$ is surjective and its differential is invertible everywhere.

First we prescribe a hollow $W$ with all six off-diagonal
entries nonzero while keeping the differential surjective
onto the hollow matrices.
On each directed triangle choose generic pairs $(Y_i,Z_i)$ of
edge weights. The three entries obtained from
consecutive pairs are nonzero since $\theta_{abc}\ne0$.
Scaling the pairs by $c_i$ multiplies those entries by
$c_i c_{i+1}$. The two triangles use disjoint weights.

We may therefore treat $W$ as a free hollow matrix near any
such value. Working modulo three, write $x_i=X_{i,i+1}$,
$u_i=X_{i+1,i}$ and similarly $w_i,z_i$ for $W$. Put
\[
 r_i=r_{i,i-1},\qquad h_i=s_{i,i-1},\qquad a_i=(x_i,w_i).
\]
By reciprocity, the nine entries are
\[
\begin{aligned}
 Q_i=M_{i,i-1}&=r_i x_iw_{i+1}+h_i w_ix_{i+1},\\
 P_i=M_{i-1,i}&=z_i u_{i+1}/r_i+u_i z_{i+1}/h_i,\\
 D_i=M_{i-1,i-1}&=x_i z_i+w_i u_i.
\end{aligned}
\]
Choose $d_0,d_1,d_2\ne0$ with sum zero. We seek the rank-one
square-zero matrix $\mathbf 1d^{\mathsf T}$. For generic $a_i$,
\[
 w_i Q_i\ne0,\qquad
 L_i=r_i r_{i+1}x_iw_{i+2}-h_i h_{i+1}w_ix_{i+2}\ne0,
\]
since each binomial has distinct monomials. Scale the $a_i$ by
the torus map above to make $Q_i=d_{i-1}$. This preserves both
inequalities. Now put
\[
 u_i=h_i x_{i+1},\qquad z_i=r_i w_{i+1}.
\]
Then $D_i=Q_i$ and $P_i=Q_{i+1}$, as required, and $W$ has
no zero off-diagonal entry.

For the differential we solve for the increments in two stages.
The three scalings of the $a_i$ give arbitrary increments of
$Q_i$, by the same torus map as above. Now freeze the $a_i$.
In the equation for $d(r_i h_iP_i)$ subtract
$r_i h_i\,dD_{i+1}$. This removes all increments of
$(u_{i+1},z_{i+1})$. Therefore the six remaining equations
separate into three independent pairs, one per index. On
$(d(-u_i),dz_i)$ the pair is
\[
 \begin{pmatrix}
 -w_i&x_i\\
 -r_i z_{i+1}&h_i u_{i+1}
 \end{pmatrix}.
\]
Its determinant is $L_i\ne0$. Thus one solves successively
for the three $Q$ increments and then the other six increments;
there is no nine-by-nine expansion.
Our first use of the torus map lifts the variations of $W$ to
$Y,Z$. Since the output change fixes the traceless target, this
gives the required tuple, a contradiction.
\end{proof}

Together with Proposition~\ref{prop:zerotrace} and
Theorem~\ref{thm:three-regular}, this proves
Theorem~\ref{thm:m3-joint-support} by Corollary~\ref{cert}.

\subsection{Root rows with two nonempty supports}\label{tech:4}
Assume $c=0$.
Suppose first that $a,b$ are both nonempty and all three
letters are exceptional. We need only one nonzero cyclic trace
coefficient. As in \eqref{eq:row-R}, take the base point $C=D=0$ and write
$C,D$ again for variations. The value is $N=pE_{01}+qE_{02}$
with $p=L(A,U,V)$ and $q=L(B,V,U)$. For the full target $M_3$,
Lemma~\ref{lem:rho} adds a fifth coordinate to \eqref{eq:row-S},
\[
               \tr H=\Theta(C,B,V)+\Theta(D,A,U).
\]
Here $\Theta$ sums the three cyclic rotations on a given
labeled triangle. Its support consists of one or both cyclic
classes.

\paragraph{A sparse row test with two return supports.}
For the three-input chart with $c=0$ and nonzero trace, use
the notation \eqref{eq:row-R}, \eqref{eq:row-S} in Proposition~\ref{prop:zerotrace}. Let $x,y,z$ be
distinct active labels. If
\[
 xyz,\ yxz,\ yzx,\ xzy\in a,\qquad zxy,\ zyx\in b,
 \tag{SR}\label{eq:tag-SR}
\]
there is a full quotient differential without testing any band.
Indeed take $U=e_x,V=e_y,A=B=e_z$ and $C=D=0$. The two
nonzero row values $p,q$ follow from the last-return words.
The opposite-row coordinates eliminate $C_z,D_z$ by the first
two words. On the remaining space the directions $C_y,D_x$
have zero diagonal response, and supply $H_{12},H_{21}$
independently by the next two words. Finally the trace on
$C_x,D_y$ tests the two opposite triangle classes: exchanging
vertices $1,2$ identifies their orientations while exchanging
labels $x,y$ reverses parity. At least one of the two trace
coefficients is nonzero in the passive field. This supplies
the fifth quotient coordinate. Consequently the original
evaluation has surjective differential at a nonzero rank-one
square-zero row after conjugation. This includes full
first- and last-return supports.

\begin{theorem}[Root rows with several returns]\label{thm:many-root}
Assume $c=0$, nonzero chart trace, three exceptional letters
and both return supports nonempty. Suppose, after possible
reversal, that the first-return words involve at least two
distinct initial and two distinct final letters and do not
consist of a reversal pair. Then a root row or its transpose
gives five independent orbit-quotient directions. In particular
the original differential is onto at a nonzero square-zero
value of rank one.
\end{theorem}
\begin{proof}
Use \eqref{eq:row-R}, \eqref{eq:row-S} over the passive field, with independent $A,B,U,V$.
Put $\lambda_D=P(V,U,-)$, $K_D=\ker\lambda_D$ and define
$\lambda_C,K_C$ by vertex exchange. Write
\[
 r_C=P(-,A,U)|_{K_C},\quad h_C=L(V,-,A)|_{K_C},\qquad
 t_D=T(-,A,U),\quad u_D=\Theta(-,A,U).
\]
Exchanging the vertices and their passive data gives
$r_D,h_D,t_C,u_C$. We use the same notation for the restrictions
of $u_C,u_D$ to $K_C,K_D$. The forms $t_D,t_C$ start at vertices
$2,1$, respectively. By Proposition~\ref{prop:zerotrace} we have
$r_C,r_D\ne0$. A rank-one matrix with zero diagonal has disjoint
row and column supports. Thus $V\mapsto\lambda_D$ has rank at
least two. So does $A\mapsto u_D$, since the trace support
contains a cyclic class. Hence $u_D|_{K_D}\ne0$ generically.

\emph{The common plane.}
At $B=0$ the last three quotient forms on $K_C\oplus K_D$
are $pr_C,-pt_D,u_D$. Failure forces
$\lambda_D\wedge t_D\wedge u_D=0$ identically.
If $t_D,u_D$ are generically independent, varying $V$ shows
that the image of $V\mapsto\lambda_D$ is their plane for
every generic $A$. Thus the images of $\lambda_D,u_D$ coincide
and contain all $t_D$. The same conclusion holds if $t_D,u_D$
are dependent and $A\mapsto u_D|_{K_D}$ has rank one.
Indeed dependence gives $t_D=k u_D$ with $k$ in the passive
field, by linearity and rank at least two (compare two inputs
and their sum, then compare the individual word coefficients).
Projection to $K_D^*$ drops rank only if the plane of $u_D$
contains $\lambda_D$ for every $V$.

A normal to this plane is $D_*=(d_i U_i)_i$ with all $d_i$
nonzero in the passive field. Indeed the three equations
$u_D(D_*)=0$ for the coefficients of $A_j$ become
$\Theta_{ijk}d_i+\Theta_{kji}d_k=0$ for distinct $i,j,k$.
One cyclic class alone gives an invertible matrix, so both
occur. Now $\lambda_D(D_*)=0$ forces both words at each
occurring initial letter to be present. Exchange vertices
to get $C_*=(c_iV_i)_i$. These directions kill the trace
and their respective starting entries. On $C_*,D_*$ the
last two rows of \eqref{eq:row-S} have matrix
\[
 \begin{pmatrix}
 pR_C&pH_D-qS_D\\ qH_C-pS_C&qR_D
 \end{pmatrix},
\]
where $R,H$ evaluate $r,h$ and $S_C=T(V,C_*,B)$,
$S_D=T(U,D_*,A)$. Independently scale $A,B$. If the determinant
vanishes, the extreme bidegrees give $H_DS_C=H_CS_D=0$.
Vertex exchange then gives either both $H$'s or both $S$'s
zero. The middle bidegree would give $R_CR_D=H_CH_D$ or
$R_CR_D=S_CS_D$. Neither is possible. As a linear form in
$A$, $R_C$ has coefficients that are sums of distinct
$V_iU_k$ for words $ijk$. At least two initial letters each
give both orders. With $U$ fixed the matrix from $V$ to the
coefficient vector of $R_C$ has zero diagonal, two or more
nonzero columns and all three rows nonzero. With $V$ fixed
the analogous matrix in $U$ has all rows and columns nonzero.
Each displayed support survives because the third index is
unique. Both matrices have rank at least two by disjointness
of supports in rank one. Hence the line of $R_C$ varies with
each variable separately. Yet $H_C$ is
independent of $U$ and $S_D$ independent of $V$, while the
other factors are independent of $A$. This proves invertibility.
The nonzero trace on the full pivot kernels gives direction five.

\emph{Proportional tables outside the common plane.}
It remains that $t_D=k u_D$ and $A\mapsto u_D|_{K_D}$ has
rank two. By vertex transport and rotation, each diagonal
entry from either triangle is a passive scalar times its trace.
Modulo the trace row, divide $Q_1,Q_2$ by $p,q$ respectively.
Their restrictions to the two planes have the form
\[
 (r_C, h_D+\delta' (q/p)u_D),\qquad
 (h_C+\delta (p/q)u_C,r_D)
\]
with passive scalars exchanged under vertex exchange.
Indeed if $T(U,D,A)=k_{1D}u_D$ and $T(V,C,B)=k_{2C}u_C$,
then $\delta=k-k_{2C}$ and $\delta'=k_C-k_{1D}$,
where $t_C=k_Cu_C$.
Replace $B$ by $sB$. The $C$ blocks stay fixed and the $D$
blocks acquire a factor $s$, while trace becomes $(su_C,u_D)$.
For a basis $c_1,c_2$ of $K_C$ and $d\in K_D$ with
$u_D(d)\ne0$, the constant term of this scaled minor is
\[
 u_D(d)\,[r_C\wedge(h_C+\delta(p/q)u_C)](c_1,c_2).
\]
This is a coefficient after row reduction over the rational
function field. The extraction takes place after cancellation of $s$, so no denominator is evaluated at $B=0$.
Thus failure of rank three forces
\[
 r_C\wedge(h_C+\delta(p/q)u_C)=0.                         \tag{RR}\label{eq:RR}
\]
If $A\mapsto r_C$ has rank two, subtract \eqref{eq:RR} for two choices
of $B$. Since $B\mapsto u_C|_{K_C}$ has rank two by vertex exchange,
the ratio $u_C/q$ cannot be constant. If $\delta\ne0$, subtracting and cancelling the common factor
$\delta p$ puts a fixed nonzero difference on the line of $r_C$
for every generic $A$. This contradicts rank two.
Thus $\delta=0$ and linearity gives $h_C=k_0r_C$ with $k_0$ independent of
$A$. A nonzero such constant is excluded by the fixed-line
argument following (R$_0$) in Proposition~\ref{prop:zerotrace}, which uses only the return
forms. If $h_C=0$, also $h_D=0$ and the trace is independent
since $u_D$ varies with $A$ whereas $r_D$ does not.

\emph{Rank one after restriction.}
Let $F_0$ be the field of rational functions in the passive entries. Suppose $A\mapsto r_C$ has
rank one. Over $F_0(U)$ consider
\[
 D_U:A\longmapsto P(-,A,U).
\]
This matrix has zero diagonal. Its initial and middle supports
each have size at least two, since a single middle letter
would give a reversal pair. Hence its rank is at least two.
Restriction to $K_C$ kills precisely the line of $\lambda_C$
in the ambient dual. Thus $\rank D_U=2$ and
$\lambda_C\in\im D_U$ over $F_0(U,V)$. Choose a generator
$C_0\in F_0(U)^3$ of the annihilator of $\im D_U$. Then
\[
 P(C_0,A,U)=0,\qquad P(U,V,C_0)=0
\]
identically in $A,V$, with the respective walk coefficients.

All coordinates of $C_0$ are nonzero. A single supported letter
would be absent at both ends, leaving a reversal pair.
Suppose just $i,j$ occur, with third letter $k$. In the first
identity the coefficients of $A_i,A_j$ exclude $jik,ijk$.
The rows $i,j$ therefore use only middle $k$, and comparison
at $A_k$ forces both rows to occur or neither. At least one
occurs by the initial support hypothesis. Rank two now requires
a word starting with $k$. In the second identity its middle
letter singles it out among terms ending in $i,j$, a contradiction.
With full support, comparison at each $A_j$ pairs $ijk$ with
$kji$. At least two such reversal pairs occur.

Evaluate \eqref{eq:RR} on the kernel vector $C_0$ of the
nonzero functional $r_C$ on $K_C$. Clearing denominators gives
\[
 q(B,V) h_C(C_0)+\delta p(A,V)u_C(C_0)=0.                 \tag{RK}\label{eq:rank-one-kernel}
\]
Here $U$ is fixed and $C_0$ is independent of $A,B,V$.
The first factor $h_C(C_0)=L(V,C_0,A)$ is nonzero as a
polynomial in $V,A$. Indeed $[V_iA_k]L(V,C_0,A)$ is the
single walk coefficient $L_{ijk}(C_0)_j$ for the remaining
letter $j$, and $b$ is nonempty. Since $q\ne0$, this already
rules out $\delta=0$.

For $\delta\ne0$ put $Q(V)=q(-,V)$ and
$J(V)=\Theta(C_0,-,V)$ in the dual of the $B$-space.
These maps are linear over $F_0(U)$. Taking the exterior
product of \eqref{eq:rank-one-kernel} with $J(V)$ gives $Q(V)\wedge J(V)=0$
identically, by cancellation in the polynomial ring.
Indeed $[B_iV_j]J(V)(B)=\Theta_{kij}(C_0)_k$ for $i\ne j$.
The matrix of $J$ has zero diagonal. Cyclically relabeling vertices
preserves nonvanishing of the trace coefficient, so the support
contains a cyclic permutation since every $(C_0)_k\ne0$.
It has rank at least two,
since a rank-one matrix with all rows and columns nonzero
cannot have a zero diagonal.
Choose $V_1,V_2$ with independent images under $J$. Applying
the dependence to $V_1+V_2$ equates their multipliers.
Comparison with either $V_i$ gives the same multiplier for
every vector outside $\ker J$. For $V\in\ker J$, comparison
at $V+V_i$ puts $Q(V)$ in both independent lines. Hence
\[
 Q=c_*J,\qquad c_*\in F_0(U)^\times,\qquad
 L_{ijk}U_k=c_*\,\Theta_{kij}(C_0)_k
 \quad (i,j,k\ \text{distinct}).
\]
In this formula $L_{ijk}$ refers to the walk of $q=L(B,V,U)$.
No two terms contribute to the same $B_iV_j$. Thus $b$ is a
single cyclic class or all six words.

Reverse the chart, which transposes the target and preserves
differential rank. In the first case the new first-return table
is a cyclic class. Both $V\mapsto\lambda_D$ and the new $D_U$
are invertible weighted permutations. The common plane is
impossible, and restriction of $D_U$ has rank two. The rank-two
argument above therefore applies without any appeal to the
present case. In the second case choose two reversal pairs in
$a$ with middle letters $x,y$ and let $z$ be the third letter.
The original words $yxz,xyz$ both occur. This choice is possible even if all
three pairs occur, since only two pairs are used.
After reversal the first support is full and the last contains $zxy,zyx$.
This is exactly \eqref{eq:tag-SR}, giving the five directions.
\end{proof}
\begin{theorem}[Two nonempty return supports]\label{cor:unified-two-return}
Let $c=0$, $a,b\ne\varnothing$, $|E|=3$ and $\tr F\not\equiv0$.
There is an original tuple with nonzero rank-one square-zero
value $N$ and differential onto $M_3$. Equivalently, the
differential supplies all five directions modulo $[M_3,N]$.
\end{theorem}
\begin{proof}
If either support contains at least three words, at least two
letters occur at each end. Apply Theorem~\ref{thm:many-root},
reversing the words if necessary. Its proof depends only on
\eqref{eq:row-R}, \eqref{eq:row-S}, Proposition~\ref{prop:zerotrace}
and \eqref{eq:tag-SR}.

Otherwise the three exceptional letters share at most four
occurrences, counted at the first position in $a$ and the last
in $b$. Two letters $Y,Z$ occur exactly once each. Freeze
$Y$ on the positive band and $Z$ on the negative band with
independent generic entries. By Proposition~\ref{thm:m3-slot-support} the remaining hollow
slot $X$ gives two weighted permutations. No diagonal entry
occurs, since a triangle uses three edges of the same sign.
Thus $B:X\mapsto F(X,Y,Z)$ is an isomorphism onto the hollow
space.

Choose a positively oriented labeled triangle of nonzero trace
coefficient, permuting vertices and passive data if necessary.
Let $e_X,e_Y,e_Z$ denote its matrix units in the indicated
slots. Then
\[
 \tr F(e_X,Y,e_Z)=Y_{e_Y}\Theta_\sigma\ne0,
\]
where $Y_{e_Y}$ denotes the entry on the remaining edge.
Indeed the two prescribed edges force the third, and the
three walks starting at different vertices give exactly the
cyclic trace sum. Hence the variation $Z\mapsto Z+t e_Z$
induces a nonzero trace functional on the hollow output via
$B^{-1}$. The joint differential test following Theorem~\ref{thm:original-slot-rank-six}
now applies. Explicitly take $N=pE_{ij}+qE_{ik}$ with $pq\ne0$
and nonzero trace response, then set $X=B^{-1}N$.
The six hollow directions, two traceless diagonal directions
from conjugation and the trace response give rank nine.
All conditions are simultaneous nonvanishings on the same
parameter space. This sparse argument also works when only
one return support is present and two letters occur exactly once.
\end{proof}

\subsection{Collision orders and cyclic recurrences}\label{tech:13}\label{sec:multireturn-v12}

We retain the hypothesis $c=0$ when testing the two three-row
bands on $M_3$, but the cut-symbol calculations below do not
require it. They apply to individual ordered words, before
summing repeated-edge coefficients.

\begin{proposition}[Simultaneous return symbols]\label{prop:collision-multiple}
Write $m=z_0$, $u=z_1-z_0$, $v=z_2-z_1$, $w=z_3-z_2$ in the
original cut symbol of a septic in $J^3$. Let $p=z_1-z_0$,
$q=z_2-z_1$, $r=p+q$ for data on three vertices and suppress
the active word subscript. Put
\[
 P=C(m,p,-p,r),\quad L=C(m,p,q,-q),\quad
 A=C(m,p,q,-r),\quad \widetilde P=C(m,p,-p,-r)
\]
in difference coordinates. Then
\begin{equation}\label{eq:multi-collision}
 \begin{gathered}
 P\in I_p^2\cap I_r,\qquad L\in I_q^2\cap I_p,\qquad
 A\in I_p\cap I_q\cap I_r,\\
 A-L\in I_p^2,\qquad A-\widetilde P\in I_r^2.
 \end{gathered}
\end{equation}
The double-return coefficient for an individual word is
$J_\alpha=C_\alpha(m,p,-p,p)$; thus
$P|_{q=0}=J_\alpha$ and $L|_{r=0}=J_\alpha$.
The condition $c=0$ means $J_\alpha+J_{\alpha^{\rm rev}}=0$,
not necessarily $J_\alpha=0$.

Moreover the simultaneous restrictions $(P,L,A)$ of a
four-passive-slot cut symbol satisfying the adjacent
collision conditions have the following complete description
on the passive Specht factors. Here $p,q,r$ denote formal
vectors in a two-dimensional difference space, juxtaposition
denotes symmetric product, and $\Delta=p\wedge q$.
\[
\begin{array}{c|lll}
 &P&L&A\\\hline
 {[4]}&-p^2r((a-b)p+cr)&-pq^2(ap+(b-c)q)&
        -pqr((a-c)p+(b-c)q)\\
 {[31]}&\Delta p(P_0p+P_1q)&\Delta q(L_0p+L_1q)&
        \Delta(A_0p^2+A_1pq+A_2q^2)\\
 {[22]}&h_P\Delta^2&h_L\Delta^2&h_A\Delta^2
\end{array}
\]
In the $[31]$ row the only constraints are
\[
 A_2=L_1,\qquad A_1-A_0=L_1+P_0-P_1.
 \tag{SC}
\]
The other two rows have independent displayed parameters.
The shapes with more than two rows have zero restriction.
The image of the difference-degree-four space therefore has
dimension $3+5\cdot3+3\cdot2=24$ for each active word.
For a scalar slot $m_l$ times the difference-degree-three part,
the corresponding image is
\[
 \begin{array}{c|lll}
 {[3]}&-\gamma p^2r&-\gamma pq^2&-\gamma pqr\\
 {[21]}&d\Delta p&e\Delta q&\Delta((e-d)p+eq)
 \end{array}
\]
with independent parameters $\gamma,d,e$ on their respective
Schur factors; $[111]$ is killed. This contributes five
dimensions for each scalar slot. These descriptions concern
a single ordered cut symbol; they do not assert that symbols
of different active words can be prescribed independently.
\end{proposition}
\begin{proof}
Each commutator requires an active letter. Thus the symbol
vanishes when any one of $u,v,w$ is zero. In the independent
coordinates $(m,u,v,w)$ every monomial therefore contains all
three differences. Multilinearity in the four passive slots
leaves difference degree four or three. In degree three a single
slot contributes the scalar coordinate. Substituting the four triples of
differences in the statement gives \eqref{eq:multi-collision}:
for the last two congruences change $w$ by $p$ while retaining
a factor from $u$, or change $v$ by $r$ while retaining a
factor from $w=-r$, respectively. At the double return, the
two outer edges coincide, and the two orders of their labels
must be added.

For difference degree four the allowed path weights are the
three permutations of $(2,1,1)$ in the path space
$\langle u,v,w\rangle$. Under permutation of the passive
slots their multiplicities are $3,6,3,3$ for $[4],[31],[22],[211]$,
respectively: for each weight this is the module induced
from the trivial representation of the transposition
permuting the repeated pair. The target has path dimension
two, so the last shape is killed. Functoriality of the
Schur decomposition allows the following computations on
the Schur factors, independently of their Specht copies.

The symmetric factor has basis $uvw\{u,v,w\}$, giving the
first row by substitution. For $[31]$ use symmetric
degree two times an exterior pair, modulo the $[211]$
factor. Put $U=v\wedge w$, $V=w\wedge u$, $W=u\wedge v$.
On the three restrictions these exterior pairs become,
after division by $\Delta$,
\[
 (U,V,W)=(-1,-1,0),\quad (0,1,1),\quad (1,1,1)
\]
respectively. In the two-dimensional target $Uu+Vv+Ww=0$.
Use the six products
$Wuw$, $Vuv$, $Wvw$, $Uuv$, $Vvw$, and $Uuw$, with coefficients $x_1,\ldots,x_6$.
Their restrictions have
\[
 \begin{aligned}
 P_1&=x_5-x_6,& P_0&=x_2+x_4+P_1,\\
 L_0&=-x_1+x_2,& L_1&=-x_3-x_5,\\
 A_0&=-x_1-x_6,& A_2&=L_1.
 \end{aligned}
\]
\[
 A_1=A_0+L_1+P_0-P_1.
\]
Conversely \eqref{eq:multi-collision} gives (SC) for every
$[31]$ component: in the adapted collision weight grading
$\Delta$ contributes one to the collision order.
The six products realize all five free coordinates:
take $x_5=0$, $x_6=-P_1$, $x_3=-L_1$,
$x_1=P_1-A_0$, $x_2=L_0+x_1$, and
$x_4=P_0-P_1-x_2$. This gives the exact image, without
a rank certificate. In the $[22]$ factor use $UV,VW,WU$:
the first return reads the first product, the last reads the
second, and the triangle reads their sum with the third.
Hence these restrictions are independent.

For difference degree three, the symmetric generator is $uvw$.
In the $[21]$ factor use $Ww,Vv$ with coefficients $x,y$;
then $d=y$, $e=y-x$ and the displayed formula follows.
The exterior cube is zero on the two-dimensional quotient.
The scalar coordinate is $m_l=z_{0,l}$, common to the three
restrictions with the same starting vertex, so scalar slots
separate. This proves all the assertions, also for a
nonproper septic.
\end{proof}

\begin{lemma}[Factorization of a deficient full band]\label{lem:band-factor-multi}
Let a nonempty three-row band have
\[
 (T(t)w)_i=t_{i-1}(A_iw_i+E_iw_{i-1})
           +t_{i+1}(B_iw_i+D_iw_{i+1}).
\]
Each coefficient family is either entirely present or entirely
absent; $t_i$ are independent weights. A deficient band has
generic rank two. If all four families occur, deficiency is
equivalent to
\[
 A_{i+1}B_i=D_iE_{i+1}\quad(i\bmod3),\qquad
 \left(\prod_i A_i+\prod_i E_i\right)
 \left(\prod_i A_i+\prod_i D_i\right)=0.
 \tag{BF}
\]
Under the first three relations one has the exact factorization
\[
 T(t)=S(t)R,\quad
 (Rw)_i=A_iw_i+E_iw_{i-1},\quad
 (S(t)h)_i=t_{i-1}h_i+
          (D_i/A_{i+1})t_{i+1}h_{i+1}.
\]
A deficient full band's generic kernel is either the fixed line
$\ker R$ or varies densely in the projective plane. For two
families, the only deficient possibilities are two different
cyclic shifts (counting a diagonal as a shift); the kernel
is a full-support line. It is constant for $(A,E),(B,D)$,
and every ratio of two of its coordinates varies for
$(A,D),(E,B),(E,D)$.

If a two-term cycle norm equality, or one of the two norm
equalities in (BF), holds for actual cut coefficients of a
septic, the participating coefficients have the same partition
of passive-slot labels into irreducible factors. Each factor
of one coefficient must be a cyclic translate, up to a scalar,
of the factor of the other on the same subset. In particular
their factorwise collision-order triples must be cyclically
equivalent.
\end{lemma}
\begin{proof}
In \eqref{eq:tri-band} the two coefficients of repeated weights
at $i$ form the pair
\[
 (B_{i+2},A_{i+2})(A_{i+1}B_i-D_iE_{i+1}).
\]
Their vanishing gives the stated factorization. Taking determinants
of the two cyclic factors gives \textup{(BF)}. A singular
$S(t)$ has full-support kernel, with ratios
$h_{i+1}/h_i=-(A_{i+1}/D_i)t_{i-1}/t_{i+1}$.
As the weights vary this line sweeps the full-support
projective torus. If $R$ is invertible, applying $R^{-1}$
preserves density. If $R$ is singular, its image is a fixed
plane, which avoids the kernel of $S(t)$ generically, so
$T(t)$ has rank two and kernel $\ker R$. The same applies
when only $R$ is singular.

For one family the band is invertible. With two diagonal
families it is also invertible. The remaining two-family
claims follow by solving the two-term cycle. With three
families, either the two diagonal terms give a unique
repeated-weight monomial in the product of the diagonal
entries, or the two shifts and the single diagonal give
one in a transposition term. Thus a three-family band is
invertible (this is also immediate from \eqref{eq:tri-band}).
The specific repeated-weight monomials are, up to cyclic
relabeling, $A_0A_1B_2t_0^2t_2$ when both diagonal families
occur and $-D_0E_1A_2t_0t_1^2$ or
$-D_0E_1B_2t_0^2t_1$ otherwise.

For the last assertion put $\mathcal N(g)=g\rho g\rho^2g$.
Each cut coefficient is multihomogeneous of degree one in
each passive slot. Its irreducibles thus occupy disjoint,
nonempty passive subsets. Cyclic vertex permutation preserves
each subset. In $\mathcal N(g)=\pm\mathcal N(h)$ unique
factorization matches the subsets and the cyclic orbits of
the factors, even when a factor is a cyclic eigenpolynomial.
This argument also applies to nonproper symbols, and
cyclic transport permutes the three collision ideals.
\end{proof}

For use in Section~\ref{tech:15}, let $w,q$ be right and left kernel
vectors of the band in Lemma~\ref{lem:band-factor-multi}.
Solving the two-term recurrences gives the following table
for a singular band in its own indexing; all constants
$\lambda_i,\kappa_i$ are nonzero and independent of $t$.
\[
\begin{array}{c|cc}
\text{families}&w_i&q_i\\\hline
 A,E&\kappa_i&\lambda_i/t_{i-1}\\
 B,D&\kappa_i&\lambda_i/t_{i+1}\\
 A,D&\kappa_i t_{i+1}&\lambda_i t_i\\
 E,B&\kappa_i t_{i-1}&\lambda_i t_i\\
 E,D&\kappa_i/t_i&\lambda_i
\end{array}                                                   \tag{K}
\]
For instance the left equation for $(A,D)$ is
$q_i A_i t_{i-1}+q_{i-1}D_{i-1}t_i=0$; the other rows follow
in the same way.

\subsection{Multiple collisions, dihedral norms and a row test}\label{tech:14}\label{sec:multiple-height-v16}

We first bound simultaneous vanishing orders in passive variables.

\begin{lemma}[Collision forest and saturation]\label{lem:collision-forest}
Let $F$ be a nonzero polynomial of total degree $d$ in vertex
vectors $z_i$. Write $I_{ij}=(z_i-z_j)$ and
$\nu_{ij}(F)=\max\{a:F\in I_{ij}^a\}$.
For every forest $T$ of vertex pairs,
\[
 \sum_{ij\in T}\nu_{ij}(F)\le d.
 \tag{CF}
\]
If equality holds, $F$ is multihomogeneous in the independent tree
differences, of degrees $\nu_{ij}(F)$, and independent of the
remaining root and vertex coordinates.
For a chord $e$ joining two vertices of the same tree, with path
$P_e\subseteq T$, one has in the equality case
$\nu_e(F)\le\min_{a\in P_e}\nu_a(F)$.
If $\nu_e(F)=\nu_a(F)$ for some $a\in P_e$, $F$ is invariant under
adding an arbitrary scalar multiple of any other path difference
to the $a$-difference.
\end{lemma}
\begin{proof}
Root each tree. Its edge differences $x_a$, together with the
root and unused coordinates, form independent coordinates.
Every monomial has $x_a$-degree at least $\nu_a(F)$, which proves
\textup{(CF)} and the equality case. A chord is a signed sum of
path differences. To change coordinates,
replace $x_a$ by that chord minus the other signed differences,
with the appropriate sign. The chord-degree is at most $\nu_a(F)$.
If equality holds, only the top homogeneous degree survives,
so translation of $x_a$ by the signed sum of the other path
variables preserves $F$. Rescaling those variables independently
using multihomogeneity gives independent translation coefficients.
\end{proof}

An individual septic cut symbol in $J^3$ whose first-return,
last-return and triangle restrictions are all zero belongs to
the six four-vertex collision ideals: three are adjacent and
three are restriction kernels. This is individual vanishing,
not cancellation of the two double-return words.

\begin{corollary}[Four-vertex double-order kernel]\label{cor:four-vertex-collision}
A nonzero polynomial $F$ of degree at most four in four vertex
vectors that vanishes at all six collisions has no two distinct
collision orders greater than one.
If $\deg F\le3$, $F$ is an alternating trilinear function of the
three differences from one vertex.
If a collision has order at least two, choose this difference
as $u$ and the other two differences from the same endpoint as
$v,w$. Then
\[
 F(u,v,w)=B(u;u,v,w),
 \tag{CK}
\]
where $B$ is linear in its first argument and alternating trilinear
in its last three. The double order equals two.
These assertions apply to the simultaneous-return kernel of an
individual septic cut symbol, including nonproper septics.
\end{corollary}
\begin{proof}
Two distinct edges extend to a spanning tree. If both orders were
at least two, \textup{(CF)} would give $4\ge\deg F\ge2+2+1$.
For $\deg F\le3$, saturation on a star gives trilinearity and the
three remaining collisions give alternation. With one double
order, saturation gives multidegree $(2,1,1)$ in the star
differences, independently of the root. Polarize by writing
$F(u,v,w)=T(u,u;v,w)$, where $T$ is symmetric in its first two
variables and alternating in the last two (use $v=w$).
The collision $v=u$ says $T(u,u;u,w)=0$. Polarizing it shows
$2T(u,v;u,w)=-T(u,u;v,w)$. Thus the alternating tensor
\[
 B(a;b,c,d)=\tfrac12\big(T(a,b;c,d)+
                         T(a,c;d,b)+T(a,d;b,c)\big)
\]
satisfies (CK). Conversely every expression (CK) vanishes on
all six collisions and has order at least two at $u=0$.
\end{proof}

For a vertex partition $\mathcal P$ use the ideal generated by
intrablock differences (a spanning tree in each block suffices).

\begin{lemma}[Dihedral norm rigidity]\label{lem:dihedral-norm}
Let $R$ be the polynomial ring in passive vertex data, multigraded
by the passive slots, over a field of characteristic zero.
Let $\rho,\kappa$ permute vertices, with $\rho$ of order $m$,
$\kappa^2=1$ and $\kappa\rho\kappa=\rho^{-1}$.
Put $\sigma=\rho^a$, $s=\sigma\kappa$ and
$\mathcal N_\rho(g)=\prod_{j=0}^{m-1}\rho^j g$.
Let $H,L$ be nonzero, of the same multidegree, at most one in
each passive slot. Suppose
\[
 \kappa H=\chi H,\quad \chi\in\{1,-1\},\qquad
 L(sL)=\lambda H(\sigma H),\quad\lambda\ne0.
 \tag{DN}
\]
Write $I_s,I_\kappa$ for the ideals of the \emph{full} fixed
loci of the indicated reflections. Assume that $H,L$ have the
same initial form in $\operatorname{gr}_{I_s}R$.
If $m$ is odd, assume also
$\nu_{\rho^j I_s}(L)=\nu_{\rho^j I_s}(H)$ for all $j$.
Then
\[
 \lambda=\chi,\qquad \mathcal N_\rho(L)=\mathcal N_\rho(H).
 \tag{NR}
\]
In the odd-order case the same conclusion holds under the
weaker condition that the factors selected in the proof have
equal orders at $I_s$ and $I_\kappa$.
\end{lemma}
\begin{proof}
Since $H$ is multiaffine, its irreducible factors involve disjoint
sets of passive slots. The vertex action preserves each set.
Hence each factor of $H$ is a $\kappa$-eigenvector. For each
set of slots, unique factorization in \textup{(DN)} forces $L$
to take one factor from $H$ or $\sigma H$. Thus for some product
$G$ of factors of $H$ and some nonzero scalar $c$,
\[
 L=cH\frac{\sigma G}{G},\quad
 \kappa G=\eta G,\quad
 sG=\eta\sigma G,\quad s\sigma G=\eta G,
 \quad c^2\chi=\lambda.
\]
On the graded piece of degree $b$ of the fixed-locus ideal of an
involution, the involution acts by $(-1)^b$: split the coordinates
into fixed and anti-invariant vectors. Thus
$\eta=(-1)^{\nu_{I_\kappa}(G)}$ and
\[
 \operatorname{in}_{I_s}(\sigma G)=
 (-1)^{\nu_{I_s}(G)+\nu_{I_\kappa}(G)}
 \operatorname{in}_{I_s}(G).
\]
Multiplicativity of initial forms holds in these polynomial
graded rings. The initial equality of $H,L$ and the factor
identity above give $c=\pm1$ and hence $\lambda=\chi$.
For odd $m$, the orders of $G$ on the orbit of $I_s$ are
invariant under the shift by $\sigma$: this follows from the
equality of orders for $H,L$ and the factor identity. More explicitly this
gives equality at $I_s$ and $I_\kappa$: since $m$ is odd there
is an integer $b$ with $2b\equiv a\pmod m$ and $b$ can be
chosen as a multiple of $a$ (take the inverse of two modulo
$m$). Then $s=\rho^b\kappa\rho^{-b}$ and the shift by
$\rho^b$ is a power of $\sigma$. The initial sign is therefore
positive and $c=1$. The explicitly weaker condition gives
the same sign directly. For even $m$ we only need $c^m=1$.
Taking norms proves (NR).
\end{proof}

Theorem~\ref{thm:three-regular} uses $m=3$, $s=\rho\kappa$ fixing $p=0$.
With several transpositions one must use the simultaneous
collision ideal, not merely one pair ideal on whose quotient
the reflection need not act trivially.

\subsection{Transverse lifting from the zero fiber}\label{tech:15}
\label{sec:zero-fiber-lift}

We replace mixed-second-order tests by a first-order
zero-fiber condition and, when necessary, change the slice.

\begin{lemma}[Zero-fiber transversality]\label{lem:zero-fiber-lift}
Let $F:M_n^d\to M_n$ be a conjugation-equivariant polynomial map
over an algebraically closed field $K$ of characteristic zero.
Put $W=\im dF_A$ at a point $A$ with $F(A)=0$. If there exists
a nonzero rank-one square-zero $N\in W$ such that
\[
 W+[M_n,N]=M_n,
 \tag{ZF}
\]
then $F$ has a nonzero rank-one square-zero value at a point
where its differential is surjective.
\end{lemma}
\begin{proof}
Choose $L:K^{\dim W}\to M_n^d$ such that $dF_A L$ is an
isomorphism onto $W$, and take $dF_A Lx_0=N$. Put
\[
 N(Y)=(I+Y)N(I+Y)^{-1},\qquad
 G(t,x,Y)=t^{-1}F(A+tLx)-N(Y).
\]
Since $F(A)=0$, $G$ is regular at $(0,x_0,0)$ and
\[
 G(0,x_0,0)=0,\qquad
 d_{x,Y}G(0,x_0,0)(u,H)=dF_A Lu-[H,N].
\]
By \textup{(ZF)} this differential is onto. Fixing the nonpivot
coordinates, the formal implicit function theorem gives $x(t),Y(t)$
with constant terms $x_0,0$ and $G(t,x(t),Y(t))=0$.
Put $A_t=A+tLx(t)$ and $N_t=N(Y(t))$. Over $K((t))$ we have
\[
 F(A_t)=tN_t,\qquad
 \im dF_{A_t}\supseteq\im(dF_{A_t}L)+[M_n,N_t]=M_n.
\]
The inclusion follows from equivariance and $t\ne0$. The equality
follows from a maximal minor nonzero at $t=0$. The rank conditions
and the equation $F(A_t)^2=0$ descend to $K$ by the Nullstellensatz.
\end{proof}

Use indices modulo three and write
$\mathcal H_+=\Span\{E_{i,i+1}\}$,
$\mathcal H_-=\Span\{E_{i+1,i}\}$.
Assume two exceptional letters $Y,Z$, globally saturated nonzero
return tables, zero individual double returns, and two deficient
two-term opposite bands with distinct shifts (the cyclic balance
condition). In the notation of Section~\ref{tech:13}, freeze $Y$ positive
and $Z$ negative and
let the moving nonexceptional slot $X$ be the sum of
nonzero right-kernel vectors of both opposite bands.
Both return outputs vanish; there are no triangles at
this tuple because the two frozen signs differ.
Let $a_i,b_i$ be the physical left-kernel coordinates of
the two rank-two return bands. All six are nonzero by
the two-term cyclic recurrence. Define the planes
\[
 H_+=\ker(a:\mathcal H_+\to K),\qquad
 H_-=\ker(b:\mathcal H_-\to K).
\]
The added signs $h$ in $Y$ and $l$ in $Z$ give the linear
diagonal map $D(h,l)=D_-(h)+D_+(l)$. There is no hollow
first-order response from these variations: a return
with moving $X$ has its exceptional letter in $Y$ or
$Z$, so the other two slots must have opposite signs,
and individual double returns vanish. Consequently
\[
 H_+\oplus H_-\oplus\im D\ \subseteq\ \im df_A.
 \tag{WI}
\]

\begin{theorem}[Double-band completion without quadratic tests]
\label{thm:zero-fiber-double}
In the above setting, suppose $\rank D=3$. Then there is
a regular nonzero rank-one square-zero slice, with no condition
on either mixed second-order kernel-to-cokernel form.
\end{theorem}
\begin{proof}
Let $W_0=H_+\oplus H_-\oplus\operatorname{Diag}_3$.
To prove (ZF) for $W_0$, take $N=uv^{\mathsf T}$ with
$u=(1,s,0)^{\mathsf T}$ and $v=(-s,1,r)^{\mathsf T}$.
Its trace is zero. The two hollow equations are
\[
 a(N)=a_0+a_1sr=0,\qquad b(N)=-b_0s^2+b_2r=0.
\]
Take $s^3=-a_0b_2/(a_1b_0)$ and $r=-a_0/(a_1s)$. Then $sr\ne0$ and
\[
 \det\frac{\partial(a(N),b(N))}{\partial(s,r)}
 =a_1b_2r+2a_1b_0s^2=3a_1b_0s^2\ne0.
\]
Thus the orbit tangent maps onto the two missing coordinates,
so $W_0+[M_3,N]=M_3$. Apply \textup{(WI)} and
Lemma~\ref{lem:zero-fiber-lift}.
\end{proof}

The rank-three hypothesis concerns only the original first-order
triangle response at a zero tuple. The proof uses neither
a common zero of $D$ with nonzero mixed forms nor inversion
of the perturbed bands.

\begin{proposition}[A diagonal extension of rank two]
\label{prop:zero-fiber-ranktwo}
Suppose $V=\im D$ has dimension two and nonzero trace
restriction. Let $K\delta=V\cap\{\tr=0\}$, where
$\delta=\operatorname{diag}(d_0,d_1,d_2)\ne0$.
If one $d_i$ is zero, the conclusion of
Theorem~\ref{thm:zero-fiber-double} still holds.
Otherwise put
\[
 c_i=a_i b_i d_i d_{i+1},\qquad
 \Delta_c=(c_0+c_1-c_2)^2-4c_0c_1.
\]
The same conclusion holds if $\Delta_c\ne0$.
\end{proposition}
\begin{proof}
By cyclic symmetry it suffices to treat $d_2=0$ when a coordinate
vanishes. The preceding $N$ has diagonal in $K\delta$.
In the orbit chart $u_0=1$, $v_0=-u_1v_1-u_2v_2$, the two
tangents with $u_2=0,v_1=1$ span the hollow quotient.
The remaining diagonal direction follows from
$\partial_{u_2}N_{22}=v_2=r\ne0$.

If all $d_i$ are nonzero, seek $N=uv^{\mathsf T}$ with
$u_i v_i=d_i$. Put $x_i=a_i d_{i+1}u_i/u_{i+1}$ and
$C=\prod_i a_i d_i$. Then the two hollow equations and
the cyclic condition are exactly
\[
 \sum x_i=0,\qquad \sum c_i/x_i=0,\qquad \prod x_i=C.
\]
Writing $z=x_0/x_1$ and $w=x_1$, they reduce to
\[
 c_1z^2+(c_0+c_1-c_2)z+c_0=0,\qquad
 z(z+1)w^3=-C.
\]
A root $z$ is nonzero and different from $-1$ since
$c_0c_2\ne0$; the discriminant hypothesis makes it simple.
Choose the nonzero $w$ by the second equation, and then
choose $u_i$ by the cyclic ratios, setting $v_i=d_i/u_i$.
On the torus with fixed diagonal, the first equation
$\sum x_i=0$ has $w$-derivative $3(z+1)$ at this point
in coordinates $(z,w)$, using $x_2=C/(zw^2)$.
The restricted second equation has a simple zero in $z$,
by the quadratic formula and the nonzero factors
$w,z,z+1$. Hence the two orbit tangents project onto
the two omitted hollow directions. Varying the traceless
diagonal outside $K\delta$, with $u$ fixed, supplies the
third omitted direction. Apply Lemma~\ref{lem:zero-fiber-lift}.
\end{proof}

\begin{remark}[Realization and separation of defect responses]
\label{rem:mixed-form-failure}
In the $[31]$ zero-return component of
Proposition~\ref{prop:collision-multiple}, the forward defect
triple is $(E+F,-F,F+G)$ with
$E=\Phi(p,q;p,p)$, $F=\Phi(p,q;p,q)$, $G=\Phi(p,q;q,q)$.
Here $\Phi$ is alternating in its first pair and symmetric in
its second. By bidegree, polarization and the three-dimensional
defect space,
$E=\sum_j\eta_j q_j\prod_{k\ne j}p_k$, $\sum_j\eta_j=0$.
For $p_j=1$ and distinct nonzero $q_j=t_j$, the vanishing of
$E,F,G$, using $G(p,q)=-E(q,p)$, gives
\[
 \sum\eta_j=\sum\eta_jt_j=\sum\eta_jt_j^2
 =\sum\eta_j/t_j=0.
\]
After multiplying columns by $t_j$, this is Vandermonde
invertible. Thus the defect response map is generically an
isomorphism. Admissible original cut symbols can be chosen
independently for each active word: each difference monomial
uses all three successive differences, and is realized by
a product, in that order, of three iterated commutators with
the passive labels assigned to the corresponding active letters.
The $[22]$ row independently prescribes the saturated returns
and triangle.
\end{remark}

\subsection*{Moving kernels: exclusion of square-factor degeneration}

Retain the hypotheses preceding Theorem~\ref{thm:zero-fiber-double}
and suppose that both normalized right kernels are moving, namely
the $(A,D),(E,B),(E,D)$ types of (K) in their respective orientations.
Assume the triangle has a nonzero passive $[31]$ defect.
The two nonzero coefficients of each deficient band have a
constant ratio (its cube is $-1$), so all the constants in (K)
can be chosen independent of the passive data. In physical
edge indices put $t_i=Y_i^+Z_i^-$, where the negative edge
is the reverse of the positive edge. With the physical left
kernel coordinates of (WI), (K) gives, up to a common nonzero
factor,
\[
 m_i=a_i b_i=\eta_i t_i^e,\qquad
 e\in\{-1,0,1\},\quad \eta_i\in K^\times.                 \tag{MK}
\]
Indeed the normalized left kernel is $\lambda_i t_i$ for
the first two mixed types and $\lambda_i$ for the last;
passing to physical left coordinates divides their product
by $t_i$. Reversing the cyclic indexing does not change $t_i$
on a physical edge. Each normalized right kernel is, projectively,
a permutation of the $t_i$ or of their inverses, with nonzero
constant factors. Thus its coordinates can be varied over a
dense projective torus.

\begin{lemma}[Separation of the three pairs]\label{lem:pair-moving}
Let $V_{j,i}$, $V_{j,k}$ be six vectors, where
$\{i,k\}=\{0,1,2\}\setminus\{j\}$. Suppose that each pair
contains at least one nonzero vector. If the three columns
$v_iV_{j,i}+v_kV_{j,k}$ have rank at most one over $K(v)$,
then the six vectors span a line. The assertion holds also
after taking a fixed linear quotient, provided no pair
becomes identically zero.
\end{lemma}
\begin{proof}
Put $I_j=\{0,1,2\}\setminus\{j\}$. For $j\ne l$ we have
\[
 0=\sum_{i\in I_j,\ k\in I_l}v_i v_k\,V_{j,i}\wedge V_{l,k}.
\]
Since $|I_j\cap I_l|=1$, the four monomials are distinct.
Thus every cross product in the exterior algebra vanishes.
Comparing each pair with a nonzero vector in another pair proves
the claim, also in the quotient.
\end{proof}

Here the six vectors for either orientation are the diagonal
vectors of the six labeled triangles (with edge weights removed).
The columns of the corresponding diagonal response have just
the form in Lemma~\ref{lem:pair-moving}, up to independent
nonzero scalars. Indeed the new entry fixes one label on an
edge and the other two labels, one of them moving, can be
placed in precisely two orders. These three pairs each meet both
cyclic classes of active words.

We give two consequences of the original passive compatibility
needed below. Use the $[22]$ and $[31]$ rows of
Proposition~\ref{prop:collision-multiple}. In the saturated-return
case the forward triangle coefficient of a word is the
sum of a saturated coefficient $c_\sigma$ and a defect
$\Phi_\sigma(p,q;p,p+q)$. Here $\Phi$ is alternating in
its first two arguments and symmetric in its last two;
the responses at the successive starting vertices for the
same ordered word, before rotating the active word, are
\[
 d_\sigma=(E_\sigma+F_\sigma,-F_\sigma,F_\sigma+G_\sigma),
 \quad E=\Phi(p,q;p,p),\ F=\Phi(p,q;p,q),\ G=\Phi(p,q;q,q).
\]
Reversal of the triangle at a fixed starting vertex negates
the defect and preserves $c_\sigma$. Under $q=t\xi$ the
first start has initial term $tE_\sigma(p,\xi)$, while
the other two starts have order at least two. Therefore a
nonzero defect yields nonzero triangle trace, and cyclic
transport makes all three trace coefficients in at least
one cyclic class nonzero over the passive field. In
particular each column pair has a traceful vector, also
after quotienting by a traceless direction.

Decompose the word coefficients into cyclic characters
$\chi^3=1$ on each of the two three-word orbits.
For a component with saturated coefficient $c$ and defect
triple $d$, its two orientation vectors, obtained by
taking the character sums of the six labeled triangles,
are
\[
 M_\chi(c\mathbf1+d),\qquad M_{\chi^{-1}}(c\mathbf1-d),
 \qquad M_\chi=\operatorname{diag}(1,\chi,\chi^2).
 \tag{OV}
\]
The determinant-one passive changes of $(p,q)$ fix $c$
and act on $d$ by the symmetric-square representation:
the binary form with coefficients $(E,F,G)$ is transformed
by congruence, since its exterior pair is fixed.
For a nonzero defect the invariant $I=EG-F^2$ is generically
nonzero. In fact write
$E=\sum \eta_jq_j\prod_{k\ne j}p_k$ with $\sum\eta_j=0$,
as in Remark~\ref{rem:mixed-form-failure}. Take $p_j=1$
and $q$ supported on two positions with
$\eta_i+\eta_j\ne0$. Then $G=0$ and $2F=(\eta_i+\eta_j)q_iq_j\ne0$.
Thus after fixing generic passive data the determinant-one
changes of this nonzero defect range over
\[
 d_0d_1+d_1d_2+d_2d_0=I\ne0.                            \tag{Q}
\]
Congruence of two binary symmetric forms of equal nonzero
determinant is achieved with determinant one (correct the
sign by an isometry of determinant $-1$ if necessary).
The quadric (Q) is irreducible. All assertions about spans
below are over the generic passive field.

\begin{lemma}[Cyclic rigidity of a common triangle span]
\label{lem:common-triangle-span}
Let $V_{\rm tri}$ denote the span of the twelve orientation
vectors (six per orientation). If $\dim V_{\rm tri}=1$,
the saturated triangle part is zero and the defect is a
single direction of trivial cyclic character. If
$\dim V_{\rm tri}=2$, it cannot contain a nonzero
traceless diagonal line defined over the constant field $K$.
\end{lemma}
\begin{proof}
For the first assertion, a nonzero defect component with
$\chi\ne1$ has independent vectors in (OV) generically:
a two-coordinate minor has a nonzero quadratic mixed
coefficient, not a multiple of the quadratic part of (Q).
For $\chi=1$, the same conclusion holds if $c\ne0$, by
$\mathbf1\wedge d\ne0$ on (Q). We are left with trivial
defects, each with $c=0$. Any other nonzero saturated
component supplies a fixed nonzero line, which cannot
coincide with the line of a nonzero $d$ throughout (Q).
Hence all $c$ vanish. By the Vandermonde argument in
Remark~\ref{rem:mixed-form-failure}, the response map on the
three-dimensional space of defect coefficients is generically
injective. The common defect line therefore has rank one.

For the second assertion suppose a constant vector
$\delta\ne0$ with $\sum\delta_i=0$ is in the common plane.
Then the determinant of $\delta$ and the two vectors (OV)
vanishes for every component. When $\chi\ne1$ and the
defect is nonzero, the quadratic part of this determinant,
up to a nonzero constant, is
\[
 \delta_0d_1d_2+\delta_1d_2d_0+\delta_2d_0d_1.
\]
It is not proportional to the quadratic part of (Q), since
$\delta$ is nonzero and traceless. Varying the passive data
on (Q) is a contradiction. For a trivial nonzero defect,
that determinant is a nonzero multiple of
$c\det(\delta,\mathbf1,d)$, so $c=0$.
All nonzero defects therefore have trivial character.
A saturated component without defect has vectors on both
character lines $K M_\chi\mathbf1,K M_{\chi^{-1}}\mathbf1$.
For a nontrivial character at least one of these is not
$K\delta$; for a trivial character $K\mathbf1\ne K\delta$.
Its determinant with $\delta$ and the varying nonzero
trivial defect would be nonzero on (Q). This excludes all
remaining saturated components. Thus the common plane is
spanned by the trivial-character defect triples and is
transported by the same symmetric-square action of
$\mathrm{SL}_2$ under passive changes. The intersection of
all its translates is an invariant subspace of the
irreducible three-dimensional symmetric square, hence is
zero. A fixed line $K\delta$ in every plane is impossible.
\end{proof}

\begin{theorem}[Moving double-band regularity]
\label{thm:moving-double-complete}
Assume the two deficient bands of \textup{(WI)}, the moving kernels
of \textup{(MK)}, a nonzero passive $[31]$ defect and a traceful
triangle. Then a regular rank-one square-zero value exists. More precisely,
generically $\rank D\ge2$ except for the pure single
trivial-character defect. If $\rank D=2$, either its
traceless line has a zero coordinate or the discriminant
in Proposition~\ref{prop:zero-fiber-ranktwo} is nonzero.
\end{theorem}
\begin{proof}
A traceful pair of columns and the independent projective kernel
coordinates give a nonzero trace response in each orientation.
If $\rank D=1$, the two response lines coincide. Hence
$\dim V_{\rm tri}=1$ by Lemma~\ref{lem:pair-moving}, and
Lemma~\ref{lem:common-triangle-span} applies.

Suppose that $\rank D=2$ and its traceless line has
all three coordinates nonzero. If the two separate diagonal
responses both have rank one, their spans are fixed over the
passive field by Lemma~\ref{lem:pair-moving}, so their
joint plane is fixed with respect to $t$. Otherwise it is
the span of two independent columns from one orientation.
Take that orientation's normalized kernel variables $v$
as projective torus coordinates. A generator $d$ of the
traceless line is obtained by crossing the two columns,
then crossing their normal with $\mathbf1$. After division
by the common polynomial factor, its three coordinates are
homogeneous polynomials in $v$ of degree at most two.
In the first case (both ranks one) take them constant in $v$.

Suppose the discriminant vanishes identically. With
$c_i=m_i d_i d_{i+1}$ as in Proposition~\ref{prop:zero-fiber-ranktwo},
symmetry gives, for $\{i,j,k\}=\{0,1,2\}$,
\[
 (c_i+c_j-c_k)^2=4c_i c_j
 \quad\Longrightarrow\quad
 \frac{c_i}{c_j}=\left(\frac{c_i+c_j-c_k}{2c_j}\right)^2.
\]

For $e\ne0$, $m_i$ have the square classes of distinct
variables $v_{\pi(i)}$. Parities of the three quotients
$c_i/c_j$ force the factor $v_{\pi(i)}$ to occur to odd
order in $d_{i+2}$ alone, or in both other coordinates
alone. The latter would divide the third coordinate by $\sum d_i=0$, contradicting primitivity. Every other
irreducible factor has equal parity in all three coordinates,
hence even parity by primitivity. Thus $d_{i+2}$ is a scalar
times $v_{\pi(i)}$ times a square. Degree at most two forces
it to be a scalar multiple of the indicated variable,
contrary to $\sum d_i=0$.

For $e=0$, the quotient relations make the primitive $d_i$
scalar times squares. Over the algebraic closure of the
passive field their square roots are linear or constant.
Three linear forms whose squares sum to zero are proportional
(their coefficient vectors span a totally isotropic subspace
of a nondegenerate ternary form). By primitivity $Kd$ is
independent of $v$, hence of $t$. Quotient by this line:
the columns are collinear, each pair has nonzero trace,
and Lemma~\ref{lem:pair-moving} gives a common projected
line for both orientations. Thus the twelve triangle vectors
span the same two-plane. Crossing two of these vectors and
then $\mathbf1$ expresses its traceless line by primitive
coordinates of degree at most two in each passive coordinate
(the vectors are multilinear). The square-class argument
now over the passive polynomial ring makes these coordinates
squares of polynomials of degree at most one in each
coordinate, up to constants. For each coordinate, freeze
the others: the constant and linear coefficient vectors
of the square roots are isotropic and orthogonal, hence
proportional. The projective line is therefore independent
of every coordinate, i.e. defined over $K$. This contradicts
Lemma~\ref{lem:common-triangle-span}. The discriminant
is therefore nonzero generically.

In rank at least two we may now use
Theorem~\ref{thm:zero-fiber-double} or
Proposition~\ref{prop:zero-fiber-ranktwo}, as appropriate.
It remains to justify regularity in the allowed rank-one
case. Here both orientations of every triangle contribute
on one common diagonal line of nonzero trace, by (OV) and
the nonzero trace established above. For arbitrary hollow backgrounds $Y,Z$ the moving-slot
hollow projection is generically invertible by Proposition~\ref{thm:m3-slot-support}
(two exceptional letters).

The six-dimensional moving-slot image $\mathcal S$ is
therefore a graph over the hollow space. Its traceless
part is a five-dimensional hollow hyperplane $\ker\lambda$,
since the diagonal part lies on one traceful line and the
trace response on the moving slot is not identically zero.
Each $\lambda(E_{ij})$ is generically nonzero: if one
vanishes identically, simultaneous vertex permutations
of the entire background imply that all vanish.
Take $N=\lambda(E_{02})E_{01}-\lambda(E_{01})E_{02}$.
It belongs to $\mathcal S$ and both row entries are nonzero.
For $[H,N]$ to be hollow, its last two diagonal entries force
$H_{10}=H_{20}=0$. Thus $[M_3,N]\cap\mathcal H_3$ is exactly
$\langle E_{01},E_{02}\rangle$ (vary the lower $2\times2$ block).
Since commutators are traceless, $\mathcal S\cap[M_3,N]=KN$.
The differential at its original-slot preimage contains
both spaces and has rank $6+4-1=9$.
\end{proof}

\subsection*{Separated pure returns: a change of root row}

\begin{theorem}[Separated pure-return regularity]\label{thm:fixed-pure-complete}
Suppose a septic chart has $c=0$, nonzero chart trace, and,
up to reversal and relabeling, exactly the first-return orders
$xyz,xzy$ and last-return orders $xyz,yxz$. Then it has a
nonzero rank-one square-zero value at which the original
differential is onto $M_3$. No cyclic-band rank, saturation,
or triangle proportionality hypothesis is required.
\end{theorem}
\begin{proof}
Work over the field of passive parameters. In
\eqref{eq:row-R} and \eqref{eq:row-S} of
Proposition~\ref{prop:zerotrace}, start with $C=D=0$.
We omit the walk superscripts, allowing different walks to have
different coefficients. The $D$-pivot is
\[
 H_{20}=V_x(aU_yD_z+bU_zD_y),\qquad ab\ne0.
\]
Thus $K_D$ has basis $e_x,D'=(0,aU_y,-bU_z)$.
The analogous $C$-pivot is obtained by exchanging vertices
$1,2$ (including their passive entries). Its coefficients
are denoted $a_C,b_C$ and $C'=(0,a_C V_y,-b_C V_z)$.

For the triangle $2012$ write $v_\sigma=(T_\sigma,\Theta_\sigma)$,
the coefficient pair for its starting entry and its trace.
In cyclic order denote the pairs by
\[
 (e_0,e_1,e_2)=(v_{xyz},v_{yzx},v_{zxy}),\qquad
 (o_0,o_1,o_2)=(v_{xzy},v_{zyx},v_{yxz}).
\]
Here an exterior product means the determinant of two
coefficient pairs, not a product of active entries. In each
cyclic class either all three trace coefficients are nonzero
over the passive field or all are zero, by vertex transport.

First take $B=0$, so $q=0$ and $p\ne0$ generically.
On the two pivot kernels $Q_1=pP(C,A,U)$ is a nonzero
multiple of $C_x$; $Q_2=-pT(D,A,U)$ and
$\tr H=\Theta(D,A,U)$. On the basis $e_x,D'$ the last
coefficient pair has columns
\[
 \begin{split}
 &A_yU_z e_0+A_zU_y o_0,\\
 &A_x U_yU_z(a o_2-b e_2)
    +a A_z U_yU_x e_1-b A_y U_zU_x o_1.
 \end{split}                                                    \tag{P1}
\]
If their determinant is nonzero generically, the five
orbit-quotient coordinates are independent and we are done.
Otherwise comparison of the five monomials in $A$ gives
\[
 \begin{gathered}
 e_0\wedge o_1=o_0\wedge e_1=0,\qquad
 e_0\wedge(a o_2-b e_2)=o_0\wedge(a o_2-b e_2)=0,\\
 a e_0\wedge e_1-b o_0\wedge o_1=0.                            \tag{P2}
 \end{gathered}
\]
Apply the same test to the reversed polynomial, with
$(x',y',z')=(z,y,x)$. Transposing the triangle reverses its
traversal; after exchanging vertices the new word pairs
are $(e_0,e_2,e_1;o_2,o_1,o_0)$, with the same generic
passive field. If this test also fails, its second exterior
product gives $o_2\wedge e_2=0$. This use of vertex transport
is an identity of rational functions, not an identification
of coefficients on distinct walks at fixed passive data.

If exactly one trace class occurs, the two cross products
in (P2) and $o_2\wedge e_2=0$ force all three pairs of
zero trace to be zero. The other products in (P2) then
make the remaining three pairs collinear. If both trace
classes occur, all six pairs are nonzero. Unless they are
collinear, either $e_0\wedge o_0\ne0$, or $e_0\wedge o_2\ne0$:
otherwise (P2) and $o_2\wedge e_2=0$ put all six on the
line of $e_0$. In the second alternative reverse the
polynomial as above. We may therefore assume
$e_0\wedge o_0\ne0$. The two middle products in (P2) give
\[
                    a o_2=b e_2.                              \tag{P3}
\]

Choose a different root row, still with $q=0$ but now with
$B\ne0$. Write the actual coefficients of $L(B,V,U)$ as
$l,m\ne0$ in the orders $xyz,yxz$. Take
\[
 B=(mV_x,-lV_y,0),\qquad q=U_z(l B_x V_y+m B_y V_x)=0.
\]
Since $L(U,D,B)=0$, $Q_1=pP(C,A,U)$ is again a nonzero
multiple of $C_x$. On $C'$, (P3) transported by $1\leftrightarrow2$
now gives
\[
 \Theta(C',B,V)=V_x V_y V_z
  (a_Cm\Theta^C_{yxz}-b_Cm\Theta^C_{zxy}+b_Cl\Theta^C_{zyx})
   =b_Cl V_xV_yV_z\Theta^C_{zyx}\ne0.                           \tag{P4}
\]
The superscript $C$ refers to the triangle $1021$; the last
trace coefficient is nonzero because both trace classes occur.
The pair $(T(V,C',B),\Theta(C',B,V))$ is independent of $A$
and nonzero. On $D=e_x$ the corresponding pair is
$A_yU_z e_0+A_zU_y o_0$. Varying $A_y,A_z$ makes this pair
span the plane, so choose it independent of the pair on $C'$.
We may also keep the coefficient of $C_x$ in $pP(C,A,U)$ nonzero.
The three forms $Q_1,Q_2,\tr H$ on the pivot kernels
are independent. This completes the nonproportional case.

For completeness suppose all six pairs are collinear. The
trace is nonzero, so at each starting vertex $T$ is a
scalar multiple of $\Theta$ on its labeled triangle table,
by cyclic and vertex transport. Take $A_z=B_z=0$ with
$pq\ne0$. On $K_C,K_D$ the two return contributions to
$H_{12},H_{21}$ are nonzero multiples of $C_x,D_x$;
the other last returns in \eqref{eq:row-R} vanish. Put
$w=\Theta(C,B,V)$ and $z=\Theta(D,A,U)$. Each triangle
response is a scalar multiple of $w$ or $z$.
Moreover $w$ is independent of $C_x$ on $K_C$: its value
on $C'$ is
\[
 B_xV_yV_z(a_C\Theta^C_{yxz}-b_C\Theta^C_{zxy})
     -b_C B_yV_xV_z\Theta^C_{zyx}.
\]
If the odd class occurs the second coefficient is nonzero;
otherwise only the even term in the first coefficient
survives. The analogous assertion holds for $z,D_x$.
Restrict a linear dependence of $Q_1,Q_2,\tr H$ to
$K_C$ modulo $w$, then to $K_D$ modulo $z$. The two
return pivots force the coefficients of $Q_1,Q_2$ to vanish.
The nonzero trace forces the last coefficient to vanish.
Thus the five quotient directions, together with the four
orbit directions, give rank nine in every case. All generic
nonvanishing conditions can be achieved over $K$.
\end{proof}

\begin{remark}[Why one must allow a change of slice]
Even nonproportional triangles need not repair the diagonal
response of the original fixed-kernel zero slice. In the
notation with nonexceptional $X$, take saturated
$P=YXZ-YZX$, $L=XYZ-YXZ$ with a common nonzero $[22]$ tensor.
Both normalized right kernels are constant, so $X^+$ is
proportional to $Y^+$ and $X^-$ to $Z^-$. Add a nonzero
zero-return $[31]$ triangle defect proportional to
$\operatorname{sgn}(\sigma)$ in the six active words; it
contributes no diagonal completion on these repeated
inputs. Independently put a saturated triangle part with
coefficients $h(1,\omega,\omega^2)$ on one cyclic class,
zero on the other, where $\omega$ is a primitive cube root
and $h$ is a nonzero $[22]$ tensor. These prescriptions are
realized by the cut-symbol construction above. The saturated
trace is zero, while the defect trace is nonzero (its first
collision term is $E$). The full triangle and trace tables
are not proportional: the three saturated coefficients
are distinct but the three trace coefficients in that class
coincide. Every fixed-kernel diagonal response is traceless.
Thus the original diagonal test cannot supply the extra
trace direction, even for compatible nonproportional data.
Theorem~\ref{thm:fixed-pure-complete} supplies a regular
slice by changing the root row instead.
\end{remark}

\section{Three-input restrictions for matrices of size at least four}\label{app:higher-proofs}
\begin{theorem}\label{thm:chart-unified}
Let $f\in J^3$ be a proper multilinear polynomial of degree seven
and let $n\ge4$. Suppose that at least one order is open in a
three-input chart. Then
\[
 \begin{aligned}
  \text{the chart has nonzero trace}&\implies\Val_n(f)=M_n,\\
  f\text{ is traceless}&\implies\Val_n(f)=\slm_n.
 \end{aligned}
\]
\end{theorem}
We refer to these implications as the \emph{image assertion}.
We compute all minors over the field of passive entries using
Lemma~\ref{lem:rank-principle}. For Theorem B(i) we retain only
the cases giving surjective differentials. Reversal and relabeling
act as the twelve symmetries of the hexagon
\[
 XYZ,\ XZY,\ ZXY,\ ZYX,\ YZX,\ YXZ.
\]
Neighbors share an endpoint, opposite vertices are reverse words,
and alternating triples are cyclic classes. Three positions have
cyclic gaps $(1,1,4),(1,2,3)$ or $(2,2,2)$.
A traceful polynomial has a traceful three-input chart by
Lemma~\ref{lem:triangle-gap-new}; one closing rotation in an
orientation forces trace, since its monomial has no other
contribution. A traceless chart therefore has zero or at least
two closing orders in each orientation.

\begin{proof}[Proof of Theorem~\ref{thm:chart-unified}]
Each trace monomial comes from a triangle. Thus a chart of
nonzero trace restricts to one of nonzero trace on $M_3$ and
extends by zero to sizes four and five.
By Theorems~\ref{thm:septic-three} and~\ref{thm:blocks} with
$m=3$, it suffices to treat
\[
 \begin{array}{ll}
 n=4,5 &\text{for a chart of nonzero trace},\\
 n\ge4 &\text{if }f\text{ is traceless}.
 \end{array}
\]
Write $c$ for the number of closing orders and $o$ for the number
of open orders. Since $0\le c\le o\le6$, the cases are
\[
\begin{array}{c|ccccc}
 c &0&1&\multicolumn{3}{c}{\ge2}\\
 o &1\text{--}6&1\text{--}6&5,6&4&2,3\\ \hline
 \text{result}&\ref{thm:six-closure-free}&\ref{thm:one-closure}
 &\ref{thm:at-least-five}&\ref{thm:four-open}&\ref{thm:mixed-open-orders}
\end{array}
\]
A single closure forces nonzero trace. By Lemma~\ref{lem:rho}
the two targets differ by just the trace coordinate.
\end{proof}

We start with the case in which the rows or columns can be
prescribed independently.

\begin{proposition}\label{prop:common-active-endpoint}
The image assertion holds if the open words have a common initial
or final letter.
\end{proposition}
\begin{proof}
Transpose and relabel so that all open words start with $X$.
Row $i$ of $X$ affects only output row $i$, with image $H_i$.
Put $Y,Z$ on a common weighted cycle $\sigma$ off $i$.
Each path
\[
   (i,j,\sigma j,\sigma^2j),\quad j\ne i,
\]
has distinct vertices. Deleting coordinate $i$ gives a weighted
permutation matrix, since the two possible orders have distinct
weights. For traceless $f$ we obtain
\[
 H_i\subseteq\{\rho\mid\rho_i=0\},\qquad
 \dim H_i=n-1\quad\Longrightarrow\quad H_i=\{\rho\mid\rho_i=0\}.
\]
For a chart of nonzero trace, use separately a cycle through
all $n$ vertices. The triangle $(i,i-2,i-1,i)$ supplies
$Ke_i^{\mathsf T}$ in $H_i$ since some order closes and again
there is no cancellation of distinct weights. Thus generically
$\sum_i H_i=K^n$. The row argument of
Section~\ref{app:two-input} and Corollary~\ref{cert} apply.
\end{proof}

We next explain how to use a letter $X$ that starts one open
word and ends another. Distinguish a vertex $0$, called the root,
and call the remaining $m=n-1$ vertices the core. Let $X$ have
only a root row, with entries $x_j=X_{0j}$, and let $Y,Z$ be
hollow matrices supported on the core. The value $N$ has only
a root row, generically nonzero in each off-diagonal position.
The variations in the root row and column of $X$ independently
control the corresponding off-diagonal borders of the output.
Indeed, no edge of $Y$ or $Z$ meets the root, so each variation
affects only its own border. To see that the maps are invertible,
take the two frozen letters to be
independently weighted forward shifts on an $m$-cycle in the core.
The row direction $dX_{0j}$ supplies $(0,j+2)$ and the column
direction $dX_{j0}$ supplies $(j-2,0)$. Both walks have four
distinct vertices since $m\ge3$, and competing orders have
different weight monomials. The two border determinants are
therefore nonzero polynomials. The invertibility of the first
map also gives the assertion about the entries of $N$ for generic $x$.

Suppose that $f$ is traceless and no word closes.
All variations within the chart have zero diagonal. We will
first fill the hollow core, then the two borders, and finally
the traceless diagonal by conjugation.

For the hollow core, adjoin an isolated vertex $w$. Old
variations retain their old entries and have no new ones.
The columns $dX_{wj}$ and $dX_{jw}$ control the new row and
column separately: on independently weighted forward shifts
each gives a weighted permutation of those entries. This is
the block elimination rule of Section~\ref{sec:preliminaries}.
Consequently one only needs the hollow-core minor in size
three. Isolation was used to test this minor, not the original
root borders. In the full row family we impose the core minor,
both border determinants and $N_{0i}\ne0$ simultaneously.
The border columns have zero core projection, so together we
obtain the entire hollow space.

For these data write $N_{0i}=\rho_i\ne0$. Modulo the hollow
space the conjugation directions are
\[
 H_{i0}=[E_{i0},N]\equiv\rho_i(E_{ii}-E_{00}).
\]
Conjugating all the inputs provides these directions in the
differential of the original polynomial, which is therefore onto
$\slm_n$ at a nonzero rank-one square-zero value.
Corollary~\ref{cert} applies.

We apply this construction first to a pair of opposite vertices
of the hexagon.

\begin{proposition}\label{prop:reversed-active-orders}
The image assertion holds if exactly $P=XYZ$ and $Q=ZYX$ are open.
\end{proposition}
\begin{proof}
If the chart has nonzero trace, put $X,Z$ on independently
weighted backward shifts. With weights $x_i=X_{i,i-1}$ and $z_i=Z_{i,i-1}$, we obtain
\[
 F_{rt}=(P_{rt}x_rz_{t+1}+Q_{rt}z_rx_{t+1})Y_{r-1,t+1},
\]
where $P_{rt},Q_{rt}$ are the two coefficients on $(r,r-1,t+1,t)$.
For $t=r$ at least one word closes. For $t=r+1$ the four vertices
are distinct. In either case the two orders give distinct weight
monomials. Since the diagonal and the first superdiagonal use
disjoint entries of $Y$, we may prescribe any Jordan form.

Suppose instead that $f$ is traceless. Neither word closes,
since they belong to opposite orientations. Write $F_P,L_P,F_Q,L_Q$
for the indicators of the first and last returns in each order.
We abbreviate a position $(i,j)$ to $ij$ and a walk $(i,j,k,l)$
to $ijkl$. In a matrix indexed cyclically, positions $ij$ with
fixed displacement $j-i$ form a band. Suppose first that some
return occurs. By the row construction we need only fill the
hollow core on vertices $1,2,3$ indexed cyclically.
\begin{itemize}
\item If $F_P\ne L_Q$, put $Y,Z$ on forward shifts.
In row $i$, the variation $dY_{i+1,0}$ controls $(i,i-1)$
by the open walk $(i,i+1,0,i-1)$. It may also affect $(i,i+1)$.
The three $dX_{i,i-1}$ affect only displacement one, by $F_P$
in row $i$ or $L_Q$ in row $i+1$. Exactly one occurs, so these
columns form a weighted permutation. Exchanging $X,Z$ covers
unequal $F_Q,L_P$.
\item If all four returns occur, support $Y,Z$ on $12,21$.
The four variations of $X$ joining $3$ to $1,2$ in either direction
control those four positions individually. For $\{i,j\}=\{1,2\}$,
the walks are $(i,j,i,3)$ in $Q$ and $(3,i,j,i)$ in $P$, using $F_Q$
and $L_P$, respectively. Modulo these four positions,
$dY_{20},dY_{10}$ give $12,21$ by $1202,2101$ in $Q$.
\item Otherwise, after exchanging $X,Z$, only $F_P,L_Q$ occur.
Retain only $x_1,x_2$, $Y_{12},Y_{13},Y_{21}$ and
$Z_{13},Z_{21},Z_{23},Z_{32}$. On the hollow core use the
following pairing of rows and columns.
\[
 \begin{array}{c|cccccc}
      &13&23&12&31&32&21\\\hline
      &dX_{12}&dX_{21}&dY_{30}&dY_{20}&dX_{31}&dY_{10}\\
 \text{walk}&1213&2123&1302&3201&3132&2101
 \end{array}
\]
The first four rows have only the indicated columns. For example
$2121$ and $3121$ in $P$ are excluded by the absence of $L_P$,
and $2121$ in $Q$ by the absence of $F_Q$. In the last two rows
$dY_{10}$ can enter only $21$. This gives a nonsingular
minor.
\end{itemize}

Finally suppose there are no returns. Every contributing walk
visits four distinct vertices. We enlarge the family by allowing
$Y$ to have a root row and $Z$ a root column. The value still
lies in the root row since no $Y$ edge ends at $0$.
The root row of $dX$ controls exactly that border. This time
we treat all other hollow entries together,
including the root column.

On three core vertices take $Y,Z$ on forward core shifts, with all
the extra root entries allowed above. For each cyclic index $i$
use $dX_{i0},dX_{i-1,i+1},dY_{i+1,0}$. In the matrix of these
variations, row $(i,0)$ has only one possible nonzero column,
$dX_{i-1,0}$, from $(i,i+1,i-1,0)$ in order $Q$. Indeed, a walk
in $P$ ending at $0$ must start with $dX_{i,i+1}$, which was
omitted, since the other core choice would repeat $i$. Delete the
three occupied columns. Now $(i,i+1)$ forces $dX_{i-1,i+1}$
by $(i,0,i-1,i+1)$ in order $Q$. A $dY$ contribution there
would repeat $i+1$. The remaining $(i,i-1)$ takes
$dY_{i+1,0}$ by $(i,i+1,0,i-1)$.

Here the inductive projection consists of all hollow entries
outside the root row. Adjoin an isolated $w$ as before.
The old minor is unchanged. The new column outside the root
row is controlled by $dX_{jw}$ with $j$ in the old core,
as one sees by setting the extra root entries of $Y,Z$ to zero.
To test the new row use $dX_{wi}$ for all old indices, including
$0$. The entries come from walks $(w,i,s,j)$ of order $P$.
Take the two forward shifts on the old core and just $Y_{01},Z_{10}$ at the
root. In a determinant matching the core permutation $i\mapsto i+2$
is changed by splitting its arrow from the predecessor of $1$ to
the successor of $1$ through $0$. Indeed the output at $0$ requires
that predecessor, and input $0$ requires that successor, since
$(w,0,1,0)$ is forbidden. All remaining choices are forced by
the core shifts. Every multiplier in this matching is nonzero. The new row and
column have disjoint controls because $w$ is isolated, so the
three minors multiply. Return to the full family to impose
also the root-row determinant and $N_{0i}\ne0$ simultaneously.
The same conjugation argument finishes.
\end{proof}

We next consider charts without closing orders.

\begin{lemma}\label{thm:six-closure-free}
Suppose the original polynomial is traceless and at least one
order is open in the chart. If no order closes, the image is
$\slm_n$.
\end{lemma}
\begin{proof}
Suppose first that the open orders are $XYZ,YZX$ and possibly
$ZXY$. Allow the root column of $Y$ and the root row of $Z$
in the row construction. Only $XYZ$ contributes, since no
$Z$-edge ends at the root. As $Y$ has zero root row and $Z$
has zero root column, the two root borders of $dX$ contribute
only to the corresponding output borders.
For the hollow core, the isolated-vertex induction requires
$\Delta_{\rm old}\det R\det S\ne0$. Set the extra root entries
to zero only when testing the two border blocks $R,S$.
For a three-vertex core take only
\[
                X_{03}=Y_{30}=Y_{12}=Y_{21}=Z_{01}=Z_{02}=1.
\]
On the hollow core each displayed column has only one position.
\[
\begin{array}{c|cccccc}
 \text{direction}&dX_{13}&dX_{23}&dX_{21}&dX_{12}&dZ_{20}&dZ_{10}\\
 \text{walk}&1302&2301&3021&3012&1203&2103\\
 \text{position}&12&21&31&32&13&23
\end{array}
\]
Indeed the only two-step $YZ$ walks are $301,302$, and the $Z$
variations use $Y_{12},Y_{21}$ followed by the varied edge and
$X_{03}$. A $ZXY$ contribution would have an endpoint at the root.
This specialization tests the core alone. The border determinants
and the nonvanishing of each $N_{0i}$ are tested separately using
the ordinary forward shifts and general $x$.

The two preceding propositions and the rotation case leave
at least three open words meeting both orientations. Return to
the ordinary row construction on a three-vertex core and put
$u_i=dY_{i0}$ and $v_i=dZ_{i0}$. For a position $ij$ in the
hollow core, let $k$ be the third core vertex. The terms
involving the $u$'s are
\[
  u_i(x_k Z_{kj}+x_i Z_{ij})+u_k Z_{ik}x_j+u_j Z_{ij}x_j.
\]
Here we suppress the individual path coefficients. The first
two terms come from $YXZ$ and the last two from $ZYX$.
Interchanging $Y,Z$ and replacing $u$ by $v$ gives the terms
from $ZXY,YZX$. The second and fourth terms in the display
require a first and a last return,
respectively. The other two are open walks.

Using the symmetries of the hexagon, we can choose $X$ to
start one open word and end another. The table lists exactly
the orders that contribute to the six columns $u_i,v_i$ for
each possible set of open words.
\[
\begin{array}{c|l}
\text{open support}&\text{contributing orders}\\\hline
 3\text{ mixed},\ \ 4\text{ missing neighbors}&YXZ,YZX\\
 4\text{ missing nonneighbors}&YXZ,YZX,ZXY\\
 5\text{ or }6&YXZ,YZX,ZXY,ZYX
\end{array}
\]
Indeed, in the first line adding $XYZ$ or $XZY$ gives the
two mixed triples with gaps $1,1,4$ and $1,2,3$, respectively.
Adding both leaves two missing neighbors. In the second line
adding $XYZ$ leaves two missing rotations, and adding $XZY$
leaves two missing reverses. For five words omit $XYZ$.

For two orders take core steps $(+1,-1)$ for $(Y,Z)$.
For each $i$ the rows $(i,i+1),(i,i-1)$ and columns
$(u_i,v_{i+1})$ give a separate two-by-two block $K_i$.
Its matching from the two open walks has factor $x_{i-1}^2$;
the other matching, if present, has factor $x_i x_{i+1}$.
Thus
\[
 [x_{i-1}^2]\det K_i\ne0,\qquad
 \det K_{\mathrm{hollow}}=\pm\prod_i\det K_i\ne0.
\]

If three orders contribute, retain all $x_i$ and only the entries
\[
             Z_{32},Z_{31},Z_{21},\qquad Y_{23},Y_{13},Y_{12}.
\]
The matching is unique. The columns $u_1,u_2$ reach only $12,21$,
respectively, through $x_3Z_{32},x_3Z_{31}$. A possible first
return in the second column contributes the distinct monomial
$x_2Z_{21}$. Row $31$ then forces $u_3$. The remaining block is
\[
\begin{array}{c|ccc}
 &v_1&v_2&v_3\\ \hline
13 &1023&*&*\\
23 &0&2013&*\\
32 &0&0&3012
\end{array}
\]
Here we display one open walk in each pivot. The $u_3$ pivot
uses $3021$. Its possible return $3031$ has a different weight,
as do $1013$ and $2023$ in the first two diagonal entries.
Thus none of the pivots can vanish identically.

If all four orders contribute, we use two specializations.
In each, the listed entries vary independently and all others
vanish. Suppose first that the last return of at least one
of $YZX,ZYX$ is absent. Retain
\[
               x_1,x_2,\quad Y_{13},Y_{31},\quad Z_{23},Z_{32}.
\]
Rows $12,21$ force $v_3,u_3$. Among the remaining rows only
$13$ can supply $u_1$ and only $23$ can supply $v_2$,
both by open walks. On rows $31,32$ and columns $u_2,v_1$,
the following array records only weights. Each entry carries
its own path coefficient, which may vanish.
\[
  \begin{pmatrix}
      Z_{32}x_1&Y_{31}x_1\\
      Z_{32}x_2&Y_{31}x_2
  \end{pmatrix}.
\]
The diagonal uses open walks. The upper-right entry needs
the last return of $YZX$, the lower-left that of $ZYX$.
At least one is absent by the hypothesis.

If both last returns occur, keep
\[
               x_1,x_2,\quad Y_{12},Y_{23},\quad
               Z_{13},Z_{23},Z_{31}.
\]
Row $31$ forces $u_1$ by the last return of $ZYX$.
Deleting the occupied columns successively, rows
$32,21,13,12,23$ force $v_3,u_3,v_1,v_2,u_2$ in that order.
Here $12$ uses the last return of $YZX$ and the other rows
have open terms. In the last pivot the open term $x_1Z_{13}$
cannot cancel against a possible return term $x_2 Z_{23}$.

In all cases the differential projects onto the hollow core.
For $m=n-1$ the hollow core, the two borders and the orbit
directions modulo hollow matrices give, in order,
\[
             m(m-1)+2m+m=n^2-1
\]
independent directions at the same nonzero row value (or its transpose).
The isolated-vertex induction and conjugation argument above
now give the assertion.
\end{proof}

We turn to the case of a single closing order. The construction
of Vitas \cite[Lemma~3.1]{VitasAsymptotic} suggests choosing
a basis adapted to two diagonal blocks. Here we take one block
to be zero, with one row for each nonsingleton cyclic summand.
Recall that a matrix is cyclic if its characteristic and minimal
polynomials coincide.

\begin{lemma}\label{lem:zero-block}
Suppose a matrix is a direct sum of $k$ cyclic summands of size
at least two and any number of singletons. It is similar to
\[
              \begin{pmatrix}0_k&U\\ V&D\end{pmatrix},
              \qquad D\ \text{diagonal}.
\]
\end{lemma}
\begin{proof}
For one cyclic summand of size $r$ with characteristic polynomial
$p(t)$ choose distinct $\delta_1,\ldots,\delta_{r-1}$ summing to
its trace. For $r=2$ take the trace itself, and otherwise avoid
finitely many proper hyperplanes. Put $D=\diag(\delta_i)$,
$U=(1,\ldots,1)$ and $V=(v_i)$ a column with
\[
 v_i=-p(\delta_i)\bigg/\prod_{j\ne i}(\delta_i-\delta_j).
\]
For the bordered matrix $B$, expansion along the border gives
\[
 \chi_B(t)=t\prod_j(t-\delta_j)-\sum_i v_i\prod_{j\ne i}(t-\delta_j).
\]
The trace condition cancels the coefficient of $t^{r-1}$, so
\[
 \deg(\chi_B-p)\le r-2,\quad
 (\chi_B-p)(\delta_i)=0\ (1\le i<r)
 \quad\Longrightarrow\quad \chi_B=p.
\]
Let $e=(1,0,\ldots,0)$. Since
\[
 eB=(0,U),\qquad (0,UD^j)B=(UD^jV)e+(0,UD^{j+1}),
\]
the cyclic subspace generated by $e$ contains $(0,UD^j)$ for
$0\le j\le r-2$. These rows are independent by Vandermonde.
Thus $B$ is cyclic with characteristic polynomial $p$.
Group the first coordinates of the cyclic blocks together and
append the singletons to the diagonal block.
\end{proof}

\begin{theorem}\label{thm:one-closure}
If precisely one order closes in the given chart, then
$\Val_n(f)=M_n$ for every $n\ge4$, independently of the returns.
\end{theorem}
\begin{proof}
Let $I$ and $J'$ be the sets of initial and final letters of open words.
If $I\cap J'=\varnothing$, then $|I|+|J'|\le3$, so
$\min\{|I|,|J'|\}=1$. Apply Proposition~\ref{prop:common-active-endpoint}.
Otherwise fix $C\in I\cap J'$ and denote the other letters by $A,B$.
For $n=k+m$, $m\ge3$, isolate $k$ vertices in both $A$ and $B$.
On the other $m$ vertices put both matrices on a backward cycle,
\[
          A_{i,i-1}=a_i,\qquad B_{i,i-1}=b_i
           \qquad (i\in\mathbb Z/m).
\]
We read indices on this cycle modulo $m$. With independent
weights and generic passive data we can prescribe every matrix
in Lemma~\ref{lem:zero-block}, including the case $k=0$.
Indeed $C_{i,i+2}$ supplies a single diagonal coordinate
by the unique closed order, and its position in that order gives
the same translation of indices for every $i$. Each path is a
triangle. For an isolated vertex $*$ the entries $C_{*,i}$ and
$C_{i,*}$ supply just $(*,i-2)$ and $(i+2,*)$, respectively, by
orders starting and ending with $C$. Each path has four distinct
vertices, and competing orders have distinct weight monomials.
Thus these are independent weighted permutations. Set all other
entries of $C$ to zero.

Take one isolated vertex per nonsingleton Jordan block.
Then $m\ge\lceil n/2\rceil$, so this suffices from size five on.
In size four the only obstruction is two blocks of size two.
If their eigenvalues differ, their sum is cyclic and one isolated
vertex suffices.

It remains to realize two copies of $J_2(\lambda)$. Indeed,
for $t_0t_2\ne0$ the matrix $T=t_0E_{01}+t_2E_{23}$ satisfies
$T^2=0$ and $\rank T=2$, so $\lambda I+T$ has precisely this
Jordan form. On the full
four-cycle indexed from $0$, set $b_i=1$ and keep $a_i\ne0$.
The diagonal remains arbitrary. To obtain the two Jordan blocks,
we need exactly two opposite nonzero entries on the forward band.
Put $c_i=C_{i,i+3}$. These entries affect only that band, where
\[
 t_i=f_{i,i+1}=F_i c_i+M_i c_{i-1}+G_i c_{i-2}.
\]
All paths visit four distinct vertices. Suppressing the
dependence of the passive coefficients on $i$, we have
\[
 \begin{aligned}
 F_i &= f_{CAB}a_{i-1}+f_{CBA}a_{i-2},\\
 M_i &= f_{ACB}a_i+f_{BCA}a_{i+2},\\
 G_i &= f_{ABC}a_i+f_{BAC}a_{i-1}.
 \end{aligned}
\]
Each displayed coefficient is nonzero precisely when its
order is open. In particular $F_i$ and $G_i$ are nonzero
linear forms. The entries $C_{i,i+2}$ controlling the
diagonal are disjoint from the entries $c_j=C_{j,j+3}$.

If zero or two open words have $C$ in the middle, we can
choose nonzero $a_1,a_3$ with $M_1=0$. A generic nonzero $a_2$
then makes $F_0G_2\ne0$. Setting $c_0=1$ and all other $c_i=0$
gives precisely the required entries $t_0,t_2$.

Otherwise, after exchanging $A,B$ if necessary, only $ACB$ has
$C$ in the middle. Thus $M_i$ is a nonzero multiple of $a_i$.
Solve $t_1=t_3=0$ for $c_0,c_2$. The coefficient of $c_1$ in
$t_0$ becomes
\[
             -\frac{F_0F_1}{M_1}-\frac{G_0G_3}{M_3}\ne0.
\]
Indeed, multiplying by $M_1M_3$ and extracting the constant
term in $a_1$ gives $-F_0F_1M_3$. This is nonzero since $F_0,F_1$
are nonzero forms in $(a_3,a_2),(a_0,a_3)$, respectively, and
$M_3$ is a nonzero multiple of $a_3$. This coefficient test
does not require a zero cycle weight in the construction. Translating
by two shows that $t_2$ is also a nonzero linear form on this
kernel for generic weights. Choose $c_1,c_3$ with $t_0t_2\ne0$.
In either case the diagonal $\lambda I$ now gives the two desired
Jordan blocks.
\end{proof}

When several orders close, we return to the row construction,
this time retaining the core diagonal as well. Choose a letter
$X$ that starts some open word and ends some open word. Put
$x_i=X_{0i}$ on the root row and $Y=(y_{ij}),Z=(z_{ij})$ in the
hollow core of size $m=n-1$. The value $N$ lies in the root row.
As in the construction before Proposition~\ref{prop:reversed-active-orders}, forward shifts show
that $N\ne0$ generically and that the root row and column of $dX$
control both borders independently. It remains to prescribe the
$m^2$ core coordinates and, for a chart with nonzero trace,
the trace. We call the map to these coordinates the \emph{core
projection}. We use the following columns of the differential.
\[
 h_i=H_{i0}=[E_{i0},N],\quad u_i=dY_{i0},\quad v_i=dZ_{i0},
 \quad p_{ij}=dX_{ij}\quad (i,j\text{ in the core},\ i\ne j).
\]
As in Lemma~\ref{lem:rho}, conjugation gives a particularly
simple column. On the core, $h_i$ copies $N$ to row $i$.
The column $u_i$ uses walks
$(i,0,k,j)$ of $YXZ$ and $(r,i,0,j)$ of $ZYX$. For $v_i$
interchange $Y,Z$. The $p_{ij}$ simply insert the edge $ij$
in the chosen order.
In particular, on a three-vertex core, if $C_W$ denotes the
coefficient for the active order $W$, then
\[
\begin{aligned}
 (u_i)_{rs}
  &=\delta_{ri}\sum_k C_{YXZ}(i,0,k,s)x_k z_{ks}
    + C_{ZYX}(r,i,0,s)z_{ri}x_s,\\
 (v_i)_{rs}
  &=\delta_{ri}\sum_k C_{ZXY}(i,0,k,s)x_k y_{ks}
    + C_{YZX}(r,i,0,s)y_{ri}x_s.
\end{aligned}
\]
Terms with a loop are omitted. The formulas hold on larger
cores as well. The root row and column of $dX$ have zero
output on the core and at $00$, so clearing the borders
preserves the core projection.

The next lemma reduces the rank calculation to a core of size
three by adjoining a sink, a vertex with no outgoing edge.

\begin{lemma}\label{lem:sink-step}
Suppose $XYZ$ is open, some open word ends in $X$, and either
$ZXY$ is open or $YXZ$ is open and does not close. Surjectivity
of the generic core projection passes from $m\ge3$ to $m+1$.
\end{lemma}
\begin{proof}

Use the core coordinates and, when required, the root entry
$H_{00}=\tr H-\tr H_{\rm core}$ (with $0$ denoting the root).
Adjoin a sink $w$ with the single incoming edge $Z_{iw}=t$.
Order the outputs by the new row, the old projection and the new
column with $ww$ omitted. Old variations vanish on the new row
and preserve the old differential. The $p_{sw}$ affect only the
last group. By block elimination it suffices to treat the two
new borders separately.

On independently weighted old forward shifts
$Y_{s,s+1}=a_s$, $Z_{s,s+1}=b_s$, the new column is a
weighted permutation: $p_{sw}$ supplies $(s-2,w)$. In the new
row, $p_{ws}$ supplies $(w,s+2)$ by an open walk. Only
$p_{w,i-1}$ can also reach $ww$, with coefficient
$\rho a_{i-1}t$, where $\rho$ is the closure coefficient of
$XYZ$ there. We need only one more column:
\begin{center}
\begin{tabular}{lll}
\toprule
Condition & Extra column & New pivot \\
\midrule
$\rho=0$ & $h_w$ & $ww$, by the walk $(0,i-1,i,w)$\\
$\rho\ne0$, $ZXY$ open & $v_w$ & $(w,i+1)$, by $(w,0,i,i+1)$\\
$\rho\ne0$, $YXZ$ open without closure & $u_w$ &
$(w,i+1)$, by $(w,0,i,i+1)$\\
\bottomrule
\end{tabular}
\end{center}
In the last two cases the extra column has zero $ww$ entry:
varying $Z$ replaces the only incoming edge, and in the $YXZ$
case the triangle coefficient vanishes by hypothesis. Thus
$p_{w,i-1}$ and the extra column give a nonsingular two-by-two
system on $ww,(w,i+1)$. In the first case the extra column
directly gives the missing diagonal pivot. These tests of the
new blocks do not require a special form for the old minor.
Indeed the old minor pulls back along the projection forgetting
$w$. The row and column minors are nonzero polynomials on the
same affine parameter space by the shift tests. Their product
with the old minor is therefore nonzero.
\end{proof}

\begin{lemma}\label{thm:at-least-five}
The image assertion holds for five or six open orders.
\end{lemma}
\begin{proof}
By Lemma~\ref{thm:six-closure-free} some word may be assumed to
close. At most one word is absent. Hence one of the disjoint
pairs $\{XYZ,ZXY\}$ and $\{XZY,YXZ\}$ survives, as does a word
ending in $X$. By Lemma~\ref{lem:sink-step} and Corollary~\ref{cert}
it suffices to treat a three-vertex core.

We use the same determinant for both targets.
When the chart has nonzero trace, let $\alpha,\beta$ denote the
cyclic trace sums starting at $XYZ,XZY$. Thus $\alpha(i,j,k)$
sums the coefficients
on $ijki,jkij,kijk$ in the three respective rotations, with
a missing rotation contributing zero. If $f$ is traceless,
choose one orientation containing a closing word. Form an
auxiliary polynomial by summing its triangle monomials with
coefficient one, once each. For instance, for the $XYZ$
orientation it is $\sum_{i,j,k\ {\rm distinct}} X_{ij}Y_{jk}Z_{ki}$,
where the root is included among the vertices. Use its
differential on the $u,v,p$ columns and put zero on $h_i$.
Write $\alpha,\beta$ for the assigned coefficients in this case.
In either case let $T$ denote the extra row and $M$ the nine
actual core rows. A nonzero minor of order ten gives
\[
          10=\rank\binom{M}{T}\le \rank M+1
\]
and so $\rank M=9$. For traceless $f$ this is all we need.
The auxiliary row is used only in this determinant. In both
cases we can relabel so that $\alpha\ne0$.

In each expansion the listed background entries are independent
and all other entries vanish. We suppress path coefficients on
products of weights. Once a block has been factored out, we may
specialize the remaining factor further. For a root row, the
entries of $T$ are
\[
\begin{aligned}
 T(h_i)&=0,&
 T(u_i)&=\sum_k\beta(0,k,i)x_k z_{ki},&
 T(v_i)&=\sum_k\alpha(0,k,i)x_k y_{ki}, 
\end{aligned}
\]
\[
 T(p_{ij})=\sum_k\big(\alpha(i,j,k)y_{jk}z_{ki}
                      +\beta(i,j,k)z_{jk}y_{ki}\big),
\]
again omitting terms with repeated triangle vertices.

To decide which specialization to use, let $F_W,L_W$ indicate
the presence of the first and last returns of $W$. Here $C_W$
indicates whether $W$ closes. The following six cases suffice.
\[
\begin{array}{ccl}
 &\text{missing word}&\text{condition}\\\hline
 A&-&\text{both returns of every rotation of }XYZ\\
 B&-&\neg L_{XYZ}\\
 C&YZX&C_{XYZ}\\
 D&ZYX&F_{XYZ}\\
 E&XZY&\beta=0,\quad\neg L_{YZX},\quad C_{YZX}\\
 F&XZY&\beta=0,\quad\neg L_{YZX},\quad\neg C_{YZX}
\end{array}
\]
With all six words open, either A applies or cyclic renaming
and reversal with $X,Z$ exchanged move a missing return in the
first orientation to $L_{XYZ}$, giving B. For five words, if
the missing word belongs to an orientation
with nonzero assigned or actual sum, name it $YZX$. At least
one other rotation then closes by the choice of that sum.
Reversal with $X,Y$ exchanged fixes this word and interchanges
the other rotations, giving C. Otherwise take $XZY$ missing.
If $L_{YZX}$ occurs, reverse the words and rename the letters
to send the reversed $YZX$ to $XYZ$. Its opposite becomes
$ZYX$, giving D. This leaves E and F.

\paragraph{The coupled blocks in cases A and D.}
A walk $r_0r_1r_2r_3$ contributes to $r_0r_3$. For $h_i$, copy
the root walk to row $i$. Only the indicated entries are free.
Order the coupled block first and the scalar rows as listed.
The last column records contributions from earlier blocks,
so the determinant is the product of the diagonal determinants.
\[
\begin{array}{c|ccc}
 &x&y&z\\\hline
 A&3&12,31,32&12,13,21\\
 D&2,3&12,21,31&12,13,23
\end{array}
\]

In A the rows $(21,22)$ and columns $(v_2,h_2)$ form the first
block. The two determinant products have weights
\[
 \underbrace{(x_3y_{31})(x_3y_{31}z_{12})}
 _{\text{walks }2031,0312}
 \quad\text{and}\quad
 \underbrace{(x_3y_{32}z_{21})(x_3y_{32})}
 _{\text{walks }0321,2032}.
\]
The first uses two open walks and the weights are distinct.
Thus these two equations can be solved together. Solve the
remaining eight one at a time.

In D use rows $(32,33,T)$ and columns $(v_1,h_3,p_{23})$.
Within this block $z_{13}$ occurs only at $(33,h_3)$; that entry
contains $x_2y_{21}z_{13}$ and may contain $x_3y_{31}z_{13}$.
Write $\doteq$ for equality up to a nonzero path coefficient.
The cofactor of $(33,h_3)$ has the form
\[
 \det\begin{pmatrix}
 (v_1)_{32}&0\\ T(v_1)&T(p_{23})
 \end{pmatrix}
 = (v_1)_{32}T(p_{23})
 \doteq (y_{31}x_2)(y_{31}z_{12}),
\]
from walks $3102,2312$. The latter uses $\alpha$. Therefore
$[x_2^2y_{31}^2y_{21}z_{12}z_{13}]$ of the block determinant
is nonzero (the other $z_{13}$ term uses $x_3$).

\begingroup
\small\setlength{\arraycolsep}{3.5pt}
\[
\begin{array}{c|cccl}
 &\text{row}&\text{pivot}&\text{walk}&\text{earlier columns}\\\hline
 A&23&u_1&2103&h_2\\
 &T&v_1&0310&v_2\\
 &11&h_1&0321&v_1\\
 &12&p_{31}&1312&h_1,v_1\\
 &13&u_2&1203&h_1,v_2\\
 &33&h_3&0313&v_1,v_2\\
 &31&v_3&3031&p_{31},h_3\\
 &32&p_{32}&3132&p_{31},v_3,h_3\\\hline
 D&11&h_1&0231&v_1,p_{23}\\
 &22&h_2&0312&v_1,p_{23}\\
 &23&p_{21}&2123&h_2,v_1,p_{23}\\
 &21&v_2&2031&h_2,p_{21}\\
 &12&p_{13}&1312&h_1,v_2,p_{21}\\
 &13&u_1&1023&h_1,p_{13},v_2,p_{21}\\
 &31&v_3&3021&p_{21},h_3
\end{array}
\]
\endgroup
The initial rows in A use only $v_2,h_2$; those in D use only
$v_1,h_3,p_{23}$. The displayed scalar walks have nonzero
coefficients: besides open walks and the trace sum, A uses
$F_{ZXY},L_{XYZ},F_{YZX}$ and D uses $F_{XYZ}$.
In A the other term at $(32,p_{32})$ uses $z_{21}y_{12}$,
not $y_{31}z_{13}$. In D any additional scalar-pivot term
uses the other one of $x_2y_{21}$ and $x_3y_{31}$.
Each scalar factor is therefore nonzero. No further
specialization is used in these two cases.

\paragraph{Cases B, C, E and F: successive pivots.}
Retain only the entries in the next table. An instruction $j:w$
sets $w=0$ in the remaining minor \emph{after} removing $j$
pivots.
\[
\begin{array}{c|ccc|l}
 &x&y&z&\text{specializations}\\\hline
 B&1,2,3&13,23&12,31,32&5:z_{12},\ 6:y_{13},\ 7:x_3\\
 C&1,2,3&13,23,31&12,21,31&1:x_3,\ 4:x_1\\
 E&1,2&13,21,23,32&13,31&5:y_{21},\ 8:x_2\\
 F&1,2&13,21,23,32&13,31,32&1:(y_{13},z_{32}),\ 7:y_{21}
\end{array}
\]

Here is the principle behind the table. Draw a bipartite graph:
one side is the output positions, the other the input
variations, and an edge means that a walk can contribute.
A vertex of degree one forces its incident edge in every
determinant matching. Remove its row and column and repeat.
For instance, after fixing a column, a walk may show that
only row $13$ can be reached; then the other nine rows need
not be expanded along that column. The graph detects forced
positions, not nonvanishing of their coefficients. For that
second check we name one walk and its weight. When more than
one term has the same weight, the sum must be checked.
At a forced position $(r,c)$ in the current minor $K$, write
\[
 \det K=(-1)^{r+c}K_{rc}\det K_{\widehat r,\widehat c}.
\]
Once $K_{rc}\ne0$ in the polynomial ring, we may test the second
factor even at a specialization that kills the first. We may also
extract a coefficient from the second factor alone. For a matrix $K(t)$, put
\[
 K'_{ij}=t^{a_i+b_j}K_{ij},\qquad
 e=-\sum a_i-\sum b_j.
\]
Whenever $K'$ has polynomial entries,
$[t^e]\det K=\det K'(0)$, by row and column scaling.
We use this rule twice, with all unlisted exponents zero.
\[
\begin{array}{c|c|c|c|c|c}
 &\text{pivots removed}&t&a_i&b_j&e\\\hline
 B&2&z_{31}&+1:\ 12&-1:\ p_{12},u_1,h_1&2\\
 C&0&z_{12}&-1:\ 12,22,32&+1:\ u_1&2
\end{array}
\]
For instance the surviving entries in the scaled determinant
in B come from weight degree
$\mathbf1_{c\in\{p_{12},u_1,h_1\}}-\mathbf1_{r=12}$ in $z_{31}$
at position $(r,c)$, with negative degrees absent. In C use
$\mathbf1_{r\in\{12,22,32\}}-\mathbf1_{c=u_1}$ in $z_{12}$.
In B, outside row $12$ each remaining term of the three columns
contains $z_{31}$. The possible walks $1232,0232$ in row $12$
are excluded by $\neg L_{XYZ}$. After six pivots and $y_{13}=0$,
only $u_1$ can fill that row. In C every walk ending at $2$ outside
$u_1$ uses $z_{12}$, since $YZX$ is absent. Thus both scalings are
polynomial. In F, after four pivots only $v_2,v_3$ depend on $x_1$,
each linearly. Take $[x_1]$ in both columns to obtain $[x_1^2]$
of the remaining determinant.
Read down the column for the chosen case. A superscript specifies
the output row; the walk specifies the nonzero term. An underline
means the row can use only that column. Otherwise the column can
reach only that row. Delete both before continuing.
\begingroup
\small\setlength{\arraycolsep}{4.8pt}\renewcommand{\arraystretch}{1.20}
\[
\begin{array}{c|*{4}{lc}}
 &\multicolumn{2}{c}{B}&\multicolumn{2}{c}{C}
 &\multicolumn{2}{c}{E}&\multicolumn{2}{c}{F}\\\hline
 1 & v_2^{23}&2013 & \underline{h_1^{12}}&0312 & u_2^{23}&2013 & \underline{h_2^{22}}&0132\\
 2 & v_1^{13}&1023 & \underline{p_{12}^{11}}&1231 & \underline{u_1^{32}}&3102 & \underline{u_3^{12}}&1302\\
 3 & \underline{v_3^{21}}&2301 & \underline{v_3^T}&0130 & h_2^{21}&0231 & u_2^{23}&2013\\
 4 & u_3^{32}&3012 & v_2^{23}&2013 & v_2^{31}&3201 & \underline{u_1^{32}}&3102\\
 5 & h_3^{33}&0123 & p_{23}^{22}&2312 & h_3^{33}&0213 & v_3^{21}&2301\\
 6 & h_2^{22}&0132 & v_1^{13}&1023 & v_1^{13}&1023 & v_2^{31}&3201\\
 7 & \underline{u_1^{12}}&1032 & u_3^{31}&3021 & h_1^{11}&0231 & h_3^{33}&0213\\
 8 & \underline{p_{12}^T}&1231 & u_1^{32}&3102 & u_3^{12}&1302 & \underline{p_{12}^T}&1231\\
 9 & u_2^{31}&3201 & h_3^{33}&0213 & \underline{p_{12}^{22}}&2312 & v_1^{13}&1023\\
 10 & h_1^{11}&0231 & h_2^{21}&0231 & v_3^T&0130 & h_1^{11}&0231
\end{array}
\]
\endgroup
For $h_i$ read the root walk in row $i$. Each $T$ pivot uses
$\alpha$. Apart from $T$ the only repeated vertices required
are $C_{XYZ}$ in C and $C_{YZX}$ in E.
To check a pivot, fix its varied edge and follow the other two
edges in the prescribed support, omitting previously deleted rows
and columns. The indicated walk survives even if all optional
returns vanish. Within its entry the weights determine the walk,
with cyclic rotations summed in $T$. Thus each successive pivot
is nonzero. This argument requires uniqueness only in the reduced
entry at each step.

Thus the nine core rows are independent, with the genuine trace
row independent when required. The sink step completes the proof.
\end{proof}

With four open words, the relative positions of the two missing
words determine the calculation.

\begin{lemma}\label{thm:four-open}
The image assertion holds for four open orders.
\end{lemma}
\begin{proof}
By Lemma~\ref{thm:six-closure-free} and Theorem~\ref{thm:one-closure}
at least two orders may be assumed to close. Write the missing
orders as $w,w\sigma$, where $1\ne\sigma\in S_3$ permutes positions.
There are three cases.
\[
 \begin{array}{c|ccc}
 \sigma &(123),(132)&(13)&(12),(23)\\ \hline
 \text{relation}&\text{rotation}&\text{reversal}&\text{common end}.
 \end{array}
\]
Consider first the cases of missing rotations or reverses.
Lemma~\ref{lem:sink-step} applies with $Y,Z$ exchanged, since
$XZY,YXZ$ are open and some open word ends in $X$. We need
only treat the three-vertex core or apply the independent
Lemma~\ref{thm:traceful-cycles} below.
Take the nine columns $h_i,u_i,v_i$ and the extra column $p_{12}$.
Use the row $T$ and conventions of Lemma~\ref{thm:at-least-five},
choosing the auxiliary orientation as specified below when the
polynomial is traceless. The three backgrounds share the entries
\[
      x_1,x_3,\quad y_{23},y_{31},\quad z_{12},z_{32}.
\]
Suppose the missing words are the rotations $XYZ,YZX$.
Then $\alpha$ is just the triangle coefficient of $ZXY$ up to
rotation. If $ZXY$ closes, add $y_{12},z_{23},z_{31}$.
Only the three $h_i$ and $p_{12}$ involve $y_{23}$.
Taking its coefficient in each of these columns extracts
$[y_{23}^4]$ of the determinant. In the preceding notation
the successive pivots are
\[
 h_3^{33},p_{12}^T,\ u_1^{12},v_1^{11},\ v_3^{32},v_2^{22},
 u_3^{21},u_2^{31},h_2^{23},h_1^{13}.
\]
Set $z_{31}=0$ after the second and $x_3=0$ after the fourth
pivot. The $v_1,v_2$ pivots use the closures $1031,2012$,
the $h_i$ copy $0123$, and $T$ uses $1231$.

In the order just given, one surviving walk per pivot is
\[
 0123,\ 1231,\ 1032,\ 1031,\ 3012,\ 2012,\
 2301,\ 3201,\ 0123,\ 0123.
\]
The open terms $0123$ in $h_3$ and $1032$ in $u_1$ cannot
cancel against the possible returns $0323,1012$, respectively,
since the weights differ. In particular we set $x_3=0$ only
after removing $u_1,v_1$.

If $ZXY$ does not close, take $\alpha=0,\beta\ne0$, using the
auxiliary row if necessary. Add $x_2,y_{12},y_{13},y_{32},z_{13},z_{23}$
to the common entries.
The columns $h_1,u_1,v_1$ use only $11,12,13$, since no $Z$
edge enters $1$. Only $h_1$ reaches $11$, with distinct weights $x_2z_{23}y_{31}$
for $0231$ and $x_1z_{13}y_{31}$ for the possible return $0131$.
In the remaining two-by-two minor $y_{23}$ occurs only at $13$ of
$v_1$, opposite $1032$ in $u_1$. In the complementary minor put
$x_2=x_3=0$. Columns $v_2,v_3$ now give just $23,32$.
Divide $h_2$ by $z_{13}$, which divides its remaining
entries $21,22$, and set $z_{13}=0$. Now $u_3$ gives only $21$,
row $31$ forces $u_2$, and $T$ takes $p_{12}$ by $1231$.
The two $h$ pivots use $0132,0123$.
For clarity the initial three-column determinant factors as
$(h_1)_{11}$ times the minor of $u_1,v_1$ on $12,13$.
The coefficient of $y_{23}$ in that minor is, up to sign,
$C_{ZXY}(1023)x_2(u_1)_{12}$, and
$[x_3z_{32}](u_1)_{12}=C_{YXZ}(1032)\ne0$.
More explicitly, after deleting the first five rows and columns
by the indicated pivots, dividing $h_2$ and setting $z_{13}=0$,
the remaining pattern is
\[
\begin{array}{c|ccccc}
 &u_3&u_2&h_2&h_3&p_{12}\\\hline
 21&+&0&*&0&0\\
 31&0&+&0&0&0\\
 22&0&*&+&0&*\\
 33&0&0&0&+&*\\
 T &0&*&0&0&+
\end{array}
\]
Here $+$ means a nonzero polynomial and $*$ allows zero.
Expanding in column $u_3$ and row $31$ leaves a triangular matrix.

Now suppose the missing words are the reverses $XYZ,ZYX$.
If two rotations close, apply Lemma~\ref{thm:traceful-cycles}
with $(A,B,C)=(X,Z,Y)$ or $(Z,X,Y)$. Otherwise, by reversal
and relabeling we may assume that $ZXY$ closes and $YZX$ does
not. Add $y_{32},z_{13},z_{31}$ to the common entries.
This time rows $11,12,13$ use only $h_1,u_1,v_1$.
Setting $y_{32}=z_{13}=z_{31}=0$ there forces
$v_1,u_1,h_1$ in that order by $1031,1032,0123$.
In the complementary minor put $x_3=y_{31}=z_{32}=0$.
Columns $v_3,v_2$ give only $21,31$. Rows $22,23$ now use only
$h_2,u_2$, with diagonal terms $0132,2013$ forced at $z_{12}=0$.
The specialization $z_{12}=0$ applies only to this two-row
factor. In the complementary block on $32,33,T$ set $z_{13}=0$,
keeping $z_{12}$.
Then $u_3,h_3,p_{12}$ give the three pivots by $3012,0123,1231$.
In fact the block on rows $22,23$ and columns $h_2,u_2$
has weights
\[
 \begin{pmatrix}
 x_1 z_{13}y_{32}& x_1 z_{12}\\
 x_1 z_{12}y_{23}& x_1 z_{13}
 \end{pmatrix}
\]
with individual path coefficients, the upper right possibly
zero. Thus its $z_{12}$-constant term is the product of the
two open terms. The two specializations are compatible because after removing
$v_3,v_2$ the rows $22,23$ are supported on $h_2,u_2$ alone.
The determinant therefore factors before either specialization.

It remains to treat two missing words with a common initial
or final letter. Arrange the open words as
$P=XYZ,Q=XZY,R=ZXY,S=ZYX$. The pairs of rotations are $P,R$
and $Q,S$, exchanged by swapping $X,Z$. We will also need this
calculation for three open words of which only two rotations
close. If those three words have at most two initial letters,
view them as a subset of the four listed words. After exchanging
$X,Z$ if necessary, the omitted word is $Q$ with $P,R$ closing, or $P$ with $Q,S$ closing.
Thus $R,S$ stay open. Lemma~\ref{lem:sink-step} applies directly
or, when $P$ is missing, by its alternative with $Y,Z$ exchanged.
Indeed the original $R=ZXY$ then plays the role of $YXZ$,
which is open and does not close.

Take the root to be $*$ and use a three-cycle in the core.
Set $X_{*j}=x_j$, $Y_{j,j+1}=a_j$ and $Z_{j,j+1}=b_j$.
The entry $N_{*,j+2}$ equals $x_j h_j$, where $h_j$ now denotes
a scalar coefficient,
\[
 h_j=P(*,j,j+1,j+2)a_j b_{j+1}+Q(*,j,j+1,j+2)b_j a_{j+1}\ne0.
\]
The three variations $H_{i*},dY_{i+1,*}/b_i,dZ_{i,*}$
affect only row $i$ of the core. To compute their contributions,
number $i,i+1,i+2$ locally as $0,1,2$, and put
$s_j=S(0,1,*,j)$, $r_j=R(0,*,j-1,j)$,
$p=P(*,2,0,*)$, $q=Q(*,0,1,*)$.
Their entries in the three core positions and the root diagonal
position $**$ are given, respectively, by
\[
 M_i=\begin{pmatrix}
 h_1 x_1&s_0 x_0&r_0 a_2 x_2\\
 h_2 x_2&s_1 x_1&r_1 a_0 x_0\\
 h_0 x_0&s_2 x_2&r_2 a_1 x_1
 \end{pmatrix},\qquad T_i=(-h_1x_1,qx_0,pa_2x_2).
\]
In particular, $s_2,r_2$ come from open paths. Let $D_i=\det M_i$
and let $N_i$ be the determinant obtained by replacing the first
row of $M_i$ by $T_i$. In both determinants the only possible
monomials in $x$ are $x_0x_1x_2$ and the three cubes. The cube
coefficients are
\[
\begin{array}{c|ccc}
 &x_0^3&x_1^3&x_2^3\\\hline
 D_i&s_0r_1a_0h_0&s_1r_2a_1h_1&r_0s_2a_2h_2\\
 N_i&qr_1a_0h_0&-s_1r_2a_1h_1&ps_2a_2h_2.
\end{array}
\]
For the mixed term the coefficient in $D_i$ is
\[
 -(h_1r_1a_0s_2+h_2s_0r_2a_1+h_0s_1r_0a_2).
\]
In $N_i$ replace $(h_1,s_0,r_0)$ by $(-h_1,q,p)$.
The nonzero tests for $D_i$ are
\[
\begin{array}{l|l}
 r_0\ne0 & [x_2^3]D_i\\
 r_0=0,\ s_0\ne0,\ r_1\ne0 & [x_0^3]D_i\\
 r_0=0,\ s_0\ne0,\ s_1\ne0 & [x_1^3]D_i\\
 r_0=r_1=s_1=0,\ s_0\ne0
   &[x_0x_1x_2]D_i=-h_2s_0r_2a_1.
\end{array}
\]
Here the root-row coefficients $h_i$ and the open coefficients
$r_2,s_2$ are nonzero. Hence a closure of $R$ or $S$ gives
$D_i\ne0$. Use the same test with $(r_0,s_0,h_1)$ replaced
by $(p,q,-h_1)$ for $N_i$ if $P$ or $Q$ closes.
If $f$ is traceless, at least one pair of rotations closes
together. In this construction each such pair meets $\{R,S\}$;
the three blocks $M_i$ then give all nine core coordinates.

For a chart with nonzero trace we also need the root diagonal
entry. Returning to global indices, the variations $dX_{j,j+1}$
affect only the core diagonal. Dividing their columns by
$a_{j+1}b_{j+2}$ gives a matrix $W$ with columns
\[
 U_j+z_jV_j,\quad U_j=P_j e_j+R_j e_{j-1},\quad
 V_j=Q_j e_j+S_j e_{j+1},\quad
 z_j=\frac{b_{j+1}a_{j+2}}{a_{j+1}b_{j+2}} ,
\]
where $P_j=P(j,j+1,j+2,j)$, $R_j=R(j-1,j,j+1,j-1)$,
$Q_j=Q(j,j+1,j+2,j)$ and $S_j=S(j+1,j+2,j,j+1)$. 
These four coefficients refer to the same edge of $X$.
As the nonzero weights vary, the $z_j$ fill the torus $\prod z_j=1$.
If only $R,S$ close, exchange $X,Z$ before the construction so
that only $P,Q$ close. When only $P,Q$ close, $W$ is diagonal
and generically invertible. If three orders close, arrange that
$P,R$ close.
Put $w_j=P_j+z_j Q_j$. The six permutations give
\[
 \det W=\prod_j w_j+\prod_j R_j+\prod_j(z_jS_j)
              -\sum_j z_j S_j R_{j+1}w_{j+2}.
\]
On $\prod z_j=1$ only the empty and full square-free products
coincide. The isolated coefficients are as follows.
\[
 \begin{array}{c|c|c}
 \text{third closure}&\text{monomial}&\text{coefficient}\\ \hline
 Q&z_{j+1}z_{j+2}&P_j Q_{j+1}Q_{j+2}\\
 S&z_j&-S_jR_{j+1}P_{j+2}
 \end{array}
\]
Both cases give $\rank W=3$ generically, so $W$ supplies the core diagonal.
To fill the other seven coordinates, choose one index $i$ and
retain all three columns of $M_i$ on its two off-diagonal rows
and the $**$ row. The determinant is $N_i\ne0$ up to sign.
For each other index $j$, the condition $N_j\ne0$ gives a
nonsingular two-column minor on the two off-diagonal rows.
These minors together give the required seven directions.

In every remaining case all $D_i,N_i$ are nonzero. Work over
the field of rational functions in the passive data and the $a,b$
weights. Put $M=\diag(M_0,M_1,M_2)$ and $T=(T_0,T_1,T_2)$. Let $J_0$
insert three coordinates into the core diagonal. By Cramer's rule
$TM^{-1}J_0=\gamma=(N_i/D_i)_i$. Block elimination gives
\[
 \rank\begin{pmatrix} M&J_0W\\T&0\end{pmatrix}
 =9+\rank(\gamma W).
\]
Thus failure of full rank forces $\gamma W=0$ identically in $x$.
Since two independent $U$ or two independent $V$ columns occur
and any two $z_j$ vary freely, $W$ has rank at least two. Under
the failure assumption its left kernel is a line independent of
$x$. Hence each ratio $\gamma_i/\gamma_j$ is independent of $x$.
Let $m=(x_0^3,x_1^3,x_2^3,x_0x_1x_2)$. The ten products
$m_am_b$ with $a\le b$ have distinct exponent vectors.
Consequently substitution $t\mapsto m$ is injective on quadrics.
Lift $N_i,D_i$ to linear forms in $t$. Then
\[
 N_iD_j=(\gamma_i/\gamma_j)N_jD_i.
\]
If $N_i,D_i$ are independent for one $i$, they are coprime, forcing
$N_j\in K' N_i$ and $D_j\in K' D_i$ for every $j$, where $K'$ is
the coefficient field above. Otherwise all $\gamma_i$ are constant
in $x$. Only degree two is used here, since $m_1m_2m_3=m_4^3$
when the four coordinates are numbered from one.
Suppose only $P,S$ close. The last cube occurs in $N_i$ and is
absent from $D_i$, so $\gamma_i$ cannot be constant in $x$.
But the first cube is absent from $N_i$. As the last local cube
ranges over all three global cubes, the numerators cannot be
proportional either. If only $Q,R$ close, interchange numerator
and denominator.

In the remaining cases we may arrange that $P,R$ have nonzero
cyclic sum, except when $P$ is missing, in which case
$Q,S$ have nonzero cyclic sum. For the four-word support
one can exchange the pairs by swapping $X,Z$.

Suppose first that the fractions are constant in $x$. If $P$ is
present, comparing the coefficients of the last cube gives
$\gamma_i=\lambda(d_*,d_{i-1},d_i)$, where $d_j$ denotes the
passive data at vertex $j$ and
$\lambda(x,y,z)=P(x,y,z,x)/R(z,x,y,z)$. The $\gamma_i$ now
depend only on the passive data. We may therefore separate the
$U_j$ term in $\gamma W=0$, obtaining
\[
 \lambda(x,z,w)\lambda(w,y,z)=-\lambda(x,y,z).
\]
When $P$ is missing, the middle cube would force $\gamma_i=-1$
for every $i$, contradicting the nonzero cyclic sum. In its absence
the first cube or the mixed term gives
$\gamma_i=\lambda(d_*,d_i,d_{i+1})$ with
$\lambda(x,y,z)=Q(x,y,z,x)/S(y,z,x,y)$. Separating the $V_j$
term gives $\lambda(x,y,z)\lambda(y,z,w)=-\lambda(x,z,w)$.
In the first identity put $\mu(x,y,z)=-\lambda(x,z,y)$,
and in the second put $\mu=-\lambda$. Both give
\[
 \mu(x,y,z)\mu(y,z,w)=\mu(x,z,w).
\]
Multiply by $\mu(z,w,t)$ and group the three factors in two
ways to obtain $\mu(x,y,z)\mu(y,w,t)=\mu(x,w,t)$. Only the first
factor involves $z$, so $\mu$ is independent of its last argument.
Fixing a generic $z$ in $\mu(x,y)\mu(y,z)=\mu(x,z)$ gives
$\mu(x,y)=A(x)/A(y)$ for some nonzero rational function $A$.
Adding a scalar matrix to each passive input leaves every path
coefficient unchanged by properness. Thus $A(x+t)/A(x)$
is independent of $x$. Writing
$A$ as a quotient and comparing the highest homogeneous
parts in $x$ shows that this ratio equals one. Thus $A$
is constant and $\lambda=-1$, contradicting the nonzero
cyclic sum.

Suppose that the fractions vary with $x$. Then $P$ cannot
be missing. Otherwise $D_i,N_i$ both lack the last cube and have
the same cube support. If no cube occurs, both are multiples of
the mixed term. If a cube occurs, rotating the indices contradicts
proportionality. With $P,R$ closing, the last cube occurs, so
proportionality forces all three cubes to occur in every numerator
and denominator. Thus all four words close and $r_1s_1\ne0$.
Write $D_i=c_iD_0$ globally. Each global cube
$x_j^3$ has a common factor $a_j h_j$ in its coefficients, so
$c_i$ uses only passive data. Locally put $l_i=p/r_0,k_i=q/s_0$.
Comparing $\gamma_i/\gamma_{i+1}$ on the three cubes gives
\[
 k_i/l_{i+1}=-1/k_{i+1}=-l_i.
\]
If $k_i=l_i$ for every $i$, the first and last expressions
force $l_{i+1}=-1$ for every $i$, contrary to the nonzero
cyclic sum of $P,R$. Fix $j$ with $l_{j+1}\ne k_{j+1}$.
Let $E_i$ be the determinant obtained by replacing the second
row of $M_i$ by $T_i$. To obtain $x_0^2x_2$, take $h_0x_0$ in the bottom left
corner and the determinant of the first two rows on the last
two columns. This gives
\[
 [x_0^2x_2]E_i=(s_0p-r_0q)a_2h_0
              =(l_i-k_i)s_0r_0a_2h_0.
\]

We use one more column. The variation $dX_{j,j-1}$ gives
an output $M$ supported on displacement one. The second entry
of $T_i M_i^{-1}$ is $E_i/D_i$. Applying the same row elimination
to this column and multiplying by $D_0$ shows that failure requires
$\sum_i c_i^{-1}E_i M_{i,i+1}=0$. In orders $P,Q,R,S$ the
possible products in $M$
are respectively
\[
 a_{j-1}b_j,\quad b_{j-1}a_j,\quad b_{j-1}a_{j-1},
 \quad b_{j+1}a_{j-1}.
\]
Only the $S$ entry at $i=j+1$ involves $b_{j+1}$. It uses the
last return, nonzero since $s_1\ne0$. Each $E_i$ is linear in
the $b$'s, whereas all $c_i$ are passive. Fix $i=j+1$.
The local indices $0,1,2$ now stand for the global indices
$j+1,j-1,j$, respectively. The $S$ walk $0121$ has weight
$b_0a_1$, and $[b_0]h_0=Q(*,0,1,2)a_1$. In local notation the
coefficient of $b_0^2x_0^2x_2$ in the putative dependence is
\[
 c_i^{-1}(l_i-k_i)s_0r_0\, a_1^2 a_2\,
 Q(*,0,1,2) S(0,1,2,1)\ne0.
\]
This contradiction proves the last case.

In each case either the independent core projection or
Lemma~\ref{thm:traceful-cycles} supplies the image assertion.
\end{proof}

We finish the count of open orders by considering the remaining
pairs and triples.

\begin{lemma}\label{thm:mixed-open-orders}
The image assertion holds for one to three open orders.
\end{lemma}
\begin{proof}
By Lemma~\ref{thm:six-closure-free} and Theorem~\ref{thm:one-closure}
we may assume that at least two orders close. For two open orders
write $w,w\sigma$ as in Lemma~\ref{thm:four-open} and apply
\[
\begin{array}{c|ccc}
 \sigma &(12),(23)&(13)&(123),(132)\\ \hline
 &\text{Proposition~\ref{prop:common-active-endpoint}}
 &\text{Proposition~\ref{prop:reversed-active-orders}}
 &\text{Lemma~\ref{thm:traceful-cycles}}.
\end{array}
\]
Now take three open words, with both orientations represented.
If the closures lie in only one orientation, use the argument of
Lemma~\ref{thm:four-open} for missing words with a common end. Indeed the two rotations have distinct
initial and distinct final letters. The third word shares an
initial or a final letter with one of them (only its reverse can
share neither). After transposition if necessary at most two
initial letters occur.

If both orientations contain a closing word, choose one from each.
The two words agree in exactly one position. Vary the letter in
that position and put the other two on independently weighted
forward shifts around the $n$-cycle. Input displacement $d-2$
then gives output displacement $d$.
For $d=0$ every walk is a triangle and for $d=-1$ it visits four
distinct vertices. In either band the two chosen words use the
same column in each row, with a binomial weight. Indeed the frozen
edges start one step apart if consecutive, and $d-1$ steps apart
if separated, so their interchange gives distinct monomials.

The third word either vanishes on the band or uses a column shifted
by $s\in\{\pm1,\pm2\}$ from the first two. Reindex the columns
so that the binomial entries are diagonal. The shifted entries
are zero or monomials, so \eqref{eq:cycle-two-weight} is nonzero
on every orbit of $i\mapsto i+s$. Both bands are therefore onto
at common generic weights.
By
setting selected entries of the second band to zero, we cut its
cycle into chains and obtain any Jordan form. The chart has
nonzero trace since one orientation contains only one closing word.

The last possibility is that the three open words are cyclic
rotations. Write $P=XYZ,Q=YZX,R=ZXY$ and arrange by cyclic
renaming that $Q$ closes. With root $0$, take
\[
 X=\begin{pmatrix}0&x\\0&0\end{pmatrix},\quad
 Y=\begin{pmatrix}0&0\\a&Y'\end{pmatrix},\quad
 Z=\begin{pmatrix}0&b\\0&Z'\end{pmatrix},
\]
where $Y',Z'$ are hollow. No edge of $Z$ enters the root, so only
$P$ contributes to the value $N$, a root row. The root row and
column of $dX$ still give only the two respective borders, since
the root row of $Y$ vanishes. Take $a=b=0$ to test the border
determinants and $N\ne0$. Lemma~\ref{lem:sink-step} applies to
this family as well. Old variations give no new row. For example,
even in the enlarged family an old $dZ_{i0}$ creates no outgoing
edge at the sink. The new $dX_{sw}$ affects only the new column,
since it ends at the sink. We may again set $a=b=0$ to test
the two new blocks.

For the initial core take just the independent entries
\[
 x_1,x_2,\qquad y_{13},y_{20},y_{23},y_{30},\qquad
 z_{01},z_{31},z_{32}.
\]
Use $H_{i0},dZ_{i0}$ for $1\le i\le3$ and
$dX_{23},dX_{32},dX_{13}$ on the nine core rows.
If the chart has nonzero trace include the trace row and $dX_{12}$.
The only possible nonzero entries of $N$ are $01,02$.
The walks $0231,0132$ show that both are generically nonzero.

Successively remove $dZ_{10},dZ_{20},dX_{23},H_{20}$, each
confined at its turn to $13,23,21,22$, respectively, with open
terms $1023,2013,2301,0132$. Now $dX_{32},H_{30}$ use only
$31,32$. Their determinant contains the unique term
$y_{20}z_{01}x_1y_{13}z_{32}$ from $3201,0132$, since the
other matching requires $y_{23}$ from $3232$.
Remove this block and put $z_{32}=0$ in the remaining minor.
Then $H_{10}$ forces $11$ by $0231$.

Write $K$ for the last minor. On $12,33$ and $dZ_{30},dX_{13}$
its block $B$ is lower triangular. In path notation,
\[
 \det B=Q(1,3,0,2)Q(3,0,1,3)\,y_{13}x_2y_{30}z_{01}\ne0.
\]
The first factor uses an open path, the second the closure of $Q$.
If we include the trace and $dX_{12}$, only their intersection
contains $y_{20}$, since the rotations of $1201$ end on
$11,22,00$. Thus, with these last row and column appended,
\[
 [y_{20}]\det K=\alpha(1,2,0)z_{01}\det B\ne0.
\]
Thus the core projection is onto in either case. Induction and
Corollary~\ref{cert} finish the proof.
\end{proof}

We return to the two closing rotations in
Lemma~\ref{thm:mixed-open-orders}. Suitable shifts allow us to
solve for the third matrix one band at a time.

\begin{lemma}\label{thm:traceful-cycles}
The image assertion holds when $ABC,CAB$ close and the open
orders are these two, with or without both $BAC,CBA$.
There is no restriction on returns.
\end{lemma}
\begin{proof}
On an $m$-cycle give $A,B$ independent weights $A_i,B_i$ on
shifts $(a,b)=(2,-1)$ or $(-1,2)$. Since $a+b=1$, the band of
$C$ of displacement $d-1$ contributes only to band $d$.
Denote the coefficients of $ABC,CAB,BAC,CBA$ by $p,q,p',q'$,
respectively, assigning zero to absent orders. We allow either
primed order to be absent separately for use in Section~\ref{app:unit}.

For $d\ne1$, the output entry $(i,i+d)$ uses only $C_{i+1,i+d}$
and $C_{i,i+d-1}$. The unprimed paths are
\[
      (i,i+a,i+1,i+d),\qquad(i,i+d-1,i+d-b,i+d).
\]
First take $d\ne0,1$. These paths are open except for a last
return at $d=a$ and a first return at $d=b$, respectively.
The primed terms interchange $a,b$ and have distinct weight
monomials. For $m\ge4$ at least one unprimed path uses four distinct vertices, since
$a\ne b$ modulo $m$. When $m=3$ and $d=2$, both steps are $2$.
We use this band only if at least one of these returns occurs.

Write the band map as $y\mapsto(P_i y_{i+1}+Q_i y_i)_i$,
where $y_i=C_{i,i+d-1}$. By cyclic relabeling and the distinct
weight monomials, each coefficient family is either absent or
generically nonzero at all indices. At least one is present
in the bands under consideration. By \eqref{eq:cycle-two-weight},
the band is full or has image $c_d^\perp$ with every entry of
$c_d$ nonzero. We call the latter band \emph{deficient}.
For the diagonal, the two unprimed paths are triangles.
Set $p_i=p(i,i+a,i+1,i)$, $q_i=q(i+1,i,i+a,i+1)$,
and use $b$ for the primed terms. After rescaling, the column
of $C_{i+1,i}$ is
\[
 (p_i+p'_i t_i)e_i+(q_i+q'_i t_i)e_{i+1},\qquad
 t_i=\frac{B_iA_{i+b}}{A_iB_{i+a}}.
\]
Different output bands use disjoint entries of $C$. We compute
ranks over the field of rational functions in the passive data
and weights, so a vanishing determinant is an identity in these
variables. If $f$ is traceless, the two coefficients sum to zero
in each orientation. The columns are then nonzero multiples of
$e_i-e_{i+1}$ and span the traceless diagonal.

For a chart with nonzero trace, we need only a four-cycle.
It uses all four vertices when $n=4$ and forms the core when $n=5$. Only two permutations can contribute to the determinant of the diagonal map. It is
singular precisely when
\[
          \prod_i(p_i+p'_i t_i)=\prod_i(q_i+q'_i t_i).
\]
The ratios fill the torus $\prod_i t_i=1$ by setting all $B_i=1$
if $a=2$, or all $A_i=1$ if $b=2$. Fix $t_i$ at a root of a
nonconstant factor. This root is nonzero because $p_i,q_i\ne0$.
The other coordinates can avoid all their respective roots
subject to the product constraint. Hence the factor at the same
index on the other side must have the same root. Thus either
both primed closures vanish or $p_i/q_i=p'_i/q'_i$ for every $i$.
Canceling the common factors gives $\prod_i p_i/q_i=1$.

When the diagonal map is deficient for both step choices, we claim that
the triangle ratio
\[
              R(x,y,z)=p(x,y,z,x)/q(z,x,y,z)
\]
is constant. Work in the polynomial ring on the four independent
vectors $X_i$ of passive data at the vertices. Write $R$ in
lowest terms. Each irreducible factor of its numerator or
denominator is homogeneous and invariant under simultaneous translation.
Indeed the triangle coefficients have both properties by
multilinearity and properness, and degrees in a translation
parameter add under multiplication. Thus a nonconstant factor
uses at least two vertices. For either choice of $a$,
\[
 \prod_{i\bmod 4} R(X_i,X_{i+a},X_{i+1})=1.
\]
A factor involving three vertices cannot cancel, since the four
triples have distinct vertex sets. For $a=2$ only the first two
positions can be opposite vertices. Each opposite pair occurs
twice, in reversed order. A translation invariant homogeneous
polynomial in two vectors is a homogeneous polynomial in their
difference, so reversal changes it by at most a sign. The two
occurrences of the factor therefore have the same signed
multiplicity in the product. Their sum must be zero, ruling out
such a factor. Taking $a=-1$ gives the same conclusion for the
second and third positions. Each remaining endpoint pair occurs
only once. This proves the claim.

Write $r$ for the common value of all aligned ratios, including
the primed ones when defined. Then $\omega=-r$ satisfies
$\omega^4=1$, and nonzero chart trace excludes $r=-1$.
The rescaled columns are $r e_i+e_{i+1}$, with normal $(\omega^i)_i$.

We now construct the required values in size four. Suppose first
that for some choice of steps the diagonal
map covers the entire target diagonal space, namely the
traceless diagonal in the traceless case and all diagonals
in the traceful case. Fix those steps.
If the diagonal and band three are full in the traceful case,
the rank-one construction of Lemma~\ref{lem:rot-four} applies
up to and including the correction of band three. Indeed, that
part only uses the diagonal image, the second-band normal when
present, and surjectivity on band three. Here the entire diagonal
is available, so the differential has rank sixteen.

For the other full-diagonal cases the following direct construction
suffices. We can place Jordan links,
the nonzero entries joining consecutive vertices of a Jordan
chain, at any two or more prescribed positions of displacement $-1$.
Indeed, even if this band satisfies a relation $\sum c_i t_i=0$,
all $c_i$ are nonzero. Choose all but one of the required entries
generically and solve for the last, which is then nonzero.
Cutting the cycle into chains, we can normalize their nonzero
links to one by diagonal similarity.

A diagonal target needs no links. For a single link and unequal
eigenvalues, start with $\lambda,\lambda,\mu$ and two links.
The extra link across unequal eigenvalues does not change the
Jordan type. For a single link with only one eigenvalue $\lambda$,
choose opposite nonzero entries $u,v$ on band two satisfying the
band relation when required. Set the corresponding diagonal
entries equal to $\lambda+t,\lambda-t$, respectively, and the
others equal to $\lambda$. Taking $t^2=-uv$ gives, up to permutation,
\[
 A-\lambda I=\begin{pmatrix}t&u\\v&-t\end{pmatrix}\oplus0_2,
 \qquad (A-\lambda I)^2=0,\qquad \rank(A-\lambda I)=1.
\]

It remains to consider nonzero chart trace with both step choices
deficient. Then $\omega^4=1\ne\omega$ and $\omega^3\ne1$. On a
three-cycle the steps $2,-1$ coincide. The two weights
$A_iB_{i-1}$ and $B_i A_{i-1}$ are still distinct monomials,
and every diagonal path is a triangle. The same rescaling works.
The diagonal columns are independent since a nonzero normal
would require $\omega^3=1$. At a fourth vertex, the two borders
of $C$ give arbitrary output borders by open paths, so we obtain all
$\left(\begin{smallmatrix}0&u\\v&D\end{smallmatrix}\right)$ with
$D$ diagonal. Lemma~\ref{lem:zero-block} with $k=1$
covers nonscalars except possibly two equal $J_2$ blocks
(for a semisimple nonscalar choose one singleton per eigenvalue
in the cyclic part). On the four-cycle the sum of the rescaled columns is
$(r+1)\mathbf 1$, so scalars are attained. Adding two nonzero
entries at $(0,3),(2,1)$ in displacement $-1$, satisfying
its relation if needed, gives $J_2(\lambda)\oplus J_2(\lambda)$.

We next add a root $*$ to a core of size $m=n-1$. For a chart
with nonzero trace only $m=4$ remains. Choose steps giving a
full diagonal if possible, and otherwise take $(a,b)=(2,-1)$.
For traceless $f$ use this latter pair for all $m\ge4$, and
also for $m=3$ under the return condition above.
Set $C_{*j}=x_j$ alone. The value is the row
$N_j=\xi_j x_{j-1}$ with $\xi_j\ne0$ by the open $CAB$ path.
The entries $dC_{*j},dC_{j*}$ control the two borders by
weighted permutations, since the words starting and ending
in $C$ give open paths with distinct weight monomials. To fill
the remaining coordinates take generic $\tau_i$ and set
\[
 A_i\,dB_{i+a,*}=x_i u_i,\qquad B_i\,dA_{i+b,*}=\tau_i x_i u_i.
\]
Column $u_i$ supplies $\eta_{ij} x_i x_j$ at $ij$ and
$\theta_i x_i^2$ at $**$, where
\[
 \eta_{ij}=p(i,i+a,*,j)+\tau_i p'(i,i+b,*,j),\qquad
 \theta_i=q(*,i,i+a,*)+\tau_i q'(*,i,i+b,*).
\]
The two variations contribute separately because a frozen
edge out of $*$ is unavailable. The open and closing
unprimed paths give $r_i=\eta_{i,i+1}\ne0$ and
$\theta_i\ne0$, respectively. If $d\ne0,1$ is deficient then
$\eta_{i,i+d}\ne0$. Indeed the first position of the band
survives. Replacing $i+1$ by $*$ in its path preserves every
vertex coincidence, and $\tau_i$ separates the two orders.
Conjugation by an infinitesimal change of basis supported in
column $*$ adds $v_i N_j$ at $ij$ and $-\sum N_i v_i$ at $**$.
These variations fill displacement one. To keep that band fixed,
set $v_i=-r_i x_{i+1}u_i/\xi_{i+1}$. The remaining rows in the
variables $u_i$ are
\[
\begin{aligned}
 H_i&=\theta_i x_i^2+\gamma_i x_{i-1}x_{i+1},\qquad
             \gamma_i=r_i\xi_i/\xi_{i+1},\\
 (D_d)_i&=c_{di}\big(\eta_{i,i+d}x_i x_{i+d}
      -r_i(\xi_{i+d}/\xi_{i+1})x_{i+1}x_{i+d-1}\big),\quad d\in E,\\
 L_i&=\omega^i(r\theta_i x_i^2-\gamma_i x_{i-1}x_{i+1}).
\end{aligned}
\]
Here $H$ measures the root diagonal entry and $E$ indexes the
deficient bands among $2,\ldots,m-1$. Their normals $(c_{di})_i$
are independent of $x$, and $D_d$ measures the missing direction
in band $d$. For a deficient diagonal the normal has entries
$\omega^i$ because $r\omega^i+\omega^{i+1}=0$. Its missing
direction is measured by $L$, using $\eta_{ii}=r\theta_i$ on triangles through
$*$. If $f$ is traceless, take $r=-1$, $\omega=1$ and
omit $L=-H$, the trace constraint. Otherwise, when $L$ occurs,
$\omega\ne1$.

Use columns $0$ and $-d$ for $d\in E$, in increasing order of
$d$. Only $H_0$ is quadratic in $x_0$ on these columns: the only
other possible square occurs in column $-1$, which is omitted.
After removing column $0$, taking the coefficient of $x_0$ in
each row $D_d$ leaves entries only at columns $-d$ and $-(d-1)$.
The resulting matrix is triangular, with diagonal entry
$c_{d,-d}\eta_{-d,0}x_{-d}$. Hence the coefficient of
$x_0^{2+|E|}$ is
\[
 \theta_0\prod_{d\in E}c_{d,-d}\eta_{-d,0}x_{-d}\ne0.
\]
This proves the claim when $L$ is absent.

It remains to supply $L$ in size five, where $m=4$.
If $3\notin E$, use rows $L,H-L/r$ on columns
$0,1$, appending $D_2$ and column $2$ if $2\in E$. The leading
coefficient in $x_0$ is
\[
 r\theta_0(1-\omega)\theta_1 x_1^2
 \begin{cases}1,& E=\varnothing,\\ c_{2,2}\eta_{2,0}x_2,& E=\{2\}.\end{cases}
\]
In fact $(H-L/r)_1=(1-\omega)\theta_1x_1^2$
since $1+\omega/r=0$. Also $(H-L/r)_0$ has degree zero in
$x_0$, as do $(D_2)_1$ and $(H-L/r)_2$. Thus only the indicated
matching reaches degree $2+\mathbf1_{2\in E}$.

If $3\in E$, we can vary $C$ without changing the value.
Add a kernel vector $h$ to the entries $(j,j+2)$ of $C$.
The band equations are $P_j h_{j+1}+Q_j h_j=0$, with all
coefficients and all $h_j$ nonzero. Now vary $A_{03}$.
Write $q_{203},q'_{310}$ for the two triangle
coefficients $q(2,0,3,2),q^\prime(3,1,0,3)$. Including their rotations,
the projection to the missing diagonal equals
\[
 (r+\omega^2)q_{203}B_3h_2+
 (r\omega+\omega^3)q'_{310}B_1h_3.
\]
Here $q_{203}\ne0$ and $r+\omega^2=\omega(\omega-1)\ne0$. Since
$h_3=-Q_2h_2/P_2$, cancellation would require proportionality
of $B_3P_2$ and $B_1Q_2$ over the passive field. But
\[
 P_2=u A_2B_0+u' B_2A_1,\qquad
 Q_2=v A_0B_2+v'B_0A_3
\]
for passive coefficients, with $u\ne0$ by openness and
$Q_2\ne0$ by deficiency. In fact $B_3P_2$ contains $uA_2B_0B_3$,
whereas $B_1Q_2$ contains no $A_2$.
The new variation affects only the core diagonal and a border.
We may therefore eliminate its border entries before testing $L$.
The border minor is unchanged since it uses variations of $C$
with $A,B$ fixed.
Adding $h$ changes the $u_i$ columns only on a border and leaves
$dC$ and the orbit directions unchanged. Clearing the borders thus
gives an independent pivot for $L$. Corollary~\ref{cert} finishes
the proof.
\end{proof}

\section{Recovering the trace direction}\label{app:unit}
A unit substitution may annihilate the trace of $f$. We recover
the trace direction by varying the slot occupied by the identity.
\begin{theorem}\label{thm:all-unit-restrictions}
Let $n\ge4$ and let $f\in J^3\cap P_7$ be traceful on $M_n$.
Suppose every unit restriction is traceless and at least one is nonzero.
Then $\Val_n(f)=M_n$.
\end{theorem}

If a unit restriction is a nonzero multiple of $s_6$, the image
assertion also follows from \cite[Theorem~1.1]{MiahUnit}.
We give a proof that includes other nonzero traceless restrictions.
For the differential argument with one unit, compare
\cite[Lemma~4]{TangFiveSix}.

We seek a point where the value of a unit restriction is supported
on one row or column and its differential maps onto the traceless
matrices. Every unit restriction belongs to $W_6$. For a fixed
order of the active letters its open symbol
is trilinear in the successive vectors $U,V,W$ of passive differences,
since each bracket contains one active and one passive input.

\begin{lemma}\label{lem:rotation-border}
Let $n\ge4$ and let $q\in J^3$ be multilinear and traceless on
$M_n$. Suppose $ABC,CAB$ close and the only other possible open
words are $BAC,CBA$. When $n=4$ and $q\notin W_6$, assume
that $ABC$ or $BAC$ has a last return, or that $CAB$ or $CBA$
has a first return.
Then we can choose $C$ supported on the root row and $A,B$ on the
core so that $q$ has a nonzero root row value and $dq$ maps onto
$\slm_n$. The same holds for a root column.
\end{lemma}
\begin{proof}
For $q\in W_6$ let $F(U,V,W)$ and $\widetilde G(U,V,W)=G(W,U,V)$
be the symbols of $ABC$ and $CAB$, respectively. Tracelessness gives
$(F+\widetilde G)(U,V,-U-V)=0$. Hence $F+\widetilde G$ is alternating
by the test following Lemma~\ref{lem:ident}. If the last return of
$ABC$ and the first return of $CAB$ both vanished, we would have
\[
 (23)F=-F,\quad (13)\widetilde G=-\widetilde G,\quad
 (13)(F+\widetilde G)=-(F+\widetilde G).
\]
Thus $(13)F=-F$ as well. These transpositions generate $S_3$,
so $F(U,V,-U-V)=0$, contradicting closure of $ABC$.
Add one vertex to a core of size $m=n-1$ as in
Lemma~\ref{thm:traceful-cycles}, with steps $a=2,b=-1$.
When $m=3$, the claim or the hypothesis supplies the required return.
Although $a=b$ modulo three, the monomials $A_iB_{i-1}$ and
$B_iA_{i-1}$ are distinct. We may therefore prescribe both borders
and every traceless diagonal. In the notation of Lemma~\ref{thm:traceful-cycles}, $L=-H$.
The minor on
$H,(D_d)_{d\in E}$ supplies the remaining directions. For example,
when $m=3$, only band two can belong to $E$. If it does, the minor
of $H,D_2$ on columns $0,1$ has $x_0^3$ coefficient
$\theta_0 c_{2,1}\eta_{1,0} x_1\ne0$. Otherwise $H_0$ suffices.
By \textup{(O)} even the directions obtained by conjugation lie
in the image of $dq$. Reversing the words and interchanging $A,B$
gives the column assertion.
\end{proof}

\begin{lemma}[A regular standard seed on $M_4$]
\label{lem:standard-star-seed}
With indices $0,1,2,3$ put
\[
 (A_1,\ldots,A_6)=(E_{00},E_{01},E_{02},E_{03},E_{10},E_{20}).
\]
Then $s_6(A)=-6E_{03}$ and $ds_6|_A$ has image $\slm_4$.
\end{lemma}
\begin{proof}
Every contributing path permutes the loop at $0$ and the excursions
$010,020$, then traverses $03$. All six signs are negative. Thus
\[
 s_6(A)=-6E_{03},\qquad
 [M_4,E_{03}]=\langle E_{03},E_{13},E_{23},E_{01},E_{02},E_{00}-E_{33}\rangle.
\]
Replacing a single entry of the tuple gives the following derivatives.
\[
\begin{array}{c|c|l}
 \text{slot}&\text{replacement}&\text{response}\\\hline
 2&E_{30}&6E_{10}\\
 2&E_{31}&2(E_{11}-E_{33})\\
 2&E_{32}&2E_{12}\\
 4&E_{30}&6E_{30}\\
 4&E_{31}&2E_{31}
\end{array}                                                     \tag{SS}
\]
In the original slot labels the signed paths are
\[
\begin{array}{c|l}
1&+513642,+514236,+536142,+536421,+542136,+542361\\
2&-136425,-142536,-361425,+364251,+425136,+425361,\\
 &-251364,-253614,+513642,+536142,+614253,-642513\\
3&+513642,-514263,+536142,+542613\\
4&+412536,+413625,+425136,+425361,+436125,+436251\\
5&+451362,+453612.
\end{array}
\]
The endpoints give the output unit. In the second row the six
paths based at $0$ cancel, as do the two based at $2$.
Interchanging vertices $1,2$ and simultaneously permuting the
slots by $(2\,3)(5\,6)$ preserves the tuple and the signs.
Thus \textup{(SS)} also gives $E_{20},E_{22}-E_{33},E_{21},E_{32}$.
Together with the orbit these give $6+5+4=15$ independent
directions in $\slm_4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-unit-restrictions}]
A nonzero chart trace is detected on $M_3$ by a triangle. Thus
the range to check is
\[
 \begin{array}{l|l}
  \exists\text{ traceful chart}
   &\Val_3(f)=M_3,\quad n=4,5\ \text{to prove},\\
 \text{all charts traceless}
   &0\ne\pi f\in K\pi s_7,\quad n=4,5,6,7\ \text{to prove}.
 \end{array}
\]
In the first case apply Theorem~\ref{thm:septic-three} and use
$m=3$ in Theorem~\ref{thm:blocks}. In the second use $m=4$.
For $n\ge4$ the marked trace test makes the trace conditions on
$f$ and its unit restrictions independent of $n$. The same holds
for the charts by the triangle test.

Fix a passive letter $i$ and put
\[
 q_i=f|_{X_i=I},\qquad \tr f=\tr(X_iG_i).
\]
On one affine family $\mathcal B$ supporting $q_i$ on a
single off-diagonal row or column, it suffices to find
\[
 (q_i)_{ab}\not\equiv0,\qquad
 \Delta_{n^2-1}(dq_i)\not\equiv0,\qquad (G_i)_{cd}\not\equiv0
 \quad\text{on }\mathcal B.
\]
The minor uses all six remaining slots. On the common open set,
\[
 \im dq_i=\slm_n,\qquad
 \tr(d_i f[E_{dc}])=(G_i)_{cd}\ne0
 \quad\Longrightarrow\quad \im df=M_n.
\]
Since the value has rank one and square zero, Corollary~\ref{cert}
gives $\Val_n(f)=M_n$.

In the usual row family one active letter is supported on the
root row, and the other two are arbitrary hollow matrices on the core.
Every contributing path starts at the root and never returns.
Thus we may enlarge a family of shifts to this row family. The
support of the output stays on the row, and a minor nonzero for
the shifts remains nonzero as a polynomial. Transposition gives
the corresponding column family.

For a triangle $A:x\to y,B:y\to z,C:z\to x$, let $C_\nu$
be its aligned coefficients, including zeros for missing rotations.
Write $C_\nu=\sum_{v=x,y,z}c_{\nu v}v_i$ and $H_i=(c_{\nu v})$.
The two tests extract the following vectors.
\[
 \begin{array}{c|c}
 \text{delete }i\ (D_i=I) & H_i\mathbf1\\
 \text{mark }i & \mathbf1^{\mathsf T}H_i=(\alpha,\beta,\gamma)
 \end{array}
 \qquad
 \tr q_i\equiv0\ \Longrightarrow\
 \mathbf1^{\mathsf T}H_i\mathbf1=\alpha+\beta+\gamma=0.
\]
Deletion sums the vertex coefficients within each rotation.
Marking instead sums the rotations through each vertex.
The vectors need not vanish together. Deletion cannot create
a new open word.

Split a triangle at the root $*$. For the marked test only,
make the two indicated passive data vectors equal:
\[
\begin{array}{c|c|c|c}
 \text{family}&(A,B,C)&\text{passive data}&\text{marked entry}\\\hline
 \text{root row}&(E_{xy},E_{yz},E_{*x})&d_*=d_z&(G_i)_{*z}=\gamma\\
 \text{root column}&(E_{xy},E_{yz},E_{z*})&d_*=d_x&(G_i)_{x*}=\alpha.
\end{array}
\]
To check the marking formula, read a word cyclically starting
just after $i$. Its three active units must follow the directed
triangle. Splitting vertex $v$ into two copies and inserting the
marked edge between them forces slot $i$ to occur at $v$.
Identifying the other passive data on the copies recovers
exactly the weight of that word in the coefficient of $v_i$.
Conversely every such word has a unique lift, since $i$ occurs
once. The marked edges are $z\to *$ and $*\to x$, respectively,
which explains the order of the two indices of $G_i$.

The equalities of passive data are used only to detect a
nonzero polynomial. On the full affine family multiply the
marked entry by the rank minor and a nonzero value coordinate.
This product is nonzero, even if the minor vanishes on the
specialization used to test the marked entry.

Suppose some chart of $f$ has nonzero trace. In the proof of
Theorem~\ref{thm:chart-unified}, properness enters only through
translation invariance in Lemmas~\ref{thm:four-open}
and~\ref{thm:traceful-cycles}. We give the two arguments for a
possibly nonproper $f$.

Consider first the two rotations and their possible reverses
in Lemma~\ref{thm:traceful-cycles}. Suppose the diagonal map is
deficient for both choices of steps. Matching the linear factors
in $t_i$ uses no properness and shows that the unprimed cyclic sum
$p+q$ is nonzero. Indeed $p/q=-1$ would force the same cancellation
for the primed pair when present, contrary to the trace assumption.
If $p,q$ on triangles are invariant under simultaneous
translation, the original proof applies. Otherwise choose
a passive coordinate $i$ whose translation changes one of
them. Multilinearity identifies the coefficient of translation in
slot $i$ with insertion of the identity. These coefficients are
opposite by tracelessness of $q_i$, hence both nonzero.
They are precisely the two corresponding triangle coefficients
of $q_i$. No new word becomes open under deletion.
For this same $i$ we have
$p+q=\alpha x_i+\beta y_i+\gamma z_i\ne0$ and
$\beta=-\alpha-\gamma$. If $\gamma\ne0$, take the root row
of $C$. Otherwise $\alpha\ne0$, and we take its root column.
Lemma~\ref{lem:rotation-border} supplies the minor on the chosen
family, and the split triangle supplies the marked entry there.

Now suppose the missing words share an end.
At the translation step in the proof of Lemma~\ref{thm:four-open} the pair
of closing words with nonzero cyclic sum is $P,R$ or $Q,S$.
The ratio of their aligned coefficients is $-A(x)/A(z)$ or
$-A(x)/A(y)$, respectively. If $A$ were constant, the ratio
would be $-1$, contradicting the nonzero sum.
Choose a coordinate $i$ on which $A$ depends. Denote the two vertices in the
ratio by $u,v$ and the third by $w$. Over the field of the other
passive entries the aligned coefficients are linear forms $L,M$
in $u_i,v_i,w_i$. The ratio $L/M$ varies with $u_i$ and is
independent of $w_i$. In $L=(L/M)M$ the coefficients of $w_i$
on the two sides must agree. Since $L/M$ is nonconstant, both
coefficients vanish. Write $L=a u_i+b v_i$ and $M=c u_i+d v_i$.
Their independence and the trace of $q_i$ give
\[
 ad-bc\ne0,\qquad a+b=-(c+d),\qquad
 ad-bc=-(a+b)(a+c).
\]
The same letter therefore gives the two nonzero row sums
$\pm(a+b)$ and the two nonzero column sums $\pm(a+c)$, since
$L+M=(a+c)(u_i-v_i)$.
For $P,R$ the two starts are $X$ at $x$ and $Z$ at $z$.
For $Q,S$ they are $X$ at $x$ and $Z$ at $y$.
If only these two rotations remain open, apply
Lemma~\ref{lem:rotation-border} with $(A,B,C)=(X,Y,Z)$ in the
first case and $(Z,Y,X)$ in the second. The moving root row
is that of $Z$ in the first case and $X$ in the second.
Their marked coefficients are $-(a+c)$ and $a+c$, respectively.

Count the open words of $q_i$ after deletion.
If more words remain open, apply the traceless calculation of
Lemma~\ref{thm:four-open} to $q_i$. Interchanging $X,Z$ acts on
the words by $(P\,S)(Q\,R)$ and exchanges the two marked starts.
For three words this gives the following choices after relabeling.
\[
 \begin{array}{c|c|c|c}
 \text{open}&\text{closing pair}&\text{root row}&
        \text{orders for Lemma~\ref{lem:sink-step}}\\ \hline
 P,R,S&P,R&X&XYZ,\ ZXY\\
 Q,R,S&Q,S&X&XZY,\ ZXY
 \end{array}
\]
In the second row use the alternative in that lemma with $Y,Z$
exchanged. The lone rotation $R$ cannot close since $q_i$ is
traceless. With four words we use the first row's two open
orders for the sink step. In every case $S$ ends in $X$.
The three determinants $D_j$ are nonzero since $R$ or $S$ closes.
Indeed in the first row the last cube uses $r_0s_2a_2h_2$.
In the second row $s_0\ne0$ and either $r_1$ or $s_1$
gives a cube, or the mixed coefficient is $-h_2s_0r_2a_1$.
Together with the sink step they give the full
traceless differential with $X$ on the root row.
For four words with only $Q,S$ closing, the second
determinant test still applies, while $XYZ,ZXY$ give the sink
step. For the root row of $X$, split at its initial vertex $x$.
With $P,R$ use $X_{*y},Y_{yz},Z_{zx}$, and with $Q,S$ use
$X_{*y},Z_{yz},Y_{zx}$, all equal to one and all other active
entries zero. Set $d_*=d_x$ for the passive letters other than $i$.
Then $(G_i)_{*x}=a+c\ne0$ by cyclically reading the split
triangle from the marked edge $x\to *$. The same construction
after exchanging $X,Z$ uses the other nonzero sum $-(a+c)$.
Both core letters are free on the rank family. Thus this
specialization detects a nonzero polynomial on that family. This proves the
assertion whenever a chart has nonzero trace.

Finally suppose every chart has zero trace. Fix $i$ with $q_i\ne0$.
The marked trace test gives
\[
 \pi f=c\pi s_7,\quad c\ne0,\qquad
 G_i=7c(-1)^{i-1}s_6(\widehat{x_i}).
\]
If no chart of $q_i$ closes, Lemma~\ref{lem:septic-standard-deletion}
gives $q_i\in Ks_6$. In order four the fixed standard seed of
Lemma~\ref{lem:standard-star-seed} is regular with $G_i\ne0$.
In higher orders Lemma~\ref{thm:six-closure-free} supplies the rank
and $G_i$ is nonzero at a nonzero value of $q_i$.
Otherwise use one chart with a closure. Tracelessness forces a
closing pair of rotations in each contributing orientation.
The sources of row or column differentials for this chart are:
\[
\begin{array}{l|l}
 \text{open orders} & \text{rank calculation}\\\hline
 \text{a rotational pair, possibly with reverses}
   & \ref{lem:rotation-border}\\
 5\text{ or }6 & \ref{thm:at-least-five}\\
 4,\ \text{missing rotations or common end} & \ref{thm:four-open}\\
 3,\ \text{mixed orientations or three rotations} & \ref{thm:mixed-open-orders}
\end{array}
\]
A missing reversed pair leaves two rotational pairs that are
reverses of each other (first row). For three mixed orders
only the paired orientation can close. The calculations use
the path rule and the stated support conditions, and so apply
also to the sextic $q_i$.

On the rank family the root row and the two hollow core inputs
are free, or use the transpose. In the three-rotation construction
retain the extra root entries for the rank test; set them to
zero only to test $G_i$. On a path with the distinguished
letter first (last for the column), the relevant coefficient is
\[
 [\text{path monomial}]\,s_6
   =\pm\det(d_1-d_0,\ d_2-d_1,\ d_3-d_2)\not\equiv0.
\]
Indeed, each adjacent pair in the expansion of $s_6$ must
contain one active and one passive letter. The path fixes the
active order. The six assignments of their passive partners
give the signed determinant; the differences are independent.
Thus the trace test is nonzero on the same family, and the
lifting argument applies.
\end{proof}

\section{Proof of Theorem B}\label{app:rankone-diff}
By multilinearity,
\[
 (df)_{\mathbf A}(H_1,\ldots,H_d)
 =\sum_{i=1}^d f(A_1,\ldots,A_{i-1},H_i,A_{i+1},\ldots,A_d).
\]
For Theorem B(i) it remains to treat the case $n=4$ in which
the returns used on a three-vertex core vanish. We use a
four-cycle. Neither properness nor a degree bound is required.

\begin{lemma}\label{lem:rot-four}
Let $f\in J^3$ be multilinear and traceless on $M_4$.
In a three-input chart suppose $ABC,CAB$ close and
the only other possible open words are $BAC,CBA$.
Assume the last returns of $ABC,BAC$ and the first returns
of $CAB,CBA$ all vanish. Then $df$ is onto $\slm_4$ at
some nonzero rank-one square-zero value.
\end{lemma}
\begin{proof}
Read indices modulo four. Set $A_{i,i+2}=A_i$ with independent
weights and $B_{i,i-1}=1$ on the reverse cycle. Write $\sim$ for
equality up to a nonzero scalar in the field of passive parameters.
Varying $C_{i+1,i}$ gives the diagonal vector
\[
       D_i(e_i-e_{i+1}),\qquad D_i=p_i A_i+p'_i A_{i-1},
       \qquad p_i\ne0,
\]
where the prime refers to $BAC$. Since $D_i\ne0$ generically, the diagonal block has image
$\Span\{e_i-e_{i+1}:i\in\mathbb Z/4\}=\ker(\sum_i:K^4\to K)$
of dimension three.
Put $y_i=dC_{i,i+1}$ and
$z_i=dC_{i,i+2}$. The remaining contributions from $dC$ are
\[
 \begin{array}{c|cc}
 d &\text{first term}&\text{second term}\\\hline
 2 & BAC:\ A_{i-1}y_{i+1}& CAB:\ A_{i+1}y_i\\
 3 & ABC:\ A_i z_{i+1}& CBA:\ A_{i+1}z_i.
 \end{array}
\]
Each term has its own passive coefficient, nonzero precisely when
the indicated word is open. Each omitted walk in these bands
would require an excluded return. By \eqref{eq:cycle-two-weight},
each band is full or has a normal with no zero entries.
For bands two and three the respective
normals $k,c$, when needed, satisfy
\[
 \frac{k_{i-1}}{k_i}\sim\frac{A_{i+1}}{A_{i+2}},
 \qquad \frac{c_{i-1}}{c_i}\sim\frac{A_{i+1}}{A_{i-1}}.
\]

We choose a target using only the diagonal and band two.
Let $N=uv^{\mathsf T}$ with $u,v$ supported on $0,2$ and entries
$u=(\alpha,1)$ and $v=(1,-\alpha)$ there. Then $N\ne0$ and
$N^2=0$ since $v^{\mathsf T}u=0$. Its second band is
$(-\alpha^2,0,1,0)$. If this band is deficient, take
$\alpha^2=k_2/k_0\sim A_0/A_2$ so that the vector pairs to zero
with $k$. Otherwise choose any $\alpha\ne0$. In the deficient case the later nonvanishing test involves
only $\alpha^2$. We impose it on the weights and passive data
before taking either square root in $K$. We can now obtain $N$ by choosing $C$.

In the deficient case, band two of $[E_{00},N]$ pairs with $k$
to give $-\alpha^2 k_0-k_2=-2k_2\ne0$, supplying the missing direction.
Conjugation between the even and odd vertices supplies arbitrary
band-one coordinates $T$ together with band-three coordinates
\[
        (\alpha T_2,-T_1/\alpha,T_0/\alpha,-\alpha T_3).
\]
Indeed the two odd components of each of $u,v$ vary independently
under these conjugations. If band three is full, we can correct the
four accompanying entries independently and the proof is complete.

If band three is deficient, we need one more direction. Add $s h_i$
to $C_{i,i-1}$, where $h_{i+1}=1/D_i$. The change in the diagonal
is $s\sum_i(e_i-e_{i+1})=0$, so $N$ stays fixed.
Now vary $A_{03}$. The coefficient of $s$ lies in band one and equals
\[
          T=(P h_2,\ P'h_3+Qh_1,\ Q'h_2,\ 0).
\]
Indeed the walks for $ABC,BAC,CAB,CBA$ are respectively
$0321,1032,1032,2103$. Their $C$-edges are $21,32,10,21$.
Here $P,Q,Q'$ are nonzero passive factors, the last because band
three is deficient. Subtract the conjugation direction with the
same band one and pair the remaining band three with $c$.
Dividing by $c_1h_2/\alpha$ gives, up to sign,
\[
           (c_2/c_1)P-P' D_1/D_2-Q D_1/D_0+\alpha^2(c_0/c_1)Q'.
\]
If $\alpha$ is free, the coefficient of $\alpha^2$ is nonzero.
Otherwise $\alpha^2 c_0/c_1$ is independent of the weights and
$c_2/c_1\sim A_1/A_3$. View the expression as a rational function
of $A_0$. Its only possible pole comes from $-Q D_1/D_0$.
In fact $D_0=p_0A_0+p'_0A_3$ has $p_0\ne0$, and it cannot divide
$D_1=p_1A_1+p'_1A_0$ since $p_1\ne0$. Thus the pole occurs
even when $p'_0=0$, so the expression is nonzero.
The $C$ variations and orbit directions are independent of $s$.
Consequently a generic $s$ supplies the last direction.
\end{proof}

\begin{proof}[Proof of Theorem B\textup{(i)}]
Let $r=\max\{j\mid f\in J^j\}$. Since $\tr f(I,\ldots,I)=0$
and $f\notin J^4$, we have $1\le r\le3$. If $r\le2$, then
$f\notin\Id(\UT_3)$ and Theorem~\ref{thm:two-edge-restrictions}
applies in arbitrary degree. For $r=3$, the descent argument in
Section~\ref{sec:preliminaries} gives an open order on four vertices.

For distinct vertices $i,j,k$, write $C_{XYZ}(ijki)$ for
the path coefficient on that triangle. Comparing active monomials gives
\[
 0=[X_{ij}Y_{jk}Z_{ki}]\tr f
 =C_{XYZ}(ijki)+C_{YZX}(jkij)+C_{ZXY}(kijk).
\]
The passive data at $i,j,k$ are independent. Hence each closing
word has a second closing rotation.
We specify which constructions in
Section~\ref{app:higher-proofs} give all the required directions.
\begin{itemize}[leftmargin=*]
\item Without closures use Lemma~\ref{thm:six-closure-free},
including the two preliminary propositions. Hollow variations
and the orbit supply $\slm_n$ at a row value or its transpose.
\item With five or six open orders the nine core rows in
Lemma~\ref{thm:at-least-five} are independent in the initial size.
With four open orders and two missing rotations use the
$\alpha=0$ calculation of Lemma~\ref{thm:four-open}. When the
missing words share an end use its three local determinants $D_i$.
Both arguments extend by Lemma~\ref{lem:sink-step}.
\item With three open orders in two orientations only the
rotational pair can close. Use the same common-end calculation,
transposing if necessary. With three rotations use the
nine core rows in Lemma~\ref{thm:mixed-open-orders}.
\item The remaining possibilities are two rotations alone or
four open words with two missing reverses. In the latter case
the two surviving rotations in at least one orientation close.
Use Lemma~\ref{lem:rotation-border}, and for the remaining
order-four case Lemma~\ref{lem:rot-four}.
\end{itemize}
These arguments use only concatenation of paths, identification
of vertex data and the cyclic trace relations.
Lemma~\ref{lem:rot-four} replaces the sextic argument in
Lemma~\ref{lem:rotation-border} when the returns vanish.
Thus \textup{(O)} and Corollary~\ref{cert} apply in every case.
\end{proof}

\begin{proof}[Proof of Theorem B\textup{(ii)}]
Let $\Phi$ be the product substitution, so
\[
 f^\sharp=f\circ\Phi,\qquad
 d f^\sharp_{\mathbf A}=d f_{\Phi(\mathbf A)}\circ d\Phi_{\mathbf A}.
\]
A rank-one value and full differential for $f^\sharp$
therefore suffice for $f$. Work in degree seven.
If $f\notin J^3$, use Section~\ref{app:two-input}. If $f\in J^3$
and a chart has a return, Proposition~\ref{thm:m3-slot-support}
leaves two tests:
\[
 \begin{array}{l|l}
 \text{some slot of generic rank }\ge6
 &\text{traceless slot; Theorem~\ref{thm:original-slot-rank-six}}\\
 \text{all slots of rank }\le5
 &\text{four quotient directions; Proposition~\ref{prop:zerotrace}}.
 \end{array}
\]
In the first case we use the differential assertion of the slot
theorem. In the second the four orbit directions give total
rank $4+4=8$.

If every chart is diagonal-valued, \textup{(U)} gives
$(f,df)=(p,dp)$ on $M_3$. In the tests of
Theorem~\ref{thm:m3-diagonal-kernel}, a nonzero triple
restriction is impossible: it would take every value in $M_3$.
The two-pair test uses $\tau=0$; the one-pair test gives
a nonzero multiple of $2L_4$ with four independent
quotient directions. In either test \textup{(O)} adds the
orbit directions at the nonzero rank-one square-zero value.
The same chain rule transfers the result from the restriction.
\end{proof}

For a traceless multilinear $f\in J^3$ on $M_3$, the argument
with a return works in any degree. Indeed, the support calculation
in Proposition~\ref{thm:m3-slot-support} uses only the three
active edges and the nonvanishing of path coefficients. A minor
obtained by freezing the other inputs still bounds the generic
rank of the original slot from below. The row tests in
Proposition~\ref{prop:zerotrace} use the degree bound only to
recover a missing trace direction, which is unnecessary here.
The diagonal-valued case is where we use the degree bound.

\begin{corollary}\label{cor:rank-one-fiber-scope}
For every nonidentity traceless $f\in P_7$ and every $n\ge3$,
there is a tuple $\mathbf A$ with $f(\mathbf A)=E_{12}$ and
\[
 \dim_{\mathbf A} f^{-1}(E_{12})=6n^2+1.
\]
For every traceful septic on $M_3$, proper or nonproper,
there is a tuple $\mathbf A$ with $f(\mathbf A)=E_{12}$ and
\[
                 \dim_{\mathbf A}f^{-1}(E_{12})=54.
\]
For $n\ge4$ the traceful assertion with dimension $6n^2$
holds in the regular or expected-fiber cases established above,
including $f\notin J^3$, the full-diagonal, full-third-band
four-cycle case, and the zero-block extensions satisfying
Proposition~\ref{prop:endpoint-extension}.
\end{corollary}
\begin{proof}
Conjugate the value in Theorem B to $E_{12}$. For traceless $f$,
the Jacobian criterion gives
\[
 \dim_{\mathbf A} f^{-1}(E_{12})=7n^2-\dim\slm_n=6n^2+1.
\]
For the traceful size-three assertion use the three-way reduction
of Theorem~\ref{thm:septic-three}. Outside $J^3$,
Theorem~\ref{thm:two-edge-restrictions} gives the full differential.
For a chart with returns, Proposition~\ref{thm:m3-slot-support}
either gives slot rank six, or reduces to Theorem~\ref{thm:m3-joint-support}.
In the latter proof the zero-trace chart uses four orbit-quotient
directions and Lemma~\ref{np:trace-lift}; the three-exceptional-letter
case uses Theorem~\ref{thm:three-regular} and the one-exceptional-letter
case uses Theorem~\ref{thm:m3-five-profiles}.
Finally if every chart is diagonal-valued, the proper
correction (U) preserves the entire operation. In
Theorem~\ref{thm:m3-diagonal-kernel} the nonalternating triple
test has full differential and the alternating triple test
has the expected fiber by Theorem~\ref{thm:triple-nonvanishing}.
If all triple restrictions vanish, a traceful two-pair test
exists and its five quotient directions (including the
trace derivative before the additional singleton identification)
give the full original differential. Thus every traceful
size-three branch has the expected point fiber.
For $n\ge4$ use the constructions specified in the statement.

In the slot argument the point may initially be defined over
an algebraically closed extension. Put $X=f^{-1}(E_{12})$.
The locus $\{x\in X\mid\dim_x X\le6n^2\}$ is open. It is
nonempty since component dimensions are preserved under extension
of algebraically closed fields. Hence it has a $K$-point.
The reverse bound follows from the $n^2$ point equations.
For restricted families the graph intersection argument following
\textup{(I)} transfers the bound to the original slots.
\end{proof}

For $n=3$ the corollary asserts existence in the original slots.
It gives no dimension bound at a prescribed triple identification.
For traceful $f$ and $n\ge4$, some constructions give only the
image, so the fiber assertion is restricted to the cases listed.

\section*{Acknowledgments}
The author used ChatGPT to explore proofs, check calculations, and revise the exposition.
The author is responsible for the mathematical content of this paper.
The work on degrees four to six was supported by the Beijing Natural Science Foundation
(Grant Nos.~1262017, 1252011).

\end{document}